\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype}
\usepackage{xcolor,fancyhdr,titlesec,tikz,enumitem}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\definecolor{navy}{HTML}{142E40}
\definecolor{ocean}{HTML}{085E65}
\definecolor{oxide}{HTML}{9A4023}
\definecolor{cool}{HTML}{465D69}
\definecolor{grid}{HTML}{D4DFE1}
\hypersetup{colorlinks=true,linkcolor=ocean,citecolor=ocean,urlcolor=ocean,
  bookmarksopen=true,bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdfauthor={Rui Hao},
  pdfsubject={No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.}}
\fancypagestyle{opening}{\fancyhead{}}
\titleformat{\section}{\large\bfseries\color{navy}}{\thesection}{.72em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{navy}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 2pt}{4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\Vc}{\mathcal V}
\newcommand{\Gc}{\mathcal G}
\newcommand{\Bc}{\mathcal B}
\newcommand{\Ac}{\mathcal A}

\newcommand{\Lc}{\mathcal L}
\newcommand{\Hq}{\mathcal H_q}
\newcommand{\Tq}{\mathcal T_\theta}
\newcommand{\Yq}{\mathcal Y_\theta}
\newcommand{\CL}{\mathcal C}
\newcommand{\SL}{\mathcal S}
\newcommand{\CP}{\mathsf C}
\newcommand{\SP}{\mathsf S}
\newcommand{\MC}{M_{\CP}}
\newcommand{\MS}{M_{\SP}}
\newcommand{\FC}{F_{\CP}}
\newcommand{\FS}{F_{\SP}}

\newcommand{\tm}{\theta_m}
\newcommand{\ts}{\theta_*}
\newcommand{\tpos}{\theta_{\rm pos}}
\newcommand{\Lm}{L_m^*}
\newcommand{\Rm}{R_m^*(\tau)}
\newcommand{\Dm}{D_m^*(\tau)}
\newcommand{\vt}{\theta_{m,\tau}}
\newcommand{\Wc}{\mathcal W}
\newcommand{\Gd}{\mathfrak G}
\newcommand{\bbf}{\mathfrak b}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\diff}{\,\mathrm d}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sn}{\operatorname{sn}}
\newcommand{\cn}{\operatorname{cn}}
\newcommand{\dn}{\operatorname{dn}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\one}[1]{\lVert #1\rVert_1}
\newcommand{\wn}[1]{\lVert #1\rVert_w}

\newcommand{\trans}{\mathsf T}
\newcommand{\Code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\Appref}[1]{Appendix~\ref{#1}}
\newcommand{\Lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\FigureCap}[2]{\par\smallskip\noindent{\small\textbf{\color{navy}#1.}\enspace #2\par}}
\newcommand{\Rights}{\par\medskip\noindent\begingroup\footnotesize\color{cool}%
\textbf{Rights notice.}\enspace No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.\par\endgroup}
\newcommand{\Byline}{\par\vspace{8pt}{\large Rui Hao\par}\vspace{3pt}
{\small\sffamily\color{cool}27 December 2026\par}}
\setlist{leftmargin=1.7em,topsep=3pt,itemsep=2pt,parsep=0pt}
\allowdisplaybreaks[1]
\newcommand{\ShortTitle}{Two-point recovery on a two-gap Lam\'e torus}
\hypersetup{pdftitle={Two-point recovery and optimal spacing on a two-gap Lamé isospectral torus}}
\title{Two-point recovery and optimal spacing on a two-gap Lam\'e isospectral torus}
\author{Rui Hao}
\date{27 December 2026}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\fontsize{21}{25}\selectfont\bfseries\color{navy}
Two-point recovery and optimal spacing\\[2pt]on a two-gap Lam\'e isospectral torus\par}
\Byline
\end{center}
\medskip
\noindent\textbf{Abstract.}
We study the recovery of a periodic potential with a fixed two-gap
Lam\'e spectrum from four diagonal Green function values, at two sites
and the energies $-1$ and $-4$. For $0<m\le10^{-3}$ and a data
tolerance $0<\tau\le m^2/500$, every pair with the largest possible
uniform separation uses the full tolerance. The resulting diameter
has a unique minimizing spacing in the first half-period. Two
distance scales, one for each gap, bound the diameter uniformly even
at spacings where exact recovery fails. The optimal fraction of the
period is shorter than the one minimizing the inverse Lipschitz
constant by a quantity strictly between $144.5\,\tau^2/m^2$ and
$150\,\tau^2/m^2$. We prove strict monotonicity in the tolerance and
give cubic expansions with signed fourth-order errors. The proofs
combine real Abel coordinates, estimates on finite differences and
certified Fourier series.\par
\Rights

\section{The observation problem}\label{sec:results}
Two diagonal resolvent values at one point determine the projections of
both Dirichlet coordinates onto their gaps. Each interior projection
admits two signs. A second point can distinguish the resulting four
potentials. Its position controls the worst amplification of measurement
errors.

Let $H_V=-\mathrm d^2/\mathrm dx^2+V$ on $L^2(\R)$ with domain $H^2(\R)$.
Throughout $0<m\le M=10^{-3}$. Set
\[
 b=\sqrt{1-m+m^2},\qquad T=T_m=2K(m),\qquad K(m)=\int_0^{\pi/2}\frac{\diff u}{\sqrt{1-m\sin^2u}}.
\]
The variable $m$ is the elliptic parameter, the square of the modulus.
Fix the whole-line spectrum
\begin{equation}\label{eq:edges}
\begin{aligned}
 \Sigma_m&=[E_0,E_1]\cup[E_2,E_3]\cup[E_4,\infty),\\
 (E_0,\ldots,E_4)&=\big(2(1+m-b),\,1+m,\,1+4m,\,4+m,\,2(1+m+b)\big).
\end{aligned}
\end{equation}
Write $\Vc_m$ for \emph{all} smooth real periodic $V$ with
$\spec H_V=\Sigma_m$. The potential $6m\sn^2(x\mid m)$ is one member.
Every member has least period $T$. A translation or reflection that
changes the function gives a different member. We always compare
potentials in the same spatial coordinate.

Let $G_V(x,x;z)$ be the diagonal kernel of $(H_V-z)^{-1}$ on the line.
Our ordered observations and the two error norms are
\begin{equation}\label{eq:obs}
\begin{aligned}
 \Gc_h(V)&=\big(G_V(x,x;-\lambda)\big)_{x=0,h\,;\,\lambda=1,4},
    & \theta&=h/T\pmod1,\\
 d&=\norm{V^+-V^-},&
 e&=\norm{\Gc_h(V^+)-\Gc_h(V^-)} .
\end{aligned}
\end{equation}
Here $d$ is the supremum over $\R$ and $e$ the largest of four
absolute differences. Both potentials belong to the same $\Vc_m$.
Write $\T=\R/\Z$. We distinguish the diameter at a given tolerance,
the amplification at an exact data difference, and the unrestricted
inverse Lipschitz constant,
\begin{align}
 D_m(\theta,\tau)&=\max_{e\le\tau}d,\qquad
 R_m(\theta,\tau)=\max_{e=\tau}d/\tau\quad(\tau>0),\label{eq:slice}\\
 L_m(\theta)&=\sup_{d>0}d/e .\label{eq:L}
\end{align}
We use $a/0=+\infty$ for $a>0$. Both maxima range over pairs in
$\Vc_m^2$, with $R_m$ defined for attainable positive levels. A star on $D_m,R_m,L_m$ denotes the minimum over
$\theta$, with the other arguments held fixed. Simultaneous translation
of the two potentials and exchange of the sites give the symmetry
$\theta\mapsto1-\theta$ for all three objectives.

\subsection{Main results}
Our results on positive tolerances use
\begin{equation}\label{eq:domain}
 0<m\le10^{-3},\qquad 0<\tau\le m^2/500 .
\end{equation}
We use $I=[.14,.141]$ and $J=[.1348,.1465]$.

\begin{theorem}[Attainment and global optimal spacing]\label{thm:main}
For every $\theta\in\T$, the level $e=\tau$ is nonempty.
Every pair attaining $D_m(\theta,\tau)$ satisfies $e=\tau$. In particular
\begin{equation}\label{eq:saturation}
 D_m(\theta,\tau)=\tau R_m(\theta,\tau).
\end{equation}
The two objectives have a common unique minimizer $\vt$ on $[0,1/2]$,
in the interior of $I$. The full set of minimizers modulo one is
$\{\vt,1-\vt\}$. More precisely, on the half-period,
\begin{equation}\label{eq:separation}
 R_m(\theta,\tau)-\Rm\ \ge\
 \begin{cases}
 650|\theta-\vt|,& \theta\in J,\\
 .56,& \theta\notin J .
 \end{cases}
\end{equation}
For fixed $m$, the functions $\vt$ and $\Rm$ strictly decrease with
$\tau$. Both $D_m(\theta,\tau)$ at each fixed spacing and $\Dm$
strictly increase.
\end{theorem}

The uniqueness assertion concerns the spacing and allows multiple
maximizing pairs. If each reading has deterministic error at most
$\tau/2$, the minimax error for estimates in the space of continuous
$T$-periodic functions is $D_m(\theta,\tau)/2$. For estimates confined
to $\Vc_m$ we obtain this value as a lower bound.

Let $\gamma_j=E_{2j}-E_{2j-1}$ be the gap widths. Write $F(\beta\mid m)$
for the integral defining $K$ with upper limit $\beta$ and set
\begin{equation}\label{eq:ell}
 \ell=F\left(\arcsin\frac{1}{\sqrt{1+m+b}}\,\middle|\,m\right),
 \qquad \alpha=\frac14-\frac{\ell}{T}.
\end{equation}

\begin{theorem}[Failure set and two scales of the diameter]\label{thm:recover}
Exact recovery fails precisely at the following fractions in $[0,1/2]$
and their reflections,
\begin{equation}\label{eq:bad}
 \Bc_m=\{0,1/4-\alpha,1/4+\alpha\}\cup[1/2-2\alpha,1/2],
 \qquad .077m<\alpha<.082m .
\end{equation}
For $0\le\theta\le1/2$ put
\begin{equation}\label{eq:scales}
 \delta_1=\dist(\theta,\{0,1/2\}),\qquad
 \delta_2=\dist(\theta,\Bc_m),\qquad
 \Wc=\max_{j=1,2}\min\{2\gamma_j,\tau/\delta_j\}.
\end{equation}
Under \eqref{eq:domain} the estimates
\begin{equation}\label{eq:profile}
 \boxed{\ .62\,\Wc\le D_m(\theta,\tau)\le3200\,\Wc\ }
\end{equation}
hold with the same constants for every $m,\theta,\tau$.
At every good spacing, i.e.\ $\delta_2>0$,
\begin{equation}\label{eq:stab}
 .62/\delta_2\le L_m(\theta)\le3200/\delta_2 .
\end{equation}
\end{theorem}

The full failure set in physical units is
$[2\ell,T-2\ell]\cup\{0,\ell,K-\ell,K+\ell,T-\ell\}$ modulo $T$.
The unique maximizer of distance to this set on $[0,T/2]$ is
$h_{\rm pos}=\ell/2$, with $.124<\tpos=h_{\rm pos}/T<.125$.
The classification of injectivity holds for any two distinct real
energies below $E_0$. For such a pair the exponent in \eqref{eq:stab}
persists, with constants allowed to depend on the two energies and $m$.
Any three fixed real diagonal resolvent samples at two preassigned sites
fail to give injectivity.

\begin{theorem}[Unrestricted amplification and the finite shift]\label{thm:design}
The unique minimizer $\tm$ of $L_m$ in $[0,1/2]$ lies in the interior of
$I$. Its reflection is the only other minimizer on $\T$. For
$\theta\in I\cup(1-I)$ every distinct pair satisfies
\begin{equation}\label{eq:coalesce}
 L_m(\theta)-d/e\ \ge\ d^2/(4m)>0 .
\end{equation}
Under \eqref{eq:domain} one has
\begin{equation}\label{eq:scaled}
 \begin{aligned}
 144.5&<H:=\frac{m^2(\tm-\vt)}{\tau^2}<150,\\
 394000&<Q:=\frac{m^2(\Lm-\Rm)}{\tau^2}<415000 .
 \end{aligned}
\end{equation}
For fixed $m$, both $H$ and $Q$ strictly increase with $\tau$.
\end{theorem}

In particular all sequences approaching $L_m(\theta)$ in the stated
intervals coalesce in the uniform norm. The limiting optimum is the
one for $L_m$. At $\tau=0$ the diameter vanishes at every good spacing.
The distinction from maximizing position tolerance is already visible
in the estimate
\begin{equation}\label{eq:seven}
 L_m(1/7)<454<.95\,L_m(\tpos).
\end{equation}

\subsection{Background and proof strategy}
Finkel, Isaacson and Trubowitz \cite{FIT} gave an explicit torus
description of the finite-gap isospectral manifold for Hill's equation.
The real Dirichlet coordinates, their motion at gap edges and the
diagonal Green function formula used below are recorded by Binder,
Damanik, Goldstein and Luki\'c \cite{BDGL}. Gesztesy, Kiselev and
Makarov \cite[Theorem 3.7(i)]{GKM} give a uniqueness theorem with the
diagonal Green function and its spatial derivative at one point for all
spectral parameters in the upper half-plane. In our setting the spectrum
is fixed, the positions are prescribed, and the four data contain no
spatial derivatives.

We first use the real torus to reconstruct the potential and to
exclude interior maximizers of the diameter. Uniform estimates for two
trajectories then identify the full collision set and control the
diameter near it. For the spacing problem we weight phase differences
by their gap widths and divide by a common scale. Two vertices of the data cube,
up to symmetry, govern the optimum. We determine the two limiting
peak values, then impose the exact positive difference and construct
competing pairs on the entire half-period. A final expansion quantifies
the movement of their crossing. The verification supplement gives the
finite covers, integer interval operations, Fourier tails and real
Abel root tests for the computer-assisted parts of the proof.
Displayed decimal inequalities have rational endpoints.

\section{The signed coordinates and the least period}\label{sec:torus}
Put $a_j=E_{2j-1}$, $b_j=E_{2j}$ and $\gamma_j=b_j-a_j$, for $j=1,2$.
We use
\[
 \begin{split}
  Y(z)&=\prod_{\nu=0}^4(E_\nu-z),\qquad
  W_m(\lambda)=\sqrt{Y(-\lambda)}\quad(-\lambda<E_0),\\
  D_j(u)&=\prod_{\nu\notin\{2j-1,2j\}}(u-E_\nu).
 \end{split}
\]
Each $D_j$ is positive on its own closed gap.
The exact widths and the bottom edge satisfy
\begin{equation}\label{eq:width}
 \gamma_1=3m,\qquad \gamma_2=\frac{3m^2}{2b+2-m},\qquad
 .75m^2<\gamma_2<.76m^2,\qquad E_0=3m-\gamma_2 .
\end{equation}

\subsection{Spectral input}
The real Lam\'e operator of degree two has precisely its first two gaps
open \cite[Theorem 2.1]{HHV}. For clarity, the five edge solutions in
increasing order of energy are
\[
 1-(1+m-b)\sn^2,\quad \cn\dn,\quad \sn\dn,\quad
 \sn\cn,\quad 1-(1+m+b)\sn^2 ,
\]
where the argument is $(x\mid m)$. Differentiation using
$\sn'=\cn\dn$, $\cn'=-\sn\dn$ and $\dn'=-m\sn\cn$ gives the energies
in \eqref{eq:edges}. The second and third functions are antiperiodic
over $2K$, the others periodic. To check the labels, the unperturbed
periodic and antiperiodic eigenvalues together are $(n\pi/T)^2$ for
$n\ge0$, double except at zero. The min--max principle moves them by
at most $6m$. Since $1\le T/\pi\le(1-m)^{-1/2}$, the first three such
clusters are separated from each other and from the fourth. The five
solutions therefore occupy the first five positions in the band-edge
ordering \cite[Section 5.6, Theorem 5.33]{Teschl}.

Real periodic potentials are reflectionless on their spectrum
\cite[Section 4, following (4.4)]{CGHL}. We use the finite-gap case
of \cite[Section 2, Propositions 2.1 and 4.2]{BDGL}. The gap summability
and separation hypotheses there hold for two separated positive gaps,
and every neighborhood of a point of $\Sigma_m$ meets it in positive
measure. Each potential has one signed Dirichlet point over each gap.
The two sheets meet at either edge. Conversely all initial signed data
occur, with the trace and product formulas
\begin{equation}\label{eq:trace}
 \begin{aligned}
 V(x)&=\sum_{\nu=0}^4 E_\nu-2(\mu_1(x)+\mu_2(x)),\\
 P(x,z)&=(z-\mu_1(x))(z-\mu_2(x)),\qquad
 G_V(x,x;-\lambda)=\frac{P(x,-\lambda)}{2W_m(\lambda)} .
 \end{aligned}
\end{equation}
Here $\mu_j$ denotes the projection to $[a_j,b_j]$. We check periodicity
of every initial point below.

Parametrize the $j$th circle by $s$ starting at $a_j$, increasing up
the gap and then returning on the other sheet. Write its projection as
$u_j(s)$ and put
\[
 L_j=\int_{a_j}^{b_j}\frac{\diff\lambda}{\sqrt{Y(\lambda)}},
 \quad f_j(s)=\int_0^s u_j(v)\diff v,\quad A_j=f_j(L_j),
 \quad \bar u_j=A_j/L_j .
\]
In this section $L_j$ with $j=1,2$ denotes a circle length.
With $\lambda=a_j+\gamma_j\sin^2(\phi/2)$, the coordinate satisfies
$\mathrm ds/\mathrm d\phi=1/(2\sqrt{D_j(\lambda)})$.
Thus $u_j$ is even and $L_j$-periodic, strictly increasing on the
first half-circle, with nondegenerate extrema. The two lifts of an
interior point are $s$ and $-s$. The function $f_j$ is odd and gains
$A_j$ per turn.

Choose opposite orientations for the translation flow, so that
$s'_1=-1/(\mu_2-\mu_1)$ and $s'_2=1/(\mu_2-\mu_1)$ in the physical
variable. These are the angular equations of \cite[Section 2]{BDGL}
in the coordinates just chosen. They continue through either edge.
Starting at $(u,v)$ the solution is
\begin{equation}\label{eq:flow}
 \begin{aligned}
 (s_1,s_2)&=(u-\rho,v+\rho),\qquad \mu_j=u_j(s_j),\\
 x&=f_1(u-\rho)-f_1(u)+f_2(v+\rho)-f_2(v).
 \end{aligned}
\end{equation}
Indeed $\mathrm dx/\mathrm d\rho=\mu_2-\mu_1\ge g=E_3-E_2>0$.
This also gives a scalar monotone inversion at any prescribed $x$.

A gap-edge projection equals a specified edge exactly at the zeros of
its limiting Weyl solution \cite[Proposition 2.1]{BDGL}. At a simple
periodic or antiperiodic edge the two Floquet directions merge into
the unique edge eigendirection \cite[Section 5.6]{Teschl}. For the Lam\'e
representative the functions $\cn\dn$ and $\sn\cn$ at $E_1,E_3$
have respectively one and two zeros per $T$, counted on a half-open
period. Each visit to the lower edge counts one turn. Consequently
\begin{equation}\label{eq:turns}
 L_1=2L_2,\qquad T=2A_2-A_1.
\end{equation}
For every initial point \eqref{eq:flow} now gives the same first
signed return, at $\rho=L_1$, and the same physical time $T$.
Any period of the potential preserves its actual diagonal kernels and
therefore the polynomial $P$ and the two ordered roots. The signs of
their derivatives identify the sheets in the interiors, and each
edge has just one lift. A period must therefore return the signed
point. This proves the least-period assertion and also separates
different initial points as functions on the line.

\subsection{An explicit reconstruction}
At a site write $P(x,z)=z^2-S_xz+Q_x$ and set
$w_i=2W_m(-z_i)G_V(x,x;z_i)-z_i^2$, with $z_1=-1$, $z_2=-4$.
Then
\begin{equation}\label{eq:interp}
 S_x=\frac{w_1-w_2}{z_2-z_1},\qquad Q_x=w_1+z_1S_x .
\end{equation}
Label the roots by their disjoint gaps. Lift the first site's roots
to both signs, removing repeats at the edges. For each of the at most
four initial points solve \eqref{eq:flow} at $h$ and keep precisely the
candidates with the two prescribed terminal roots. Formula
\eqref{eq:trace} reconstructs the full potential from each remaining
point. Exact data in the range have a unique survivor at a good
spacing.

The full diagonal function at one site generically has four lifts.
Equality below $E_0$ implies equality throughout the resolvent set by
analytic continuation.
To see the lower bound with two fixed sites, place the site with more
samples at the origin. On a small circle about the phase $(0,0)$,
opposite points have identical first-site data for every spectral
parameter. The difference of the other site's one real sample at
opposite phases is a continuous odd function on that circle. It
vanishes somewhere, giving distinct potentials with identical data.
This argument covers at most three real samples at two prescribed
positions. It does not count a complex value as a real scalar.

\section{Uniform control of secants as the gaps close}\label{sec:secants}
We now use only $z=-1,-4$. Center the two sites about the origin
by translating both potentials. Set
\[
 t=2\pi x/T,\qquad q=\pi\theta,\qquad D=T/\pi,\qquad
 0\le\theta\le1/2 .
\]
The data occur at $t=\pm q$. Reverse the first angular orientation
in \eqref{eq:flow} so that both angles increase. In the rest of
the paper a prime on a trajectory denotes differentiation in $t$.
We have
\begin{equation}\label{eq:angle}
 \begin{split}
 \mu_j&=\tfrac12(a_j+b_j-\gamma_j\cos\phi_j),\qquad
 V=E_0+\sum_{j=1}^2\gamma_j\cos\phi_j,\\
 \phi_j'&=\omega_j(\mu)=D\,\frac{\sqrt{D_j(\mu_j)}}{\mu_2-\mu_1}.
 \end{split}
\end{equation}
Although the gap widths vanish at different rates, both velocities
have regular limits, $1$ and $2$.

\subsection{Exact equations for a pair}
Use $\Delta$ and an overbar for the difference and arithmetic mean
of the two trajectories. For now let $\rho>0$ be an arbitrary
normalization. Write
\[
 \begin{gathered}
 z_j^\pm=\ee^{\ii\phi_j^\pm},\quad Z_j=\tfrac12(z_j^++z_j^-),\quad
 X_j=\gamma_j\Delta z_j/\rho,\quad p_j=\re X_j,\\
 \xi_j=X_j(0),\qquad r_j=|\xi_j|,\qquad S_\xi=r_1+r_2 .
 \end{gathered}
\]
Then $\Delta\mu_j/\rho=-p_j/2$ and $f=\Delta V/\rho=p_1+p_2$.
Set $M_{jk}=\int_0^1\partial_{\mu_k}\omega_j(\mu^-+v\Delta\mu)\diff v$.
The product rule for finite differences gives
\begin{equation}\label{eq:secant}
 X_j'=\ii\bar\omega_jX_j-\frac{\ii\gamma_j}{2}Z_j\sum_k M_{jk}p_k .
\end{equation}
In particular no division by a phase difference is required.

Write $y=-\Delta\Gc_h/\rho=(y_-,y_+)$ in the order $\lambda=1,4$
at each site. The same matrices act at the two sites. Define
\[
 A=\begin{pmatrix}1/8&1/20\\1/40&1/64\end{pmatrix},\quad
 B=A^{-1}=\frac19\begin{pmatrix}200&-640\\-320&1600\end{pmatrix},\quad
 R=\diag\left(\frac{W_m(\lambda)}{W_0(\lambda)}\right)_{\lambda=1,4},
\]
where $W_0(\lambda)=\sqrt{\lambda}(1+\lambda)(4+\lambda)$.
Taking the difference in the product formula \eqref{eq:trace} yields,
at $t=\pm q$,
\begin{equation}\label{eq:calibrate}
 Ry=A\widehat p,\qquad
 \widehat p=p+(\delta,-\delta)^\trans,\qquad
 \delta=\frac{(\bar\mu_2-4)p_1+(\bar\mu_1-1)p_2}{3}.
\end{equation}
Indeed the coefficient of $p_j$ is
$(\lambda+\bar\mu_{3-j})/(4W_0(\lambda))$. The data norm remains
$\norm y$ throughout.

\subsection{The comparison problem}
Let $X_j^0(t)=\xi_j\ee^{\ii jt}$, $d_j(t)=\re X_j^0(t)$ and set
\[
 P_0(t,\xi)=d_1(t)+d_2(t),\quad N(\xi)=\max_t |P_0(t,\xi)|,\qquad
 \Yq\xi=(Ad(-q),Ad(q)).
\]
Here $d(t)$ is the vector of free projections, distinct from the scalar
potential distance $d$. The linear comparison constant is
$L_0(\theta)=\sup_{\xi\ne0}N(\xi)/\norm{\Yq\xi}$.
It is defined by this linear problem even though the original
isospectral family collapses at zero.
We shall use
\begin{equation}\label{eq:N}
 N(\xi)\ge r_1/\sqrt2+r_2,\qquad S_\xi\le 2N(\xi)/\sqrt3.
\end{equation}
Replacing $t$ by $t+\pi$ changes only the sign of $d_1$, so one can
maximize $|d_1|+|d_2|$. At two successive absolute maxima of $d_2$,
one has $|d_1|\ge r_1/\sqrt2$ at least once. For the second inequality
reduce $\arg\xi_2-2\arg\xi_1$ modulo $\pi$ to $[-\pi/2,\pi/2]$
and choose the first phase to be minus a third of that difference.
Both absolute cosines are at least $\sqrt3/2$. The zero components
follow by continuity.

\begin{lemma}[Uniform comparison]\label{lem:compare}
For every pair and every normalization,
\begin{align}
 \one{X(t)-X^0(t)}&\le1.62m|t|S_\xi \quad (|t|\le\pi),\label{eq:rotate}\\
 (1-6m)N(\xi)&\le\norm f\le(1+6m)N(\xi),\label{eq:fbound}\\
 \norm{Ry-\Yq\xi}&\le .49mN(\xi),\qquad
 (1+.99m)\mathrm{Id}\le R\le(1+3m)\mathrm{Id}.\label{eq:ybound}
\end{align}
\end{lemma}
\begin{proof}
The elementary bounds on the full rectangle of gap projections are
\begin{equation}\label{eq:vel}
 |\omega_1-1|\le.8m,\quad |\omega_2-2|\le1.1m,\qquad
 (|\partial_{\mu_k}\omega_j|)_{jk}\le
 \begin{pmatrix}.51&.34\\.68&.26\end{pmatrix}.
\end{equation}
We give the details in \Appref{app:vel}. Subtract the free generator
from \eqref{eq:secant} and denote the remaining real-linear operator
by $\Lc(t)$. The two column sums of
$(\gamma_j |M_{jk}|/2)$ are at most $.766m,.511m$.
Thus $\|\Lc\|_{1\to1}\le1.611m$. Variation of constants and
isometry of the free rotations give \eqref{eq:rotate}, since
$\ee^{1.611m|t|}-1\le1.62m|t|$. Use \eqref{eq:N} over one period
for \eqref{eq:fbound}.

At either sensor $|t|\le\pi/2$ and
$|\bar\mu_2-4|\le1.001m$, $|\bar\mu_1-1|\le4m$.
Equation \eqref{eq:rotate} gives
$|\delta|\le m(.34r_1+1.34r_2)$.
The largest entry of $A$ is $1/8$, and its column difference has
maximum norm $3/40$. The error coefficient in \eqref{eq:ybound} is
at most $(1.62\pi/16+1.34\cdot3/40)2/\sqrt3<.49$.
For $R^2$ the five nonnegative relative increments in the product
are obtained by dividing
$(3m-\gamma_2,m,4m,m,m+\gamma_2)$ by
$(\lambda,\lambda+1,\lambda+1,\lambda+4,\lambda+4)$ componentwise.
Their sum $s$ satisfies $2m-m^2\le s\le5.9m$.
The product lies between $1+s$ and $\ee^s$, which proves the
remaining bounds.
\end{proof}

Every nonzero $\xi\in\C^2$ occurs as an initial direction. Choose
$\rho$ small enough that $\rho r_j\le2\gamma_j$ and draw the two unit
circle chords with differences $\rho\xi_j/\gamma_j$. Equations
\eqref{eq:fbound}--\eqref{eq:ybound} therefore give the global lower
bound
\begin{equation}\label{eq:global}
 L_m(\theta)\ge
 \frac{(1+.99m)(1-6m)L_0(\theta)}{1+.49mL_0(\theta)}.
\end{equation}
At a singular linear map use a nonzero kernel vector and interpret the
right side as its limit when $L_0\to\infty$.

\section{All diameter maximizers use the full tolerance}\label{sec:budget}
At each measured site, \eqref{eq:calibrate} and \eqref{eq:ybound} give
\begin{equation}\label{eq:sensor}
 2\sum_j|\Delta\mu_j|=\rho\one p
 \le\frac{2760(1+3m)}{9(1-8m/3)}e\le310e,\qquad
 |\Delta V|\le120(1+3m)e .
\end{equation}
Indeed $2|\delta|\le(8m/3)\one p$, the entrywise absolute sum of $B$
is $2760/9$, and $(1,1)B=(-120,960)/9$. The correction in $\widehat p$
has sum zero. In particular $|\Delta\mu_j|\le155e$.

All potentials have a common period. Their values and the data vary
continuously with two initial angles, so both distances are continuous
on a compact product of tori. Choose any maximizer of $d$ under
$e\le\tau$, and a point where $\Delta V=d$, interchanging the pair if
needed. Suppose $e<\tau$. In an open neighborhood of the four angles
at this point the constraint stays feasible. The signed difference at
the chosen point must have a local maximum in these four independent
variables. By \eqref{eq:angle}, both plus angles must be zero and both
minus angles $\pi$ modulo $2\pi$. This argument covers $d=0$ as well.

Take the maximizing point as the time origin. The first sensor occurs
at some $|t|\le\pi$. Each phase differs from its free rotation by at
most $1.1\pi m<.004$. Since
$\max(|\cos t|,|\cos2t|)\ge1/2$, on at least one circle
\[
 2|\Delta\mu_j|\ge2\gamma_j(1/2-.004)>.744m^2 .
\]
This contradicts \eqref{eq:sensor}, since $310\tau\le.62m^2$.
Every maximizing pair therefore has $e=\tau$. This proves existence
on that level and \eqref{eq:saturation} for every spacing. If
$0\le\tau_1<\tau_2\le m^2/500$, a maximizer at $\tau_1$ is strictly
feasible at $\tau_2$ and cannot maximize there. Thus $D_m$ is strictly
increasing at fixed spacing.

More generally, take the minimum data difference $e_{\rm sat}(\theta)$
over common translates of the pair with the four angles just found.
It exceeds $.0024m^2$ by the same estimates. The diameter first reaches
$2(\gamma_1+\gamma_2)$ exactly at this tolerance, since attaining that
value forces these four angles at a peak. Up to and including this
threshold every maximizer is on the boundary. A larger tolerance
admits an interior maximizer.

\subsection{Deterministic minimax error}
Let a report $y_{\rm obs}\in\R^4$ differ from the true data by at most
$\tau/2$ in each component. A pair realizing the diameter is compatible
with its midpoint report. Any reconstruction at that report therefore
has worst error at least $D_m/2$. Conversely, for each feasible report
let $\mathcal K$ consist of all potentials compatible with it. This is
a compact and equicontinuous family of $T$-periodic functions. Its
pointwise upper and lower envelopes are continuous and $T$-periodic.
Their midpoint has error at most $D_m/2$, since the data of any two
members of $\mathcal K$ differ by at most $\tau$. This proves the
claimed minimax identity in the ambient space. The midpoint need not
belong to $\Vc_m$, so the argument for an isospectral estimate gives
only the lower bound. At a good spacing a minimum-residual fit in
$\Vc_m$ exists by compactness and has error at most $L_m(\theta)\tau$,
by the triangle inequality. The spectrum is taken as known throughout.

\section{Exact collisions and the two diameter scales}\label{sec:bad}
We prove Theorem~\ref{thm:recover}. After translating the time origin
to the first sensor, write $t=2\pi\theta\in[0,\pi]$ for the time of the
second. We need estimates that remain meaningful when $e=0$.

\subsection{One increment on two circles}
In the coordinates of \eqref{eq:flow} put $u=-2\pi s_1/L_1$ and
$v=2\pi s_2/L_2$. Denote the two projected roots by $M_1(u),M_2(v)$
and their circle means by $\bar M_j$. Both functions are even and
strictly increasing on $[0,\pi]$. Define $G=\bar M_2-\bar M_1$ and the
odd periodic primitives
\[
 \psi_1'=-(M_1-\bar M_1)/G,\qquad
 \psi_2'=(M_2-\bar M_2)/(2G),\qquad \psi_j(0)=0.
\]
In these coordinates \eqref{eq:turns} gives $T=L_1G$, and the
increments are $(w,2w)$ with $\mathrm dw/\mathrm dt=G/(M_2-M_1)$.
Integration gives
\begin{equation}\label{eq:time}
 t=w+\psi_1(u+w)-\psi_1(u)+\psi_2(v+2w)-\psi_2(v).
\end{equation}
The map $\Ac(u,v)=(u,v)+(1,2)(\psi_1(u)+\psi_2(v))$ conjugates this
motion to translation by $(t,2t)$. Indeed
$\norm{\psi_j'}\le\gamma_j/(jG)$, so the derivative of the added term
has maximum row sum below $.003$. Solving for the inverse on the real
lift is a contraction, equivariant under the period lattice.
The map is an odd torus diffeomorphism.

Here $2.997\le M_2-M_1<3.001$, and the same bounds hold for $G$.
Equality at the lower endpoint is possible when $m=.001$,
$\mu_2=E_3$ and $\mu_1=E_2$. The derivatives of the original angles
$\phi_j$ with respect to their new angles equal
$\omega_j(M_2-M_1)/(jG)$, in $(.99,1.01)$ by \eqref{eq:vel}.
These odd circle maps distort shortest arc lengths by factors between
$.99$ and $1.01$. The same bounds apply to sines of half those lengths
by concavity of sine on $[0,\pi/2]$, using the inverse for the upper
bound. Apply this comparison to both the sum and the difference of two
angles, using oddness for the sum. The cosine identity gives
\begin{equation}\label{eq:product}
 \begin{aligned}
 .99^2\gamma_j|\sin U\sin z|
 &\le |M_j(U+z)-M_j(U-z)|\\
 &\le 1.01^2\gamma_j|\sin U\sin z| .
 \end{aligned}
\end{equation}
This includes coincident projections and the gap edges.

\subsection{A family of exact collisions}
Put $t_k(U)=k\pi/2+\psi_1(U+k\pi/2)-\psi_1(U)$. For $k=0,2$ take
initial angles $(U,\pm v)$. In \eqref{eq:time} put $w=k\pi/2$.
The second angle returns modulo $2\pi$ and the projections agree at
both sites. The derivative
$t_2'(U)=(M_1(U)-M_1(U+\pi))/G$ vanishes precisely at $\pm\pi/2$
modulo $2\pi$. The range is $[\pi-2\psi_1(\pi/2),\pi+2\psi_1(\pi/2)]$.
In fact
\[
 2\psi_1(\pi/2)=\frac1G\int_0^{\pi/2}
     \big(M_1(\pi-u)-M_1(u)\big)\diff u.
\]
Apply \eqref{eq:product} with center $\pi/2$ and half-difference
$\pi/2-u$. It follows that
\[
 .077m<\frac{.99^2\gamma_1}{4\pi G}
 \le\frac{\psi_1(\pi/2)}{2\pi}
 \le\frac{1.01^2\gamma_1}{4\pi G}<.082m .
\]

To identify this number with $\alpha$, consider the Lam\'e
representative. The upper-edge solution at $E_4$ has consecutive
zeros at $-\ell,\ell$. Their separation $2\ell$ is less than $K$.
Indeed $\sn^2(K/2\mid m)=1/(1+\sqrt{1-m})$ and $m+b>\sqrt{1-m}$.
The half-value identity follows by substituting $s=\tan u$ in $F$
and splitting the integral at the fixed point of
$s\mapsto1/(\sqrt{1-m}\,s)$, which exchanges the two pieces.
The second signed angle returns once between these zeros, so $w=\pi$.
Evenness of the potential makes the first signed angles at the two
zeros negatives of one another, by reflection of the projections
and of their derivatives. Hence $2U+\pi=0\bmod 2\pi$.
The normalized time $2\pi(2\ell/T)$ is the smaller extremum of $t_2$.
Thus $\alpha=\psi_1(\pi/2)/(2\pi)$ as claimed.

For $k=1$ let $U\in(\pi/2)\Z$, $h_0=(t_1(U),2t_1(U))$ and
$\Ac_1(u)=\Ac(u,0)$. Modulo $2\pi\Z^2$ we have
\[
 2h_0=2\Ac_1(U+\pi/2)-2\Ac_1(U)=-2\Ac_1(u),
 \quad
 u=\begin{cases}
 -U-\pi/2,&U\in\pi\Z,\\
 U,&U+\pi/2\in\pi\Z.
 \end{cases}
\]
The sum of the images of $(u,\pm v)$ is $2\Ac_1(u)$. Translation
makes them negatives of each other, so the terminal projections agree.
These times have fractions $1/4\pm\alpha$. We have constructed every
fraction on the right of \eqref{eq:bad}, with the second angle free.
At $0,1/2$ one can instead take $(\pm u,0)$, since twice the
translation vector vanishes on the torus. In each construction choose
the free angle away from $0,\pi$ to obtain distinct potentials.

\subsection{Lower bounds by moving one sensor}
At each constructed collision the single free circle permits any
physical chord length $r\in[0,2\gamma_j]$ on that circle alone.
Use $j=1$ at $0,1/2$ and $j=2$ throughout the constructed set.
With $r>0$ and $\rho=r$, the first site has $S_\xi=N(\xi)=1$.
Equations \eqref{eq:secant} and \eqref{eq:rotate} give
$\one X<1.006$ and $\one{X'}<2.014$ on $|t|\le\pi$.
Then $\norm{(\mu^\pm)'}<1.51m$ and
$|\delta'|<(1.51\cdot1.006+4\cdot2.014)m/3<3.2m$.
By \eqref{eq:calibrate}, the original data difference as a function
of the second fraction has derivative of maximum norm at most
\[
 2\pi r(2.014/8+3\cdot3.2m/40)<1.6r .
\]
Start from the nearest corresponding collision and use
$r=\min(2\gamma_j,\tau/(1.6\delta_j))$. At the requested spacing this
pair has $e\le\tau$ and $d\ge.994r$ by \eqref{eq:fbound}.
Taking the larger lower bound gives \eqref{eq:profile} from below,
since $.994/1.6>.62$.

\subsection{The mean and half-difference of the increments}
Take $e\le\tau$, now allowing any $\tau\ge0$. Choose first-site lifts
$(U\pm d_0,V\pm e_0)$ with $|d_0|,|e_0|\le\pi/2$. Write the increments
of $w$ as $a\pm b_0$. At the second site the centers and half-differences
are
\[
 U'=U+a,\quad V'=V+2a,\qquad d_1=d_0+b_0,\quad e_1=e_0+2b_0 .
\]
Primes on the centers denote terminal values. Set
$P=\gamma_1|\sin d_0|$, $Q_0=\gamma_2|\sin e_0|$ and $W=P+Q_0$.
Use $P',Q_0'$ for the terminal analogues. If $W=0$ the potentials
coincide. Otherwise put $\epsilon=160\tau$ and $E=\epsilon/W$.
By \eqref{eq:sensor}, \eqref{eq:product} and \eqref{eq:fbound},
\begin{equation}\label{eq:projections}
 \begin{gathered}
 P|\sin U|,\quad Q_0|\sin V|,\quad
 P'|\sin U'|,\quad Q_0'|\sin V'|\ \le\epsilon,\\
 d\le2\cdot1.01(1+6m)W<2.04W.
 \end{gathered}
\end{equation}
The second line uses the half-angle comparison for the original
chords at the first site and $N\le S_\xi$.

The speed of $w$ gives $0\le a\le\pi+.01$.
Take the half-difference of \eqref{eq:time}. Since
$|d_0|\le(\pi/2)|\sin d_0|$ and similarly for $e_0$,
\[
 G|b_0|\le\pi W+(\gamma_1+\gamma_2)|b_0|,
 \qquad |b_0|<1.1W,\qquad 2|b_0|<.01 .
\]
In taking the mean, the correction at any center $c$ and half-difference
$z$ is
\[
 \frac12\int_0^z\big(\psi_j'(c+s)-\psi_j'(c-s)\big)\diff s .
\]
Its modulus is at most
$1.01^2\gamma_j|\sin c|(1-\cos z)/(2jG)$ by \eqref{eq:product}.
Since $|z|\le\pi/2+.01$, we have $1-\cos z\le2|\sin z|$.
The sum of the four errors is at most $3\cdot1.01^2\epsilon/G$.
In particular
\begin{equation}\label{eq:mean}
 |t-a-\psi_1(U')+\psi_1(U)-\psi_2(V')+\psi_2(V)|\le2\epsilon .
\end{equation}
At an exact collision we may take \(\tau=e=0\), so the right side vanishes.

\subsection{Returning to the collision set}
Write $|y|_\pi=\dist(y,\pi\Z)$. If $P\ge W/2$, then
$P'\ge P-\gamma_1|b_0|>W/4$. Thus
$|U|_\pi+|U'|_\pi\le3\pi E\le10E$, by \eqref{eq:projections}.
Take the nearest $k\pi$ to $a$, with $k=0,1$. Because $\psi_1$
vanishes on $\pi\Z$ and $\psi_2$ has period $2\pi$,
\[
 |t-k\pi|\le10E\big(1+(\gamma_1+\gamma_2)/G\big)+2\epsilon\le11E .
\]
In the other case $Q_0\ge W/2$, $Q_0'\ge Q_0-2\gamma_2|b_0|>W/4$,
and $|V|_\pi+|V'|_\pi\le10E$. The nearest $k\pi/2$ to $a$ has
$k\in\{0,1,2\}$ and $|a-k\pi/2|\le5E$. Equation \eqref{eq:mean} gives
\[
 |t-t_k(U)|\le5E\big(1+(\gamma_1+\gamma_2)/G\big)+2\epsilon\le6E .
\]
For even $k$ the comparison time already belongs to the constructed
set, after reflection about $\pi$ if needed. Reflection can only
shorten its distance to $t\in[0,\pi]$.

It remains to treat $k=1$. If $E\ge.001$, moving $U$ to the nearest
point of $(\pi/2)\Z$ changes $t_1$ by less than
$\pi\gamma_1/G<.004\le4E$. Suppose $E<.001$.
The multiples of $\pi$ nearest to $V,V'$ have opposite parity because
$|V'-V-\pi|\le10E$ and the two distances sum to at most $10E$.
For
\[
 K_j(c,z)=\tfrac12\big(\psi_j(c+z)-\psi_j(c-z)\big)
\]
even symmetry of $M_2$ about $0$ and $\pi$ gives
\[
 |K_2(\pi,e_0)-K_2(0,e_0)|
 =\frac1{2G}\int_0^{|e_0|}\big(M_2(\pi-s)-M_2(s)\big)\diff s
 \ge\frac{.99^2 Q_0}{2G}>.163Q_0 .
\]
Here \eqref{eq:product} gives a lower integrand bound
$.99^2\gamma_2\cos s$. Moving the two centers back costs at most
$.086 Q_0\cdot10E$, since
$|\partial_c K_2(c,e_0)|\le1.01^2 Q_0/(4G)$.
Changing the terminal half-difference costs at most
$\gamma_2|b_0|/G<10^{-6}Q_0$.
The half-difference of \eqref{eq:time} and $b_0=d_1-d_0$ now give
\[
 .16Q_0<|K_2(V',e_1)-K_2(V,e_0)|
     \le(1+\gamma_1/G)(|d_0|+|d_1|).
\]
One of $|d_0|,|d_1|$ exceeds $.079Q_0$. Its sine has modulus greater
than $.04Q_0$, since $|\sin z|\ge.6|z|$ for $|z|\le\pi/2+.01$.
The corresponding center $U$ or $U'$ lies within
$\pi\epsilon/(.08\gamma_1 Q_0)$ of $\pi\Z$ by \eqref{eq:projections}.
As $Q_0\ge W/2$ and $|a-\pi/2|\le5E$,
\[
 \dist(U,(\pi/2)\Z)\le(25\pi+5\gamma_1)E/\gamma_1\le80E/\gamma_1.
\]
The Lipschitz constant of $t_1$ is at most $2\gamma_1/G$.
Moving to this grid therefore costs at most $160E/G$ in time.
We have proved
\begin{equation}\label{eq:ret}
 \begin{array}{lll}
 P\ge W/2 &\Longrightarrow& 2\pi\delta_1\le11E,\quad W\le2\gamma_1,\\
 Q_0\ge W/2 &\Longrightarrow& 2\pi\delta_2\le60E,\quad W\le2\gamma_2.
 \end{array}
\end{equation}

\subsection{Consequences at positive and zero tolerance}
At $\tau=0$ equation \eqref{eq:ret} exhausts the failure set, proving
\eqref{eq:bad}. For positive tolerance combine \eqref{eq:projections}
and \eqref{eq:ret} using $2.04\cdot60\cdot160/(2\pi)<3200$ to obtain
the upper bound in \eqref{eq:profile}. At a good spacing we may use
$\tau=e$ for any distinct pair in this upper bound. Since
$\delta_2\le\delta_1$, taking the supremum gives the upper bound
in \eqref{eq:stab}. For the reverse bound let $\tau\downarrow0$
in $L_m\ge D_m/\tau$ and apply the lower bound in \eqref{eq:profile}.
For two other distinct real energies below $E_0$, \eqref{eq:interp}
gives an invertible linear transformation of data differences at each
site, independent of the spacing. This proves the assertions for those
energies. The three safe intervals in the first half-period have
lengths $\ell,K-2\ell,3\ell-K$ in physical units. By \eqref{eq:bad}
the first is strictly longest, proving the position tolerance claim.

At $\theta\in\Bc_m\setminus\{0,1/2\}$ a collision must have coincident
first-circle angles at one of the sites. Otherwise
\eqref{eq:projections} forces $U,U'\in\pi\Z$, so $a\in\pi\Z$
and $t=a$ by \eqref{eq:mean}, a contradiction. Centering at the site
of coincidence, \eqref{eq:fbound} and the single-circle examples give
\[
 (1-6m)2\gamma_2\le D_m(\theta,0)\le(1+6m)2\gamma_2 .
\]
At $0,1/2$ the respective bounds are $(1-6m)2\gamma_1$ and
$2(\gamma_1+\gamma_2)$. Compactness of the nested feasible sets gives
$D_m(\theta,\tau)\downarrow D_m(\theta,0)$ as $\tau\downarrow0$.
Thus $\tau R_m$ has a positive limit at every bad spacing.

At the good fraction $1/4$, the second scale dominates and
\[
 \Wc/\tau=\min\{2\gamma_2/\tau,1/\alpha\},\qquad
 .115m^3<2\gamma_2\alpha<.125m^3 .
\]
Indeed the first term in \eqref{eq:scales} divided by $\tau$ is
at most $4$, and both candidates in the second exceed $4$.
Thus $R_m(1/4,\tau)\asymp\min(m^2/\tau,1/m)$.
The exact change of formula at $2\gamma_2\alpha$ concerns the
comparison function, shown in Figure~\ref{fig:profile}. The diameter itself
satisfies two-sided bounds.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \y/\lab in {.34317/3,1.48317/4,2.62317/5,3.76317/6} {
   \draw[grid] (0,\y)--(10.8934,\y);
   \node[left=3pt] at (0,\y) {$10^{\lab}$};
 }
 \foreach \x/\lab in {0/{10^{-3}},3.3/{10^{-2}},6.6/{10^{-1}},9.9/{1},10.8934/{2}}{
   \draw[cool] (\x,0)--++(0,-.07) node[below=3pt] {$\lab$};}
 \draw[cool] (0,4.18)--(0,0)--(10.8934,0);
 \node[anchor=south west,text=navy] at (-.32,4.14) {$\Wc/\tau$};
 \node[anchor=west,text=navy] at (11.05,0) {$\tau/m^3$};
 \draw[cool,densely dotted] (6.85514,.03)--(6.85514,1.59603);
 \draw[oxide,line width=1.35pt] (0,3.96417)--(6.85514,1.59603);
 \draw[ocean,line width=1.35pt,dashed] (0,1.59603)--(6.85514,1.59603);
 \draw[navy,line width=1.65pt] (6.85514,1.59603)--(10.8934,.20099);
 \fill[navy] (6.85514,1.59603) circle (2pt);
 \node[anchor=west,fill=white,text=oxide,inner sep=2pt] at (3.23,3.26)
       {$\theta=1/4-\alpha$};
 \node[anchor=west,fill=white,text=ocean,inner sep=2pt] at (.40,1.96)
       {$\theta=1/4$};
 \node[anchor=west,text=navy,fill=white,inner sep=2pt] at (8.36,1.46) {Both};
 \draw[cool,thin] (6.92,1.72)--(7.55,2.34)--(7.9,2.34);
 \node[anchor=west,text=cool,inner sep=2pt] at (7.93,2.34) {$\approx .11949$};
\end{tikzpicture}
\refstepcounter{figure}\label{fig:profile}
\FigureCap{Figure~\thefigure}{The comparison function at $m=.001$, on logarithmic
axes. At the nearby bad spacing the second gap permits a fixed
nonzero separation as $\tau$ decreases. At $1/4$, $\Wc/\tau$ levels
off at $1/\alpha$. The marked abscissa is $2\gamma_2\alpha/m^3$.
The curves show the explicit bounds' common scale in
\eqref{eq:profile}.}
\end{figure}

\section{The two competing peaks and global localization}\label{sec:localize}
Away from $\theta=0,1/4,1/2$ on the half-period, the linear inverse is
\begin{equation}\label{eq:H}
 (\Hq z)_j=\frac{z_{j,-}+z_{j,+}}{2\cos jq}
             +\ii\frac{z_{j,-}-z_{j,+}}{2\sin jq},\qquad
 \Tq=\Hq B=\Yq^{-1}.
\end{equation}
A single real input to row $j$ of $\Hq$ has complex coefficient of
modulus $1/|\sin 2jq|$. At the three exceptional points $\Yq$ has a
kernel. Write
\[
 c=\cos q,\quad s=\sin q,\quad C=\cos 2q,\quad S=\sin 2q,\qquad
 \Pi(t,y)=P_0(t,\Tq y).
\]
For column $i=1,2$ set $(a_i',b_i')=(200,320),(640,1600)$ respectively,
and form
\begin{equation}\label{eq:UV}
 U_i=\frac{a_i'\cos t/c-b_i'\cos 2t/C}{9},\qquad
 V_i=\frac{a_i'\sin t/s-b_i'\sin 2t/S}{9}.
\end{equation}
The coefficients of the two observations in column $i$ are
$(-1)^{i+1}(U_i\mp V_i)/2$. Hence
\begin{equation}\label{eq:support}
 \max_{\norm y\le1}\Pi(t,y)=\sum_{i=1}^2\max(|U_i|,|V_i|).
\end{equation}
This maximization already includes the entire cube. In particular
the two pure choices give lower bounds $\CL,\SL$ on $L_0$,
where
\begin{equation}\label{eq:linearpeaks}
\begin{aligned}
 P_c&=\frac{840}{9c},& Q_c&=\frac{1920}{9|C|},&
 \CL(\theta)&=P_c+Q_c,\\
 P_s&=\frac{840}{9s},& Q_s&=\frac{1920}{9S},&
 \SL(\theta)&=\sqrt{1-x^2}(P_s+2xQ_s),\\[-2pt]
 &&&& x&=\frac{2}{\sqrt{8+(7c/16)^2}+7c/16}.
\end{aligned}
\end{equation}
For the cosine choice use $\cos t=-\sgn C$. For the sine choice
maximize $\sqrt{1-u^2}(P_s+2uQ_s)$ on $[0,1]$. Its maximum is at
$u=x$, achieved with $\cos t=-x$.

On $(0,1/4)$, $\CL$ is strictly increasing and convex. The maximum
defining $\SL$ is a maximum of nonnegative combinations of decreasing
convex cosecants, with a strictly decreasing first term at an interior
maximizer. Thus $\SL$ is strictly decreasing and convex there.
Define the unique crossing by
\begin{equation}\label{eq:cross}
 \CL(\ts)=\SL(\ts)=L_*,\quad
 .14067711284874531068<\ts<.14067711284874531069.
\end{equation}
Figure~\ref{fig:cross} shows the crossing. The derivatives at $\ts$ satisfy $\CL'>2730$, $\SL'<-2521$.
The support lines of the two convex functions give
\begin{equation}\label{eq:wedge}
 \max(\CL,\SL)\ge L_*+2500|\theta-\ts|\qquad (0<\theta<1/4).
\end{equation}
On the second sector $1/4<\theta<1/2$, $\CL$ equals the strictly
convex function $g(c)=(840/c+1920/(1-2c^2))/9$. Its tangent at
$c=.3807$ has positive slope and intercept exceeding $545$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \fill[ocean!6] (4.44,0) rectangle (7.95,4.42);
 \foreach \y/\lab in {.68/400,2.04/440,3.4/480} {
   \draw[grid] (0,\y)--(12,\y);
   \node[left=3pt] at (0,\y) {$\lab$};
 }
 \draw[cool] (0,4.42)--(0,0)--(12,0);
 \foreach \x/\lab in {0/.12,3/.13,6/.14,9/.15,12/.16}
   {\draw[cool] (\x,0)--++(0,-.07) node[below=3pt] {$\lab$};}
 \node[anchor=west] at (12.25,0) {$\theta$};
 \draw[cool,dashed] (1.5,0)--(1.5,3.568);
 \draw[ocean,densely dotted] (6.20313,0)--(6.20313,2.0287);
 \draw[oxide,line width=1.25pt,dashed] plot coordinates {(0.00000,0.44314) (0.22154,0.48994) (0.44308,0.53736) (0.66462,0.58542) (0.88616,0.63413) (1.10770,0.68350) (1.32924,0.73353) (1.55078,0.78424) (1.77232,0.83564) (1.99386,0.88774) (2.21540,0.94056) (2.43695,0.99410) (2.65849,1.04838) (2.88003,1.10341) (3.10157,1.15920) (3.32311,1.21577) (3.54465,1.27314) (3.76619,1.33130) (3.98773,1.39029) (4.20927,1.45011) (4.43081,1.51078) (4.65235,1.57232) (4.87389,1.63474) (5.09543,1.69805) (5.31697,1.76228) (5.53851,1.82744) (5.76005,1.89355) (5.98159,1.96063) (6.20313,2.02870)};
 \draw[oxide,line width=1.45pt] plot coordinates {(6.20313,2.02870) (6.41016,2.09321) (6.61720,2.15863) (6.82423,2.22495) (7.03126,2.29220) (7.23829,2.36039) (7.44532,2.42955) (7.65235,2.49969) (7.85938,2.57084) (8.06641,2.64300) (8.27344,2.71620) (8.48047,2.79046) (8.68751,2.86580) (8.89454,2.94225) (9.10157,3.01982) (9.30860,3.09854) (9.51563,3.17843) (9.72266,3.25951) (9.92969,3.34182) (10.13672,3.42537) (10.34375,3.51019) (10.55078,3.59631) (10.75781,3.68376) (10.96485,3.77257) (11.17188,3.86275) (11.37891,3.95436) (11.58594,4.04741) (11.79297,4.14193) (12.00000,4.23797)};
 \draw[ocean,line width=1.45pt] plot coordinates {(0.00000,4.15428) (0.22154,4.06427) (0.44308,3.97546) (0.66462,3.88783) (0.88616,3.80137) (1.10770,3.71606) (1.32924,3.63186) (1.55078,3.54877) (1.77232,3.46676) (1.99386,3.38582) (2.21540,3.30592) (2.43695,3.22706) (2.65849,3.14921) (2.88003,3.07235) (3.10157,2.99647) (3.32311,2.92156) (3.54465,2.84760) (3.76619,2.77457) (3.98773,2.70245) (4.20927,2.63124) (4.43081,2.56092) (4.65235,2.49147) (4.87389,2.42288) (5.09543,2.35514) (5.31697,2.28823) (5.53851,2.22215) (5.76005,2.15687) (5.98159,2.09239) (6.20313,2.02870)};
 \draw[ocean,line width=1.25pt,dashed] plot coordinates {(6.20313,2.02870) (6.41016,1.96987) (6.61720,1.91171) (6.82423,1.85421) (7.03126,1.79736) (7.23829,1.74114) (7.44532,1.68555) (7.65235,1.63059) (7.85938,1.57623) (8.06641,1.52248) (8.27344,1.46933) (8.48047,1.41677) (8.68751,1.36478) (8.89454,1.31337) (9.10157,1.26253) (9.30860,1.21224) (9.51563,1.16251) (9.72266,1.11332) (9.92969,1.06467) (10.13672,1.01655) (10.34375,0.96895) (10.55078,0.92187) (10.75781,0.87530) (10.96485,0.82924) (11.17188,0.78367) (11.37891,0.73860) (11.58594,0.69401) (11.79297,0.64991) (12.00000,0.60628)};
 \fill[navy] (6.20313,2.0287) circle (2.1pt);
 \fill[ocean] (1.50,3.5677) circle (1.85pt);
 \node[above=2pt,fill=white,inner sep=1.5pt] at (1.5,3.61) {$1/8$};
 \node[anchor=west,text=ocean,fill=white,inner sep=1pt] at (2.14,3.75) {$\SL$};
 \node[anchor=east,text=oxide,fill=white,inner sep=1pt] at (10.21,3.93) {$\CL$};
 \node[above=4pt,fill=ocean!6,inner sep=1pt] at (6.20313,2.14) {$\ts$};
 \node[anchor=north,text=cool] at (6.18,4.39) {\footnotesize $J$};
\end{tikzpicture}
\refstepcounter{figure}\label{fig:cross}
\FigureCap{Figure~\thefigure}{The two linear peak values intersect at $\ts$. Solid segments
show the larger value. On the shaded interval $J$ it equals the full
linear inverse norm, including mixed data directions. The dot at $1/8$
marks the limiting placement for maximum position tolerance. The curves
are computed from \eqref{eq:linearpeaks}.}
\end{figure}

\subsection{The active parts of the cube}
Take $J=[.1348,.1465]$, $e_0=(1,-1)^\trans$ and the following arcs
and vertices, with time taken modulo $2\pi$.
\begin{equation}\label{eq:arcs}
\begin{array}{lll}
 D_{\CP}& \cos t\le-.98 & v_{\CP}=(-e_0,-e_0),\\
 D_{\SP}^\pm& .46\le-\cos t\le.78,\quad \pm\sin t>0
                  & \pm v_{\SP}=\pm(-e_0,e_0).
\end{array}
\end{equation}
We call $D_{\SP}^+$ the positive sine arc. Time reflection covers the
other one. On $D_{\CP}$ and $D_{\SP}^+$ the responses at the indicated
vertices are respectively
\begin{equation}\label{eq:responses}
 -P_c\cos t+Q_c\cos 2t,\qquad P_s\sin t-Q_s\sin 2t.
\end{equation}

\begin{lemma}[Linear margins]\label{lem:margins}
On $J$, $L_0=\max(\CL,\SL)<457$.
For $t$ outside the arcs in \eqref{eq:arcs}, \eqref{eq:support}
is at most $\max(\CL,\SL)-16$. On each arc its unique maximizing
vertex is the one indicated, and for $\norm y\le1$
\begin{equation}\label{eq:margin}
 \Pi(t,v)-\Pi(t,y)\ \ge\
 \mathfrak d(y,v):=\sum_{\pm}
  \big(20|y_{1,\pm}-v_{1,\pm}|+90|y_{2,\pm}-v_{2,\pm}|\big).
\end{equation}
Here $1,2$ denote column indices, corresponding to $\lambda=1,4$.
At the indicated vertices the $\theta$-derivative on $D_{\CP}$ is
greater than $2000$ and on $D_{\SP}^\pm$ less than $-1500$.
\end{lemma}
\begin{proof}
An interval calculation in \eqref{eq:UV}--\eqref{eq:support} suffices.
Divide $J$ into 48 equal closed panels $[l,r]$ and $|\cos t|\in[0,1]$
into 500 equal closed panels, retaining both signs of $\cos t$.
Enclose $c,s,C,S$ by monotonicity and $|\sin t|$ by the endpoint
square roots. The arc cutoffs are grid endpoints. On the outside
panels subtract the upper bound in \eqref{eq:support} from
$\max(\CL(l),\SL(r))$. On the cosine arc bound
$(-U_i-|V_i|)/2$ from below. On the positive sine arc use
$(V_i-|U_i|)/2$. Reflection exchanges sites. The resulting strict
lower bounds, rounded down, are
\[
 \begin{array}{lrr}
 \toprule
 & i=1 & i=2\\ \midrule
 D_{\CP}&22.0086&98.2292\\
 D_{\SP}^+&21.3646&95.6842\\
 \text{Outside loss}&\multicolumn{2}{c}{19.4400}\\ \bottomrule
 \end{array}
\]
The calculation uses closed boxes, including their boundaries
(see the description of \Code{globalcheck.py} in Section~S2 of the supplement). Thus only the two pure
vertices and the reflected sine vertex can determine $L_0$.
Endpoint evaluation gives the bound $457$. For the derivative estimates
differentiate \eqref{eq:responses}. Lower bounds for the two absolute
values, in the order stated, are
\[
 .92\cdot2\pi Q_c S/C,\qquad
 .625\pi(P_s c/s+4\cdot.46 Q_s C/S).
\]
The signs follow from the arcs and $C>0$.
\end{proof}

\subsection{Excluding other spacings}
Put
\[
 D_k=\frac{(1+.99m)(1-6m)}{1+km},\qquad
 U_k=\frac{(1+3m)(1+6m)}{1-km}.
\]
The following comparison is sharper than \eqref{eq:global} on intervals
away from the singular linear maps.
\begin{lemma}\label{lem:intervals}
On the intervals specified in the table,
\begin{equation}\label{eq:twofactor}
 D_k\max(\CL,\SL)\le L_m(\theta)\le U_k L_0(\theta).
\end{equation}
Here $p_*,r_*$ are lower bounds for $|\sin 2q|,|\sin 4q|$.
\[
\begin{array}{lrrr}
\toprule
\text{Interval}&p_*&r_*&k\\ \midrule
 I_1=[.09,.18]&.535&.770&12\\
 I_2=[.33,.42]&.481&.844&18\\
 I_3=[.12,.15]&.684&.951&9\\ \bottomrule
\end{array}
\]
\end{lemma}
\begin{proof}
Set $\widetilde\xi=\Tq Ry=\Hq\widehat p$ and let $q_{\max}$ be the
largest $q$ on the interval. By \eqref{eq:rotate}, \eqref{eq:H}
and the bound on $\delta$,
\begin{align}
 \one{\widetilde\xi-\xi}
 &\le 2m\big[(b_0+.34b_1)r_1+(b_0+1.34b_1)r_2\big]
 \le kmN(\xi),\label{eq:kerror}\\
 b_0&=\frac{1.62q_{\max}}{\min(p_*,r_*)},\qquad b_1=1/p_*+1/r_* .
 \notag
\end{align}
The last step uses \eqref{eq:N}. Since
$N(\widetilde\xi)\le L_0\norm{Ry}$, this proves the upper bound.

For the lower bound choose an inverse image $\xi^\circ$ of a pure
vertex attaining the larger pure peak, and rescale it to $N(\xi^\circ)=1$.
The ratios of its component magnitudes are $7|C|:16c$ and $7c:8$
respectively. On the indicated intervals $c>.24$, $|C|>.42$.
Using $N\le S_\xi$ shows that both magnitudes exceed $.1$.
On the closed ball $N(\xi-\xi^\circ)\le.05$, choose $\rho=\gamma_2$.
Both chord vectors $w_j=\rho\xi_j/\gamma_j$ have lengths in
$(0,1.05]$. Continuous endpoints are
$-\ii(w_j/|w_j|)\sqrt{1-|w_j|^2/4}\pm w_j/2$.
This defines $\widetilde\xi$ continuously on the ball. The map
$\xi\mapsto\xi^\circ+\xi-\widetilde\xi$ maps it into itself by
\eqref{eq:kerror}, since $18m\cdot1.05<.05$.
Brouwer's theorem gives a real pair with
$\widetilde\xi=\xi^\circ$. Then $N(\xi)\ge1/(1+km)$ and
$Ry=\Yq\xi^\circ$. Apply \eqref{eq:fbound}--\eqref{eq:ybound}
to obtain the claimed lower bound.
\end{proof}

At $1/7\in J$, Lemmas~\ref{lem:margins} and \ref{lem:intervals} give
$L_m(1/7)<445.76\,U_9<454$. At $\tpos$ the lower bound
$\SL(1/8)D_9>484.9D_9>478$ proves \eqref{eq:seven}. For the location
of every minimizer, the trial value $L_m(\ts)$ is less than
$439.668U_9<447.662$. The following exclusions use only scalar
inequalities.
\[
\begin{array}{lll}
 \toprule
 \text{Region}&\text{Linear lower bound}&\text{True lower bound}\\ \midrule
 {[0,1/2]}\setminus(I_1\cup I_2)&L_0>600&L_m>460\\
 I_2&\CL>545&L_m>530\\
 I_1\setminus[.13,.15]&\max(\CL,\SL)>467&L_m>458\\ \bottomrule
\end{array}
\]
For the first row use $\SL(.09)>649,\CL(.18)>611$ in the first
sector and convexity of $g$ in the second. Its values at
$\cos(.33\pi),\cos(.42\pi)$ exceed $600$ and the derivatives there
are positive and negative, respectively. Apply \eqref{eq:global}.
The other rows use \eqref{eq:twofactor} and the inequalities
$\SL(.13)>469$, $\CL(.15)>467$.
Thus any minimizer $\widehat\theta$ on the half-period lies in
$[.13,.15]$. Equations \eqref{eq:wedge} and \eqref{eq:twofactor} give
\[
 |\widehat\theta-\ts|
 \le\frac{L_*}{2500}(U_9/D_9-1)<5.8m .
\]
For the last inequality, clear the positive denominators and bound the
negative coefficients of the resulting polynomial at $m=M$ after
cancelling $m$. All minimizers on the half-period lie in $J$.

\section{Reduction to two nonlinear peak values}\label{sec:vertices}
For the remainder of this section let $\theta\in J$. We first locate
every nearly maximizing pair, before we divide by either individual
chord length. On $J$ one has $q<.461$ and
\begin{equation}\label{eq:Jnumbers}
\begin{gathered}
 .895<c<.912,\quad .410<s<.445,\quad .605<C<.663,\quad
 .749<S<.796,\quad \sin(4q)>.963,\\
 102<P_c<105,\quad322<Q_c<353,\quad
 210<P_s<228,\quad268<Q_s<285 .
\end{gathered}
\end{equation}
By \eqref{eq:N}, $\|\Tq\|_{\infty\to1}<528$. Its
$\theta$-derivative has norm less than $4752$ because the real
and imaginary weights in \eqref{eq:H} have absolute logarithmic
derivatives less than $9$.

\subsection{Localization of the pair}
Use $\rho=e$ for an actual distinct pair. The upper bound
\eqref{eq:twofactor} is finite, so this is allowed.
Put $\eta(y)=\Tq y$. Equations \eqref{eq:kerror} and
\eqref{eq:fbound}--\eqref{eq:ybound} give
\begin{equation}\label{eq:close}
 N(\xi)<463,\quad S_\xi<535,\quad
 \one{\xi-\eta(y)}\le5800m,\qquad |f(t)-\Pi(t,y)|\le8400m .
\end{equation}
Indeed $(1-9m)N(\xi)\le457(1+3m)$.
The last two coefficients are bounded by $9\cdot463+3\cdot528$
and $15\cdot463+3\cdot457$, respectively, comparing first with the
calibrated inverse $\widetilde\xi$.

Order the pair to make a chosen absolute peak positive. Whenever
$f(t)>L_m(\theta)-.01$, the inequalities $D_9\ge1-15m$ and
\eqref{eq:close} imply
\[
 L_0-\Pi(t,y)<15m\cdot457+.01+8400m<16 .
\]
Consequently $t$ is on one of the arcs \eqref{eq:arcs} and
$\mathfrak d(y,v)<16$ at its indicated vertex. The moduli of the
columns of $\Tq$ for a single site are bounded entrywise by
\[
 \begin{pmatrix}200/(9S)&640/(9S)\\
      320/(9\sin 4q)&1600/(9\sin4q)\end{pmatrix}
 <\begin{pmatrix}30&95\\37&185\end{pmatrix}.
\]
In the first coordinate $|\eta_1(y)-\eta_1(v)|\le24$ and in the
second $|\eta_2(y)-\eta_2(v)|\le16\cdot185/90$.
Thus \eqref{eq:close} places every such pair in
\begin{equation}\label{eq:box}
 \mathcal X_v=\{\xi:\ |\xi_1-\eta_1(v)|\le31,\quad
                          |\xi_2-\eta_2(v)|\le40\}.
\end{equation}
At $v_{\CP},v_{\SP}$ the centers are $(-P_c,Q_c)$ and
$(-\ii P_s,\ii Q_s)$. Throughout these boxes $r_1>60$, $r_2>200$
and $S_\xi<600$. The estimates up to this point also cover an initial
difference supported in just one gap.

\subsection{Inversion at fixed chord parameter}
For $\xi\in\mathcal X_v$ let $\sigma\in\{-1,1\}$ and $-1\le a\le1$.
Define the following real chord coordinates
\begin{equation}\label{eq:chords}
\begin{aligned}
 B_2'&=\sqrt{1-a^2},& B_1'&=\frac{\gamma_2r_1}{\gamma_1r_2}B_2',
 & A_2'&=a,& A_1'&=\sigma\sqrt{1-(B_1')^2},\\
 z_j^\pm(0)&=-\ii\frac{\xi_j}{r_j}(A_j'\pm\ii B_j'),&&&
 \rho&=\frac{2\gamma_2B_2'}{r_2}.
\end{aligned}
\end{equation}
Each chord midpoint is orthogonal to its difference, and the second
circle determines the common scale. Since $B_1'\le2m/3$, these formulas
give all pairs in the boxes. At $a=\pm1$ the two angles coincide.
Equation \eqref{eq:secant} with $X(0)=\xi$ defines the continuous
tangent limit there. For intermediate data $y$ in the cube,
$\rho$ normalizes the computed differences and their norm is
$\rho\norm y$.

For prescribed $y$, use \eqref{eq:calibrate} and \eqref{eq:H} to write
the exact inverse equation as
\begin{equation}\label{eq:inverse}
 \xi=\Tq Ry-\mathcal E_\theta(\xi),\qquad
 \mathcal E_\theta=\Hq[\widehat p-d(t)]_{t=\pm q}.
\end{equation}
The notation suppresses the fixed chord parameters.
\begin{lemma}[Inverse estimates]\label{lem:chart}
For $\norm y\le1$, $\mathfrak d(y,v)\le16$, the map in
\eqref{eq:inverse} sends $\mathcal X_v$ into its interior and is a
contraction there in the complex $\ell^1$ norm with constant at most
$67m$. At its unique fixed point the response at fixed time satisfies
\begin{equation}\label{eq:derivatives}
 \begin{gathered}
 |\partial_{y_{1,\pm}}(f-\Pi)|<11,\qquad
 |\partial_{y_{2,\pm}}(f-\Pi)|<43,\qquad
 |\partial_\theta(f-\Pi)|<850 .
 \end{gathered}
\end{equation}
These bounds include $a=\pm1$.
\end{lemma}
\begin{proof}
The extra displacement from $\eta(y)$ is bounded by
$(3\cdot528+9\cdot600)m\le6.984$, by \eqref{eq:kerror}.
Both $24+6.984<31$ and $16\cdot185/90+6.984<40$ hold.
For a unit variation in $\xi$, differentiating \eqref{eq:chords}
bounds the initial angular variation by
\[
 \frac1{60}+\frac{2m/3}{\sqrt{1-(2m/3)^2}}
               \left(\frac1{60}+\frac1{200}\right)<.017
\]
on the first circle and by $1/200$ on the second. At fixed $\xi$
the initial angles are independent of $\theta$. The propagation and
implicit differentiation estimates in \Appref{app:variation} give
\eqref{eq:derivatives} and the contraction. They use only these two
properties of the initial angular parametrization and the unit
circle constraint. Continuity up to $a=\pm1$ follows from the
uniform contraction and \eqref{eq:secant}.
\end{proof}

\subsection{The envelope identity}
Move $y$ along the line segment to $v$, keeping $\sigma,a,t,\theta$
fixed. The segment stays in the region of Lemma~\ref{lem:chart}.
Integrating \eqref{eq:margin} and \eqref{eq:derivatives} gives a gain
in $f$ of at least
\begin{equation}\label{eq:push}
 \mathcal P(y,v)=
 \sum_{\pm}\big(9|y_{1,\pm}-v_{1,\pm}|+
                 47|y_{2,\pm}-v_{2,\pm}|\big).
\end{equation}
At the endpoint $\norm v=1$ and the solution with $|a|<1$ is a real
pair whose data difference has norm $\rho$. Tangent endpoints can be
approached by these solutions at the \emph{same} vertex.

Let $\FC(\theta,m,\sigma,a)$ and $\FS(\theta,m,\sigma,a)$ be the
maxima of $f$ on $D_{\CP}$ and $D_{\SP}^+$ for their prescribed
vertices. Reflection gives the same collection for the negative sine
arc. Denote by $\MC,\MS$ the maxima also over $\sigma,a$.
Pushing any sequence approaching the supremum to the vertices gives
one inequality in
\begin{equation}\label{eq:envelope}
 L_m(\theta)=\max\{\MC(\theta),\MS(\theta)\},\qquad \theta\in J .
\end{equation}
Real pairs and their limits give the reverse inequality. All maxima
defining these two functions are over compact sets. By the derivative
bounds of Lemmas~\ref{lem:margins} and \ref{lem:chart}, for
$\theta'<\theta''$ in $J$,
\begin{equation}\label{eq:slopes}
 \frac{\MC(\theta'')-\MC(\theta')}{\theta''-\theta'}\ge1150,\qquad
 \frac{\MS(\theta'')-\MS(\theta')}{\theta''-\theta'}\le-650 .
\end{equation}
Indeed these estimates hold before maximizing, uniformly in the
parameters. Both functions are continuous. The differences from
$\CL,\SL$ respectively are at most $8.4$ by \eqref{eq:close}.
At the left endpoint of $J$ the difference $\SL-\CL$ exceeds $17$,
and at the right endpoint $\CL-\SL$ exceeds $17$. There is a unique
crossing in $J$. Section~\ref{sec:localize} shows that it is the unique
global minimizer on the half-period. We locate it in $I$ below without
assuming that its Taylor series converges up to $M$.

\section{The worst pairs coalesce}\label{sec:coalescence}
Here and in the next section $\theta\in I$ unless otherwise indicated.
At zero gap width the peak at a vertex is independent of the chord
parameter. For positive $m$ the sine peak first distinguishes chord
lengths in order $m^2$ and the cosine peak in order $m^3$. We need the
signs of these effects for all chord lengths.

\subsection{Analytic equations at both endpoints}
Put $Y_j=\gamma_j Z_j$, $l=\rho^2$ and
$\Omega_j=(\omega_j^+-\omega_j^-)/\rho$. The use of $Y_j$ for a
weighted midpoint is local to the remainder of the proof.
The chord equations and observation equations become
\begin{align}
 l&=4\gamma_2^2(1-a^2)/r_2^2,\qquad
 Y_j(0)=-\ii u_j\xi_j/r_j,\nonumber\\
 u_1&=\sigma\gamma_1\sqrt{1-(\gamma_2/\gamma_1)^2(r_1/r_2)^2(1-a^2)},
        \qquad u_2=a\gamma_2,\label{eq:center}\\
 Y_j'&=\ii\bar\omega_jY_j+\ii l\Omega_jX_j/4,\qquad
 X_j'=\ii\bar\omega_jX_j+\ii\Omega_jY_j,\label{eq:meanflow}\\
 \bar\mu_j&=(a_j+b_j-\re Y_j)/2,\qquad
 \mu^\pm=\bar\mu\mp\rho p/4,\qquad
 \widehat p(\pm q)=BRv_\pm .\label{eq:bc}
\end{align}
In \eqref{eq:center}, $u_1,u_2$ are scalar midpoint coordinates,
independent of the projection functions used in Section~\ref{sec:torus}.
The mean and divided difference of the two velocities are even analytic
functions of $\rho$, hence analytic in $l$ near zero. Also
$\gamma_2/\gamma_1$ is regular at $m=0$. At $m=0$ the initial midpoint
is zero, the solution is $Y=0$, $X_j=\eta_j(v)\ee^{\ii jt}$, and the
linearized data map in $\xi$ is $\Yq$. The analytic implicit function
theorem gives an analytic solution germ, including $a=\pm1$.
For $m>0$ the contraction in Lemma~\ref{lem:chart} gives local
invertibility and identifies the continuation uniquely.

\begin{lemma}[Peak and chord estimates]\label{lem:chord}
On the stated arcs and for all $\sigma\in\{-1,1\}$, $|a|\le1$, the
vertex responses have unique interior maxima with $f''<-688$
throughout the arcs. Their peak values satisfy
\begin{align}
 60m^3&<-\sigma\,\partial_a\FC<175m^3,\label{eq:Cder}\\
 35m^2&<-\partial_a\FS<54m^2,\label{eq:Sder}\\
 \FS(\theta,m,-1,a)-\FS(\theta,m,1,a')&>280m
 \qquad(-1\le a,a'\le1).\label{eq:Ssign}
\end{align}
In particular
\begin{equation}\label{eq:selected}
 \MC=\FC(\theta,m,-1,1),\qquad
 \MS=\FS(\theta,m,-1,-1).
\end{equation}
\end{lemma}

\begin{proof}
We describe the coefficient construction and the finite inequalities
needed for the proof. The verification supplement specifies the
arithmetic and the tests for the omitted terms.

\Lead{Periodic coefficients}
Set $r=m/M$, $z=\ee^{\ii t}$ and $X_j=\xi_j z^j+H_j$.
For a Laurent polynomial $g=\sum_k g_kz^k$ the zero-initial-value
solution of $h'=\ii jh+\ii g$ is
\[
 \mathcal D_jg=\sum_{k\ne j}g_k\frac{z^k-z^j}{k-j}
\]
provided $g_j=0$. This condition holds at every order used here.
Indeed for fixed $|a|<1$ the actual trajectories for small positive
$m$ are $2\pi$-periodic. The Taylor coefficients at $t$ and $t+2\pi$
agree. Inductively the forcing at each order is a Laurent polynomial,
and a nonzero resonant coefficient would add $\ii t g_j z^j$ to
the solution. Each order is polynomial in $a$, so vanishing extends
coefficientwise to both endpoints. This argument supplies an exact
zero independently of numerical enclosures.

With $b_j^0=\bar\omega_j-j$ the two updates are
\begin{equation}\label{eq:iterate}
 \begin{aligned}
 Y_j&=Y_j(0)z^j+\mathcal D_j(b_j^0Y_j+l\Omega_jX_j/4),\\
 H_j&=\mathcal D_j(b_j^0X_j+\Omega_jY_j).
 \end{aligned}
\end{equation}
At order $n$, the first line uses only lower orders of the unknown
state. Once $Y^{[n]}$ is known the second gives $H^{[n]}$. In
\eqref{eq:calibrate} the coefficient of $\delta$ at order $n$ uses
only this midpoint and lower orders of $X$. Thus \eqref{eq:H} at the
base angle yields the coefficient of $\zeta=\xi-\eta(v)$ and then of
$X$. A moving sensor angle $q=q_0+\Delta q(r)$ with $\Delta q(0)=0$
has the same order structure. The phase increment of the homogeneous
term then uses only lower coefficients of $\xi$.

\Lead{Convergence and the true maximum}
For a series in $r^na^pz^k$ use the norm
\begin{equation}\label{eq:weight}
 \wn A=\sum_{n,p,k}(|\re A_{npk}|+|\im A_{npk}|)\,2^p w^{|k|},
 \qquad w=6/5,\qquad \mathfrak t_N(A)=\wn{A_{n>N}} .
\end{equation}
It is submultiplicative. The operator $\mathcal D_j$ costs at most
$1+w^j$. A tail of norm $T_>$ bounds its $a$-derivative by $T_>/2$
on $|a|\le1$, since $p/2^p\le1/2$. For each of six state variables
$(Y_1,Y_2,X_1,X_2,\zeta_1,\zeta_2)$, assign a cap for
$\mathfrak t_N$. Apply the series updates to the known coefficients
and these caps. Each returned tail is at most its cap (supplement,
Sections S3--S4).

To justify this test, begin with the exact Taylor series truncated at
$N$, so each omitted mass is zero. Assume the caps hold through
$L-1$, where $L>N$. The first line of \eqref{eq:iterate} extends the
bound for $Y$ through $L$. Use this longer midpoint and the remaining
shorter truncations to bound $H,\zeta,X$ through $L$. Dropping
higher terms never increases an absolute coefficient sum. The finite
truncations therefore have uniformly bounded mass. Monotone convergence
proves the tail bounds and absolute convergence. The series agrees
with the analytic germ at zero and hence with the unique continued
solution on $0<r<1$. Absolute convergence gives the endpoint $r=1$.
The weight on $a$ permits differentiation up to $a=\pm1$.

Write $f_0$ for the linear response \eqref{eq:responses}.
On $I$, $103<P_c<104$, $334<Q_c<338$, $217<P_s<220$ and
$274<Q_s<278$. The linear maxima are at
$t_0=\pi$ and $t_0=\arccos(-x)$, respectively. On each arc
$f_0''<-760$ and the left and right derivatives at the endpoints
are respectively greater than $200$ and less than $-200$. For example
on the positive sine arc, $u=-\cos t$ gives
\[
 f_0'=-P_su+2Q_s(1-2u^2),\qquad
 f_0''=-\sin t(P_s+8Q_su).
\]
The state test alone gives
$\wn{\sum_j(X_j-\eta_j(v)z^j)}<3$ and $\wn{\zeta_2}<1$.
As $\sup_{k\ge0} k^h/w^k$ is at most $4,24$ for $h=1,2$,
the first two derivative errors are less than $12,72$. This proves the
claim about the true maximum before expanding its location.

Put $d_0=t_{\rm peak}-t_0$ and $\epsilon=f-f_0$. The equation
\begin{equation}\label{eq:shift}
 d_0=-\frac{\epsilon'(t_0+d_0)+f_0'(t_0+d_0)-f_0'(t_0)
                          -f_0''(t_0)d_0}{f_0''(t_0)}
\end{equation}
is triangular in positive powers of $r$. The first term has positive
order in $r$ and the other terms begin at degree two in $d_0$.
The same finite-truncation induction gives $\wn{d_0}<.001$.
Evaluating $f$ at this moving time includes the effect of the peak
displacement on the chord derivative.

\Lead{First nonzero terms}
For the local expansion only, allow $u_1=u,u_2=v',l$ in
\eqref{eq:center} to vary independently and denote the resulting
analytic peak by $\Phi(m,u,v',l)$ at fixed $\theta$ and prescribed
data vertex. Use the finite-time initial value problem for this
extension. Periodicity is required only along the physical family.
Its midpoint variables satisfy
\begin{equation}\label{eq:uv}
\begin{aligned}
 u&=3\sigma m-\frac{3\sigma|\eta_1|^2}{32|\eta_2|^2}(1-a^2)m^3+O(m^4),\\
 v'&=a(3m^2/4+3m^3/8)+O(m^4),\qquad l=O(m^4).
\end{aligned}
\end{equation}
Conjugation and time reversal preserve the cosine vertex and send
$(\sigma,a)$ to $(-\sigma,-a)$. The cosine peak is invariant.
Comparing the coefficients odd under this involution at
$\sigma m,am^2,am^3$ in succession gives
$\Phi_{\CP,u}=\Phi_{\CP,v'}=\Phi_{\CP,mv'}=0$ at the origin.
In particular the $m^3(1-a^2)$ correction in $u$ has no effect at
this order. We obtain
\begin{equation}\label{eq:leaders}
 \partial_a\FC=\tfrac94\sigma m^3\Phi_{\CP,uv'}+\mathcal R_C,\qquad
 \partial_a\FS=\tfrac34m^2\Phi_{\SP,v'}+\mathcal R_S .
\end{equation}

\Lead{Finite certificates}
The low-order recurrence on 256 cosine and 32 sine panels of $I$
encloses the coefficient of $am^3$ in $\FC(-1,a)$ in $(109,123)$,
and of $am^2$ in $\FS(\sigma,a)$ in $(-46,-44)$.
The order-$m$ coefficient in $\FS(-1,a)-\FS(1,a')$ exceeds $350$.
For a peak $F=\sum F_{np}r^na^p$, retain order six and compute
\begin{equation}\label{eq:kbound}
 K(d_*)=M^{-d_*}\left(\sum_{n=d_*}^6\sum_{p\ge1}p|F_{np}|_1
                             +\tfrac12\mathfrak t_6(F)\right),
 \qquad |x+\ii y|_1=|x|+|y|.
\end{equation}
This bounds the corresponding derivative remainder divided by
$m^{d_*}$. Here are upper bounds from the closed panels, with the tail
ratios taken over state and peak displacement.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Branch & Panels & $d_*$ & Tail ratio & $\wn{d_0}$ & $K(d_*)$\\
\midrule
$\CP,\ \sigma=-1$ &8&4& .907 & .000924 & 45072.929\\
$\SP,\ \sigma=-1$ &1&3& .765 & .000355 & 2746.050\\
$\SP,\ \sigma= 1$ &1&3& .981 & .000603 & 3189.244\\
\bottomrule
\end{tabular}
\end{center}
Thus $|\mathcal R_C|\le45500m^4$ by reflection and
$|\mathcal R_S|\le3200m^3$. The full sine remainder after the first
degree is bounded by $30000m^2$ for either sign, using all powers $p$
with no derivative weight and the whole tail. Equations
\eqref{eq:Cder}--\eqref{eq:Ssign} follow since $m\le.001$.
The cosine maximum is attained only at $a=-\sigma$, with the two
choices related by reflection. On the positive sine arc only
$(\sigma,a)=(-1,-1)$ maximizes. This proves \eqref{eq:selected}.
\end{proof}

\subsection{A deficit for every actual pair}
We record a useful fine bound on the linear sine peak.
Endpoint enclosure in \eqref{eq:linearpeaks} on $I$ gives
\[
 \SL<.789(219.21+2\cdot.61516\cdot276.88)<441.731 .
\]
Also $\CL<104+338<443$, so the state bound in
Lemma~\ref{lem:chord} and \eqref{eq:envelope} give $L_m<446$.
If $d/e>L_m-.01$, first apply \eqref{eq:push} with the original
chord parameters. Then integrate \eqref{eq:Cder} or \eqref{eq:Sder}
to the preferred endpoint, reflecting the negative sine arc first.
In addition to $\mathcal P(y,v)$, the loss is at least
$60m^3(1+\sigma a)$ or $35m^2(1+a)$. The original pair satisfies
\[
 1\pm a\ \ge\ (1-a^2)/2=e^2r_2^2/(8\gamma_2^2).
\]
As $r_2>200$ and $\gamma_2<.76m^2$, the two respective lower bounds
on $L_m-d/e$ are strictly greater than
$5\cdot10^5e^2/m$ and $3\cdot10^5e^2/m^2$.
Both exceed $2d^2/m$ since $d<446e$.
All other pairs have deficit at least $.01$, and
$d\le2(\gamma_1+\gamma_2)<6.002m$ implies $d^2/(4m)<.01$.
This proves \eqref{eq:coalesce}. The endpoint construction following
\eqref{eq:push} supplies sequences realizing the limiting values.

\section{The unrestricted optimum and its signed errors}\label{sec:expansion}
We can now locate the global crossing inside $I$ and calculate its
height. The proof uses a polynomial trial spacing evaluated on both
true branches. Only that evaluation needs a convergent series on the
full parameter interval.

\begin{theorem}[Signed design errors]\label{thm:cubic}
Define $p_\theta(m)=\ts+\alpha_1m+\alpha_2m^2$ and
$p_L(m)=L_*+\beta_1m+\beta_2m^2$ by the crossing
\eqref{eq:linearpeaks}--\eqref{eq:cross} and the recursion
\eqref{eq:balance}. Their coefficients, truncated toward zero, are
\[
\begin{array}{c@{\qquad}r@{\qquad}r}
\toprule
 n &[m^n]p_\theta & [m^n]p_L\\ \midrule
 0& .14067711284874531068 &439.667603621856663716\\
 1& .04805746606124702099 &1121.718221281188137398\\
 2& .02890792610155957146 &1472.984214481272486543\\ \bottomrule
\end{array}
\]
Using the exact coefficients, one has
\begin{equation}\label{eq:cubics}
\begin{aligned}
 -.015511&<\frac{\tm-p_\theta(m)}{m^3}<-.01541755,\\
 1962.865&<\frac{\Lm-p_L(m)}{m^3}<1965.526 .
\end{aligned}
\end{equation}
The quadratic Taylor polynomial $p_h$ of the physical spacing
$h_m=T_m\tm$ satisfies $p_h(m)<h_m<T_mp_\theta(m)$.
\end{theorem}

\subsection{Equalizing the two peaks}
At $m=0$ put $A_*=\CL'(\ts)$ and $B_*=\SL'(\ts)$, so that at
$q=\pi\ts$,
\[
 A_*=\frac{\pi}{9}\left(\frac{840s}{c^2}+\frac{3840S}{C^2}\right),
 \qquad
 B_*=-\frac{\pi\sqrt{1-x^2}}{9}
       \left(\frac{840c}{s^2}+\frac{7680x C}{S^2}\right).
\]
The derivative of the maximizing $x$ cancels by stationarity.
We have $A_*-B_*>5252$. The analytic implicit function theorem gives
a unique local crossing of the two selected branches at zero.
For $n\ge0$ write
\[
 p_{\theta,n}=\ts+\sum_{j=1}^n\alpha_j m^j,\qquad
 p_{L,n}=L_*+\sum_{j=1}^n\beta_j m^j .
\]
For $n\ge1$ let $c_n,s_n$ be the coefficients of $m^n$ in the two
peaks \eqref{eq:selected} evaluated along $\theta=p_{\theta,n-1}$.
Changing the trial angle by $\alpha_n m^n$ adds $A_*\alpha_n$ and
$B_*\alpha_n$ to those coefficients. Thus the exact recursion is
\begin{equation}\label{eq:balance}
 \alpha_n=\frac{s_n-c_n}{A_*-B_*},\qquad
 \beta_n=\frac{A_*s_n-B_*c_n}{A_*-B_*}.
\end{equation}
In particular $p_\theta=p_{\theta,2}$ and $p_L=p_{L,2}$.
The first two pairs $(c_n,s_n)$ are enclosed by the following
truncations with error less than a unit in the last place.
\[
 \begin{array}{crr}
 \toprule
 n&c_n&s_n\\ \midrule
 1&990.48207867437005&1242.88919089324107\\
 2&1394.04196006659625&1545.87198244505542\\ \bottomrule
 \end{array}
\]
The movement of the sensors and of the peak both enter $c_2,s_2$.
The same recurrence yields the table in Theorem~\ref{thm:cubic} and
the following additional coefficients, again truncated toward zero.
\[
 \begin{array}{crr}
 \toprule
 n&\alpha_n&\beta_n\\ \midrule
 3&-.01541755295954595632&1962.865243084579086511\\
 4&-.09329586349368563142&2656.121021426172217880\\
 5&-.07473110974877559707&3897.447611127521054228\\ \bottomrule
 \end{array}
\]

\subsection{A uniform estimate along the trial curve}
Let $\widehat\theta=p_{\theta,5}$. Interval evaluation gives
$.1406771<\widehat\theta<.1407253$ on $[0,M]$. Put
$U=\MC(\widehat\theta)$, $V=\MS(\widehat\theta)$.
For each value, use \eqref{eq:iterate}--\eqref{eq:shift} through
order eight with
$q_0=\pi\ts$, $\Delta q=\pi\sum_{j=1}^5\alpha_j m^j$.
All coefficients through degree five agree with $p_{L,5}$ by
\eqref{eq:balance}. The remaining finite data are as follows, with
absolute errors below $.0001$ in the three coefficient columns.
The last column bounds the tail in $r=m/M$.
\[
\begin{array}{crrrr}
 \toprule
 & [m^6]&[m^7]&[m^8]&\mathfrak t_8\\ \midrule
 U&4388.0163&6886.3734&1312.1276&5.182\cdot10^{-18}\\
 V&4196.3142&6946.5499&3494.7738&2.908\cdot10^{-18}\\ \bottomrule
\end{array}
\]
For $Z=U,V,U-V$ set
$J_6(Z)=M^{-6}\big(\sum_{n=6}^8|[r^n]Z|_1+\mathfrak t_8(Z)\big)$.
The tests in \Code{design.py} give $J_6(U-V)/1800<.112$
and $\max(J_6(U),J_6(V))<4401$.

The true crossing has already been proved to exist in $J$. Apply
\eqref{eq:slopes} between it and the trial point. The crossing height
lies between $U$ and $V$ because the branches are oppositely monotone.
It follows that
\begin{equation}\label{eq:fifth}
 |\tm-p_{\theta,5}|<.112m^6,\qquad
 |\Lm-p_{L,5}|<4401m^6 .
\end{equation}
This also places $\tm$ in $I$, proving the unrestricted part of Theorem~\ref{thm:design}.
The argument used the endpoint selection only on $I$ and the slope
bounds on $J$, so the localization is independent of the expansion
of the unknown crossing.

For $u=[0,M]$, interval arithmetic now gives
\[
\begin{aligned}
 R_\theta&:=\frac{\tm-p_\theta}{m^3}
  \ \in\ \alpha_3+u\big(\alpha_4+u(\alpha_5+u[-.112,.112])\big),\\
 R_L&:=\frac{\Lm-p_L}{m^3}
  \ \in\ \beta_3+u\big(\beta_4+u(\beta_5+u[-4401,4401])\big).
\end{aligned}
\]
Substitution gives \eqref{eq:cubics}. For the physical spacing,
\[
 p_h=\pi\left[\ts+\left(\alpha_1+\frac{\ts}{4}\right)m+
      \left(\alpha_2+\frac{\alpha_1}{4}+\frac{9\ts}{64}\right)m^2\right].
\]
Write $D=1+mD^{(1)}$, $D^{(1)}=1/4+mD^{(2)}$ and
$D^{(2)}=9/64+mD^{(3)}$. In the series for $D$, the coefficients
$\binom{2n}{n}^2/16^n$ are positive and decreasing, so
$25/256\le D^{(3)}\le25/(256(1-M))$. Hence
\[
 \frac{h_m-p_h}{m^3}
 =\pi\big(DR_\theta+\ts D^{(3)}+\alpha_1D^{(2)}+\alpha_2D^{(1)}\big)
 \in(.03835,.03874).
\]
This gives $p_h<h_m<T_mp_\theta$ and proves Theorem~\ref{thm:cubic}.

\section{The two peaks at an exact positive difference}\label{sec:finite}
In Section~\ref{sec:vertices}, moving the data to a vertex kept $a$
fixed and allowed $\rho$ to vary. We now fix $\rho=\tau$ in
\eqref{eq:domain}. The final data at the vertex then have exactly the
prescribed norm.

\begin{proposition}[Local crossing]\label{thm:finite}
On $I$, $R_m(\theta,\tau)$ is the larger of an increasing peak
$C_\tau$ and a decreasing peak $S_\tau$. Their respective losses from
$\MC$ and $\MS$ have orders $\tau^2/m$ and $\tau^2/m^2$, with uniform
two-sided bounds in \eqref{eq:losses}. At $\tm$ the first peak is
strictly larger. Their unique crossing $\vt$ is interior to $I$ and
satisfies the preliminary bounds
\begin{equation}\label{eq:move}
 25\,\frac{\tau^2}{m^2}<\tm-\vt<1112\,\frac{\tau^2}{m^2}.
\end{equation}
\end{proposition}

\subsection{The inverse at fixed scale}
Keep two signs $\sigma_j=\pm1$ fixed in \eqref{eq:chords} and use
\[
 B_j'=\frac{\tau r_j}{2\gamma_j},\qquad
 A_j'=\sigma_j\sqrt{1-(B_j')^2}.
\]
On $I$ the bounds on $P_c,Q_c,P_s,Q_s$ and \eqref{eq:box} give
$r_1<251$ and $r_2<378$. Hence $B_1'<.084m$, $B_2'<.504$. The
angular and radial components of a variation in $\xi_j$ are orthogonal.
The derivative of its argument has magnitude $1/r_j$ on a unit
tangential variation, and the change in half-angle contributes
$B_j'/(r_j\sqrt{1-(B_j')^2})$ on a unit radial variation. Consequently
\[
 |\dot\phi_j^\pm(0)|\le
 \frac{|\dot\xi_j|}{r_j\sqrt{1-(B_j')^2}}<.017
 \qquad\big(\one{\dot\xi}=1\big).
\]
At fixed $\xi,\tau$ the initial angles are again independent of
$\theta$. Lemma~\ref{lem:chart} and \eqref{eq:push} therefore apply
with these fixed signs and scale.

Let $C_\tau$ be the cosine peak for signs $(-,+)$, and $S_\tau$ the
positive sine peak for signs $(-,-)$, in both cases at their vertices.
These solutions exist by the same contraction, proving nonemptiness.
The constraint is closed in the compact space of pairs, so the
maximum in \eqref{eq:slice} exists. With first sign negative, the
cosine peak increases with $a$, so the positive second sign wins.
The other equivalent choice follows by reflection. For the sine peak
the first sign is negative by \eqref{eq:Ssign}, and the negative
second sign wins by \eqref{eq:Sder}. The sign comparison uses only
the order of the two candidate values of $a$.

\subsection{The two loss rates}
Each fixed-scale solution belongs to the corresponding family
\eqref{eq:chords} with $a=A_2'$. The uniqueness of the fixed point
in the same box identifies its peak with the value in that family.
The state estimate $\wn{\zeta_2}<1$ gives $r_2<340$ in the cosine
case and $r_2<280$ in the sine case. Since
\[
 \frac{\tau^2r_2^2}{8\gamma_2^2}\le1-|a|
 \le\frac{\tau^2r_2^2}{4\gamma_2^2},
\]
integrating the derivative bounds in Lemma~\ref{lem:chord} gives
\begin{equation}\label{eq:losses}
 \begin{aligned}
 5\cdot10^5\,\tau^2/m&<\MC-C_\tau<10^7\,\tau^2/m,\\
 3\cdot10^5\,\tau^2/m^2&<\MS-S_\tau<2\cdot10^6\,\tau^2/m^2 .
 \end{aligned}
\end{equation}
Both upper bounds are less than $.01$. Thus the larger of
$C_\tau,S_\tau$ exceeds $L_m-.01$. Each is a lower bound on the
constrained maximum because it is a value on an actual pair. Any
strictly larger ratio would lie in the near-maximal region and could
be pushed to a vertex at the fixed scale. The sign comparison would
then bound it by the same larger value. This proves
\[
 R_m(\theta,\tau)=\max(C_\tau,S_\tau).
\]
At $\theta=\tm$, $\MC=\MS$ and $10^7m<3\cdot10^5$, so
$R_m(\tm,\tau)=C_\tau>S_\tau$.

By \eqref{eq:derivatives} the two fixed-scale maxima keep the
opposite slope bounds \eqref{eq:slopes}. Their individual slopes have
absolute value at most $4752+850$. The secant slopes of
$C_\tau-S_\tau$ lie between $1800$ and $11204$.
At $\tm$ the difference lies strictly between
$290000\tau^2/m^2$ and $2\cdot10^6\tau^2/m^2$.
Since $\tm>.14067$ and $1112\tau^2/m^2\le4.448\cdot10^{-9}$, these
estimates give a unique zero in $I$, strictly to the left of $\tm$.
Dividing by the slope bounds gives \eqref{eq:move}. The maximum of
the two branches decreases up to this zero and increases thereafter
on $I$. This proves Proposition~\ref{thm:finite}.

\subsection{The leading loss at the unrestricted optimum}
Fix $m>0$ in the stated range. Let $r_{2,C}$ be the second modulus at
the tangent solution $(-1,1)$ for $\theta=\tm$. In \eqref{eq:center}
the derivative of $l$ at $a=1$ is $-8\gamma_2^2/r_{2,C}^2$.
Analytic inversion in $l$ gives
\begin{equation}\label{eq:sharp}
 \Lm-R_m(\tm,\tau)
 =\frac{r_{2,C}^2\,\partial_a\FC(\tm,m,-1,1)}
             {8\gamma_2^2}\,\tau^2+O_m(\tau^4).
\end{equation}
The coefficient is positive. Its product with $m$ tends to
$-Q_c(\ts)^2\Phi_{\CP,uv'}(\ts)/2>0$ by \eqref{eq:leaders} and
\eqref{eq:width}. Here the derivative of $\Phi$ is taken at zero
midpoint variables, $m=0$ and $l=0$. The fourth-order remainder in
\eqref{eq:sharp} may depend on $m$. Uniformity in both parameters is
provided by \eqref{eq:losses}.

\section{Exact competitors throughout the half-period}\label{sec:global}
We prove \eqref{eq:separation}. A lower bound for $L_m$ by itself
does not produce a pair with $e=\tau$. We construct such pairs
separately for large and moderate linear responses. Throughout this
section $\rho=\tau$, even at intermediate steps where $e\ne\tau$.

\subsection{Directions near the three singular linear maps}
Let $F_0=\max(\CL,\SL)$ from \eqref{eq:linearpeaks} and put
$F_0=\infty$ at $0,1/4,1/2$. For $F_0>600$ we can choose
\[
 N(\xi)=450,\qquad \norm{\Yq\xi}\le .75.
\]
At a regular point scale the winning pure vertex preimage by
$450/F_0$. At the three singular points take respectively
$(0,450\ii),(0,450),(0,450\ii)$ in the kernel. The fraction $1/4$
is singular only for the linear comparison, by \eqref{eq:bad}.
To realize the chosen vector put
\begin{equation}\label{eq:lift}
 b_j^{\rm ch}=\frac{\tau r_j}{2\gamma_j},\qquad
 z_j^\pm(0)=-\ii\frac{\xi_j}{r_j}
    \left(\sigma_j\sqrt{1-(b_j^{\rm ch})^2}\pm\ii b_j^{\rm ch}\right),
 \qquad \sigma_j=\pm1 .
\end{equation}
Use equal phases for a zero component. This is feasible because
$r_j\le N$, $b_1^{\rm ch}\le .15m$ and $b_2^{\rm ch}<450/750$.
Lemma~\ref{lem:compare} gives
\[
 e/\tau\le .75+.49m\cdot450\le.9705,\qquad d/\tau\ge447.3 .
\]
Translate both potentials until a maximum of the absolute difference
is at the first sensor. The distance $d$ is unchanged, while
\eqref{eq:sensor} now forces $e/\tau\ge447.3/120.36>1$.
Continuity gives an intermediate translate with $e=\tau$.
No monotonicity along the translation is required.

\subsection{A fixed-scale inverse at moderate responses}
Suppose $F_0\le600$. From $P_c+Q_c\le600$ and $Q_s\le600$,
\[
 S,\ |C|\ge16/45>.35,\qquad |\sin4q|=2S|C|>.65,\qquad
 c\ge7/29>.24 .
\]
In fact $\min(S,|C|)\ge16/45$ and $S^2+C^2=1$ give the middle
bound. For $q\le\pi/4$ use $S>.35$. On the other side
$q<\pi/2-.24$ and $S>.46$. Consequently
\[
 b_0=\frac{1.62q}{\min(S,|\sin4q|)}<4.86,\qquad
 b_1=\frac1S+\frac1{|\sin4q|}<4.4 .
\]
Choose either pure vertex $v$ in \eqref{eq:arcs} and set
$\eta_R=\Tq Rv$. Each component is the corresponding component of
$\eta(v)$ multiplied by a number in $[1,1+3m]$. Indeed the two
spectral entries contribute with like signs to each component.
The identity $N=\max_t(|d_1(t)|+|d_2(t)|)$ gives
\[
 N(\eta(v))\le N(\eta_R)\le(1+3m)N(\eta(v)).
\]
On the closed ball $\one{\xi-\eta_R}\le20$ we have
\[
 \begin{gathered}
 N<622,\quad S_\xi<720,\quad r_1>73,\quad r_2>193,\\
 b_1^{\rm ch}<.208m,\qquad b_2^{\rm ch}<.83 .
 \end{gathered}
\]
Fix both signs in \eqref{eq:lift}. The equation for the prescribed
data $y=v$ is $\xi=\eta_R-\mathcal E_\theta(\xi)$ as in
\eqref{eq:inverse}. For \emph{every actual chord}, including chords
outside this ball, \eqref{eq:rotate} and the column bound for $\Hq$
give the relative estimate
\begin{equation}\label{eq:relative}
 \one{\mathcal E_\theta}
 \le2m\big[(b_0+.34b_1)r_1+(b_0+1.34b_1)r_2\big]\le22mN(\xi).
\end{equation}
The last step uses $N\ge r_1/\sqrt2+r_2$.
Only on the indicated inversion ball do we use the absolute bound
$\one{\mathcal E_\theta}<14$, which follows from $N<622$.
For example, if $y=0$ the relative bound alone gives
$\one{\xi}\le22mN(\xi)\le22m\one{\xi}$ and hence $\xi=0$.

On this ball the angular variation for a unit variation in $\xi$
is less than $.017$, by the estimate in Section~\ref{sec:finite}
with the present radii. The first estimates in \Appref{app:variation}
apply with $S_\xi<720$. At either sensor,
\[
 \one{\dot X-\dot X^0}
 \le \ee^{1.611m|t|}(1.611+.033S_\xi)m|t|<41m,\qquad
 \one X<724 .
\]
Thus $|\dot\delta|\le[4(1+41m)+.0271\cdot724]m/3<8m$, and
$\|\partial_\xi\mathcal E_\theta\|_{1\to1}\le2(41+16)m/.35<.326$.
The map is a contraction into the ball. Taking the pure vertex with
$N(\eta(v))=F_0$, and using \eqref{eq:relative} at its fixed point,
gives the realized lower bound
\begin{equation}\label{eq:realized}
 R_m(\theta,\tau)\ge(1-6m)F_0/(1+22m).
\end{equation}

\subsection{Strict comparison outside the local interval}
Outside the interior of $J$, $F_0>454$. To the left take $\cos t=-.6$,
$\sin t=.8$ in the sine response. Since $s<.411$ and $S<.750$,
$.8(P_s+1.2Q_s)>454$. To the right up to $1/4$ use $c<.896$ and
$C<.606$ to get $P_c+Q_c>456$. For $1/4<\theta<1/2$ use
\[
 9\CL>1920+420/c+420/c+3840c^2>9\cdot503
\]
by the arithmetic--geometric mean inequality and $420^2\cdot3840>870^3$.
Thus the translation construction and \eqref{eq:realized} give
$R_m>441.56$ outside $J$. At the local crossing, \eqref{eq:losses} and
Theorem~\ref{thm:cubic} give
\[
 R_m(\vt,\tau)\le R_m(\tm,\tau)<\Lm
 <439.668+1122m+1473m^2+1966m^3<441 .
\]

On $J$ the ball just constructed lies in $\mathcal X_v$, since
$\one{\eta(v)}<513$ by \eqref{eq:Jnumbers} and
$20+3m\cdot513<22$. Hence on $I$ it gives the same fixed-scale
vertex solutions by uniqueness. Continue the sine witness at $.14$
to the left in $J$, holding its peak time fixed and the signs equal
to $(-,-)$. Continue the cosine witness at $.141$ to the right with
signs $(-,+)$ in the same manner. Both continuations keep $e=\tau$.
For completeness, $S_\xi<535$ on these balls. At fixed $\xi,\tau$
the initial angles do not depend on $\theta$. By
\Appref{app:variation},
\[
 \|\partial_\xi\mathcal E_\theta\|_{1\to1}<67m,\qquad
 \one{\partial_\theta\mathcal E_\theta}<170mS_\xi,\qquad
 \|\partial_\xi(f-P_0)\|<70m .
\]
We have $\one{\partial_\theta\eta_R}<9(1+3m)513<4700$.
Differentiating the fixed point, the absolute derivative of
$f(t)-P_0(t,\eta_R)$ along either continuation is bounded by
\[
 d_0+70m(4700+d_0)<850,\qquad
 d_0=\frac{(67\cdot4700+170\cdot600)m}{1-67m}.
\]
The linear slopes in Lemma~\ref{lem:margins} retain their signs and
lower magnitudes under the positive calibration factors. Thus the
continued responses increase by at least $650$ per unit distance
outward. They need only be lower bounds for $R_m$ on the two added
intervals. Combining with \eqref{eq:slopes} for the fixed-scale peaks
on $I$ gives \eqref{eq:separation}. This proves the global minimization
and uniqueness assertions in Theorem~\ref{thm:main}.

\section{Dependence on the tolerance}\label{sec:dependence}
\subsection{Loss derivatives and optimization over an interval}
For $i=\CP,\SP$ put
\[
 (s_{\CP},s_{\SP})=(1,-1),\quad (n_{\CP},n_{\SP})=(3,2),\qquad
 \mathcal F_i(\theta,a)=F_i(\theta,m,-1,a),\quad M_i=\mathcal F_i(\theta,s_i).
\]
Here $M_i$ denotes a tangent height, as in \eqref{eq:selected}.
The fixed-scale peaks use $a=s_i(1-z_i)$ with $z_i=1-|a|$. Define
\begin{equation}\label{eq:lossU}
 U_i(\theta,z)=
 \frac{M_i-\mathcal F_i(\theta,s_i(1-z))}{m^{n_i}z},\qquad
 \bbf_i(\theta,z)=\frac{m^2 r_{2,i}(\theta,z)}{2\gamma_2}.
\end{equation}
Here $r_{2,i}=|\xi_2|$ for that vertex solution, and the value at
$z=0$ is taken by continuity. In this and the next section $U_i$
denotes the averaged normalized loss.

Write $w=\tau^2$. In either branch \eqref{eq:center} gives
\begin{equation}\label{eq:wz}
 w=\frac{4\gamma_2^2(2z-z^2)}{r_2^2},\qquad
 w_z=\frac{8\gamma_2^2}{r_2^2}
    \left(1-z-(2z-z^2)\frac{\partial_z r_2}{r_2}\right).
\end{equation}
In $I$ the bound $\wn{\zeta_2}<1$ and the linear vertex moduli give
$273<r_2<340$, with $r_2<280$ on the sine branch.
The weight $2^p$ in \eqref{eq:weight} implies
$|\partial_z r_2|\le1/2$. Since $\sqrt{2z-z^2}<340/750$ at the
prescribed scale, the parenthesis is between $.88$ and $1.01$.
Both heights are therefore analytic in $w$ locally, also at zero.
From \eqref{eq:Cder}, \eqref{eq:Sder} and \eqref{eq:wz},
\[
 0<\partial_w(\MC-C_\tau)<5.2\cdot10^6/m,\qquad
 \frac{550000}{m^2}<\partial_w(\MS-S_\tau)<\frac{2\cdot10^6}{m^2}.
\]
The difference $C_\tau-S_\tau$ has positive $\theta$-derivative
between $1800$ and $11204$. Implicit differentiation gives
\begin{equation}\label{eq:coarse}
 25<-m^2\,\frac{\mathrm d\vt}{\mathrm dw}<1112 .
\end{equation}
For example the lower bound follows from
$(550000-5.2\cdot10^6m)/11204>25$. At the previous minimizing
spacing both heights strictly decrease as the budget increases, so
$\Rm$ strictly decreases. At the new minimizing spacing strict
increase of the diameter at fixed spacing gives strict increase of
$\Dm$. This completes Theorem~\ref{thm:main}.

If $0<\tau_1\le e\le\tau_2\le m^2/500$, the largest possible $d$ at
any spacing is $D_m(\theta,\tau_2)$, by attainment at the upper level.
The worst ratio $d/e$ over this band has its unique half-period minimum
at $\theta_{m,\tau_1}$. Indeed both heights decrease there, and every
other spacing has a strictly larger value already at $\tau_1$.
If $0<e\le\tau_2$ with no positive lower cutoff, the optimum for the
ratio is $\tm$. At $\tm$ the supremum equals $\Lm$ by
\eqref{eq:losses}. At every other half-period fraction
\eqref{eq:separation} gives a positive limiting excess as
$\tau_1\downarrow0$.

\subsection{Normalized differences without cancellation}
From now on write $x=(\tau/m^2)^2$ and $X_{\max}=1/250000$.
The letter $x$ here denotes the squared normalized tolerance.
For $0\le x\le X_{\max}$ set
\begin{equation}\label{eq:Z}
 Z_x(b)=\frac{b^2}{1+\sqrt{1-xb^2}},\quad
 B_i=Z_x(\bbf_i(\theta,z_i)),\quad z_i=xB_i,\quad
 Y_i=U_i(\theta,z_i)B_i .
\end{equation}
These scalar symbols are local to the expansion. The identity for
$z_i$ follows from \eqref{eq:wz} by rationalization. The finite peaks
are $M_{\CP}-m^3xY_{\CP}$ and $M_{\SP}-m^2xY_{\SP}$.
Let $A_i(\theta)$ be the secant slope of $M_i$ between $\tm$ and
$\theta$, interpreted as the derivative when the arguments coincide.
Write $\Gd=A_{\CP}-A_{\SP}$. Subtract the two peak equalities at
$\tm$ and $\vt$ and divide by $m^2x$. At $\theta=\vt$ this gives
\begin{equation}\label{eq:HQ}
 \Gd H=Y_{\SP}-mY_{\CP},\qquad
 Q=A_{\CP}H+mY_{\CP},\qquad
 \Gd Q=A_{\CP}Y_{\SP}-m A_{\SP}Y_{\CP}.
\end{equation}
These formulas extend $H,Q$ to $x=0$. They avoid subtracting nearly
equal optimal values when $\tau$ is very small.

\subsection{The two ranges of angles}
Every $\theta$ between $\vt$ and $\tm$ can be written as
\begin{equation}\label{eq:strip}
 \theta=\ts+\alpha_1m+\lambda m^2,\qquad .024\le\lambda\le.029 .
\end{equation}
This follows from \eqref{eq:move}, \eqref{eq:cubics} and
$.02890<\alpha_2<.02891$. On this wider range, write
\[
 M_i'=a_i^\circ+m d_i^\circ+m^2 e_i^\circ .
\]
Here $a_{\CP}^\circ=A_*$ and $a_{\SP}^\circ=B_*$ from
Section~\ref{sec:expansion}. The same notation for $A_i$ uses the
average of $e_i^\circ$ on the segment. The exact coefficients are
specified by the recurrence below. Fixed numbers in the next two
tables are truncated toward zero with error below one last-place unit.
All intervals and upper bounds are outward.
\[
\begin{array}{lrr}
 \toprule
 &\CP&\SP\\ \midrule
 a_i^\circ&2730.81694402&-2521.37658397\\
 d_i^\circ&8259.80826149&-6210.25223372\\
 e_i^\circ&(20500,21800)&(-9000,-7400)\\
 \text{Upper bound for }|M_i''|&100000&100000\\ \bottomrule
\end{array}
\]
In particular $5200<\Gd<5300$ and $2700<A_{\CP}<2750$.
We already know $\bbf_{\SP}<187$, $B_{\SP}<18200$ and
$U_{\SP}<54$ by the second modulus bound and \eqref{eq:Sder}.
Consequently $H<54\cdot18200/5200<190$ by \eqref{eq:HQ}.
Substituting this improved bound into \eqref{eq:strip} gives
$.0281\le\lambda\le.029$. This order of calculation requires only
angular slopes on the wider range.

Use this narrower range in the rest of the calculation. The chord
ranges are $0\le z\le.11$ for $\CP$ and $0\le z\le.075$ for $\SP$,
since $r_2<340,280$ respectively. To avoid confusing the constants
with the gap endpoints, use $b_i^\circ,p_i^\circ,r_i^\circ$ in
\begin{equation}\label{eq:chordstrip}
 \begin{aligned}
 \bbf_i&=b_i^\circ+m p_i^\circ+m^2 r_i^\circ,\\
 U_{\CP}&=h_0+m v_{\CP}^\circ,\qquad
 U_{\SP}=g_0+m[\omega+\psi(2-z)]+m^2 v_{\SP}^\circ .
 \end{aligned}
\end{equation}
The leading constants $b_i^\circ,p_i^\circ$ are independent of $z$.
We use $\omega=177.84305110\ldots$ and $\psi=3.55815923\ldots$.
\[
\begin{array}{lrr}
 \toprule
 &\CP&\SP\\ \midrule
 b_i^\circ&224.27569761&183.93544578\\
 p_i^\circ&421.79031131&214.04036400\\
 \text{Upper bound for }|r_i^\circ|&591&28\\
 h_0,\ g_0\ \text{respectively}&116.54375400&44.88474775\\
 v_i^\circ&(474,542)&(408,492)\\
 \text{Upper bound for }|\partial_\theta U_i|&140000&200\\
 \text{Upper bound for }|\partial_\theta\bbf_i|&1800&1800\\
 \text{Upper bounds for }|\partial_z U_i|,\ |\partial_z\bbf_i|&.1,\ .334&.1,\ .334\\
 \bottomrule
\end{array}
\]
In particular
$224<\bbf_{\CP}<226$, $183<\bbf_{\SP}<185$,
$116<U_{\CP}<118$ and $44<U_{\SP}<46$.

\subsection{Verification of the coefficients and derivatives}
We give the reduction of these tables to the recurrence
\eqref{eq:iterate}. The supplement records its finite error tests.
Use $r=m/M$, $\rho_0=10^{-5}$, $\Delta=1/4$ and an auxiliary
variable $u$ with weight $2$ as in \eqref{eq:weight}. Starting from
\eqref{eq:strip}, compute four paths for each vertex,
\[
 \begin{array}{lcllc}
 \toprule
 \text{Path}&\lambda&\text{Added to }\theta& a&\text{Order}\\\midrule
 \text{Angle}&[.024,.029]&\rho_0ru&s_i&6\\
 \text{Chord}&[.0281,.029]&0&u&7\\
 \text{Mixed, both signs}&[.0281,.029]&\rho_0ru&a_0\pm\Delta u&6\\
 \bottomrule
 \end{array}
\]
In the last row $a_0\in[.89,1]$ or $[-1,-.925]$ respectively.
Only derivatives at $u=0$ are required for the mixed paths. A small
real neighborhood of each interior $a_0$ suffices for the periodicity
argument. Limits from inside the interval give the endpoints. The
weight controls coefficient sums and imposes no physical requirement
on the whole complex path.

On the first path $[u]\mathcal F_i=\rho_0r M_i'$ and
$[u^2]\mathcal F_i=(\rho_0r)^2 M_i''/2$. This defines the first
table by extraction of powers of $r$. For the mixed paths use
superscripts $+,-$ for the two evaluations, considering the radius as
a function of $a$ before composing with $a=s_i(1-z)$. Then
\[
 \begin{aligned}
 {}[u^2](\mathcal F_i^+-\mathcal F_i^-)
    &=2\rho_0r\Delta\,\partial_{\theta a}\mathcal F_i,\\
 {}[u](\bbf_i^++\bbf_i^-)&=2\rho_0r\,\partial_\theta\bbf_i .
 \end{aligned}
\]
The low-order cancellation in \eqref{eq:leaders} holds throughout
the angular interval. Differentiating it in $\theta$ leaves the first
difference divisible by $r^{n_i+1}$. Averaging
$s_i\partial_{\theta a}\mathcal F_i/m^{n_i}$ over the chord segment
bounds $\partial_\theta U_i$. For a tail of mass $T_>$ extraction of
$[u^p]$ costs at most $2^{-p}T_>$.

For the chord path put $f^i_{np}=[m^na^p]\mathcal F_i$ after
substituting the indicated angular path. Every positive order $n$
has $p<n$. Indeed $a$ enters $u_2$ as $O(m^2)a$, the square root
in $u_1$ through $O(m^2)(1-a^2)$ multiplied by $3m$, and $l$ through
$O(m^4)(1-a^2)$. Products and the triangular inversions preserve the
degree restriction. The coefficient of $m^{n-n_i}$ in $U_i$ is
\begin{equation}\label{eq:geom}
 \sum_{p\ge1} f^i_{np}s_i^p\sum_{j=0}^{p-1}(1-z)^j .
\end{equation}
The leading terms are linear in $a$ by \eqref{eq:leaders}. Thus
$h_0=f^{\CP}_{31}$, $g_0=-f^{\SP}_{21}$,
$\omega=-f^{\SP}_{31}$ and $\psi=f^{\SP}_{32}$.
For $v_i^\circ$ use order four and all higher orders.
The radius expansion follows by applying the same recurrence to
$|\eta_2+\zeta_2|(2b+2-m)/6$ with the spectral $b$ from
\eqref{eq:edges}. Dependence on $a$ starts no earlier than order two.
The geometric sum in \eqref{eq:geom} and its derivative cost at most
$p$ and $p(p-1)/2$. Thus the tail costs at most $T_>/2$ and
$3T_>/8$, respectively, before division by the corresponding power
of $M$. The seven tail substitutions for each path have ratios
below $.958$ for $\CP$ and $.923$ for $\SP$. The supplement details
the finite steps from the integer arrays to both tables.

\section{Cubic design and signed fourth-order errors}\label{sec:cubicfinite}
\subsection{Two normalized expansions}
For clarity, in this subsection alone we suppress the circles on
$a_i^\circ,d_i^\circ,e_i^\circ,b_i^\circ,p_i^\circ,r_i^\circ,v_i^\circ$.
Use $e_i$ for the averaged slope remainder. Thus
$\Gd=g+mg_1+m^2g_2$, with $g=a_{\CP}-a_{\SP}$,
$g_1=d_{\CP}-d_{\SP}$ and $g_2=e_{\CP}-e_{\SP}$.
Set
\[
 Z_i^0=Z_x(b_i),\qquad
 Z_i^1=\frac{b_i p_i}{\sqrt{1-x b_i^2}},\qquad
 u=\omega+\psi(2-xZ_{\SP}^0).
\]
The four coefficients below depend only on $x$. We use $K_0$ for
the leading shift coefficient to distinguish it from the elliptic
integral.
\begin{equation}\label{eq:joint}
 \begin{aligned}
 K_0&=g_0 Z_{\SP}^0/g,\qquad
 K_1=(uZ_{\SP}^0+g_0Z_{\SP}^1-h_0Z_{\CP}^0-g_1K_0)/g,\\
 J_0&=a_{\CP}K_0,\qquad
 J_1=a_{\CP}K_1+d_{\CP}K_0+h_0Z_{\CP}^0 .
 \end{aligned}
\end{equation}
We claim the uniform expansions
\begin{equation}\label{eq:HQexp}
 H=K_0+mK_1+m^2 E,\qquad Q=J_0+mJ_1+m^2 F
\end{equation}
with the following open bounds, including $x=0$ by extension.
\[
\begin{array}{lrrr}
 \toprule
 &\text{Constant}&\text{Linear coefficient}&\text{Remainder coefficient}\\\midrule
 H&(144.56,150)&(-25,-23)&(-2900,-1800)\\
 Q/10^3&(394,410)&(4050,4280)&(18000,25000)\\
 \bottomrule
\end{array}
\]
For the proof put $p=p_i+mr_i$, $s=\sqrt{1-x\bbf_i^2}$ and
$s_0=\sqrt{1-xb_i^2}$. Rationalization and Taylor's formula give
\[
 \begin{aligned}
 B_i&=Z_i^0+m l_i=Z_i^0+m Z_i^1+m^2t_i,\\
 l_i&=\frac{(\bbf_i+b_i)p}{s+s_0},\qquad
 t_i=\frac{b_ir_i}{s_0}+\frac{p^2}{2(1-x\widetilde b_i^2)^{3/2}},
 \end{aligned}
\]
where $\widetilde b_i$ lies between $b_i$ and $\bbf_i$. Thus
$Y_{\CP}=h_0 Z_{\CP}^0+mT_{\CP}$ and
$Y_{\SP}=g_0 Z_{\SP}^0+m(uZ_{\SP}^0+g_0Z_{\SP}^1)+m^2T_{\SP}$.
Multiplication in \eqref{eq:HQ} yields the exact identities
\begin{equation}\label{eq:rem}
 \begin{aligned}
 T_{\CP}&=v_{\CP} B_{\CP}+h_0l_{\CP},\\
 T_{\SP}&=(v_{\SP}-x\psi l_{\SP})B_{\SP}+u l_{\SP}+g_0 t_{\SP},\\
 E&=\big[T_{\SP}-T_{\CP}-g_1K_1-g_2(K_0+mK_1)\big]/\Gd,\\
 F&=A_{\CP}E+d_{\CP}K_1+e_{\CP}(K_0+mK_1)+T_{\CP}.
 \end{aligned}
\end{equation}
The program \Code{law.py} evaluates these expressions on the 128
closed intervals $[j,j+1]X_{\max}/128$, $0\le j<128$, using the full
interval $[0,M]$ for $m$ in every case. The union is enclosed by
\[
 \begin{array}{rlrl}
 -2858.43<&E<-1858.78,&18537038<&F<24250897,\\
 144.53645<&H<149.81639,&394776<&Q<413415.
 \end{array}
\]
The same calculation gives the preceding coefficient table. It uses
no positive lower cutoff on either parameter. A second calculation
on 257 intervals, using the last identity of \eqref{eq:HQ}, is given
in the supplement. This proves the inequalities in \eqref{eq:scaled}.

\subsection{Strict increase of the normalized changes}
At fixed $\theta$ write $Z=Z_x(b)$, $s=\sqrt{1-xb^2}$. Then
$Z_b=b/s$ and $\partial_x Z=b^4/(2s(1+s)^2)$. With $b=\bbf_i$
and $p=Z_b\partial_z\bbf_i$, \eqref{eq:Z} gives
\[
 |xp|<.00034,\qquad B_{i,x}=\frac{\partial_x Z+pB_i}{1-xp},\qquad
 B_{i,\theta}=\frac{Z_b\partial_\theta\bbf_i}{1-xp}.
\]
The second table of Section~\ref{sec:dependence} gives $B_i<27100$,
$|B_{i,\theta}|<460000$, $|z_{i,\theta}|<2$, $0<z_{i,x}<28800$ and
\[
 137\cdot10^6<B_{i,x}<
 \begin{cases}
 414\cdot10^6,&i=\CP,\\
 174\cdot10^6,&i=\SP .
 \end{cases}
\]
Therefore $|Y_{i,x}-U_iB_{i,x}|<.1\cdot28800\cdot27100$ and
\[
 \begin{aligned}
 |Y_{\CP,\theta}|&\le140001\cdot27100+118\cdot460000=:P_{\CP},\\
 |Y_{\SP,\theta}|&\le201\cdot27100+46\cdot460000=:P_{\SP}.
 \end{aligned}
\]
Differentiating the integral average for $A_i$ costs at most
$\sup |M_i''|/2$, so $|\partial_\theta\Gd|\le100000$.
Let $f_1=(Y_{\SP}-mY_{\CP})/\Gd$. At the crossing $f_1=H$, whence
$|\partial_\theta f_1|\le(P_{\SP}+mP_{\CP}+150\cdot100000)/5200<10000$.

We now differentiate along $\theta=\vt$ with prime denoting the
total derivative in $x$. Equation \eqref{eq:coarse} gives
$|\vt'|\le1112m^2$. Hence
\[
 \begin{aligned}
 H'&=(Y_{\SP,x}-mY_{\CP,x})/\Gd+(\partial_\theta f_1)\vt',\\
 Q'&=A_{\CP}H'+(\partial_\theta A_{\CP})\vt'H
                   +m(Y_{\CP,x}+Y_{\CP,\theta}\vt').
 \end{aligned}
\]
The first term of $H'$ lies between $1113400$ and $1554241$, and
the second has modulus at most $11.12$. Substitution yields
\begin{equation}\label{eq:derivlaw}
 1.1\cdot10^6<H'<1.6\cdot10^6,\qquad
 2.8\cdot10^9<Q'<4.5\cdot10^9 .
\end{equation}
All implicit denominators stay positive, so the bounds include the
right derivatives at zero. In particular
$144.5<-m^2\,\mathrm d\vt/\mathrm d(\tau^2)=H+xH'<157$.
This completes Theorem~\ref{thm:design}.

\subsection{The finite-tolerance design}
\begin{theorem}[Uniform cubic formula]\label{thm:finitecubic}
For $x=(\tau/m^2)^2$ use the exact coefficients of
\eqref{eq:balance} and \eqref{eq:joint}. Put
\begin{equation}\label{eq:polyfinite}
 \begin{aligned}
 P_\theta&=\ts+\alpha_1m+(\alpha_2-xK_0)m^2+(\alpha_3-xK_1)m^3,\\
 P_R&=L_*+\beta_1m+(\beta_2-xJ_0)m^2+(\beta_3-xJ_1)m^3 .
 \end{aligned}
\end{equation}
Throughout \eqref{eq:domain},
\begin{equation}\label{eq:fourth}
 \boxed{\begin{aligned}
 -.094&<(\vt-P_\theta)/m^4<-.081,\\
 2550&<(\Rm-P_R)/m^4<2661 .
 \end{aligned}}
\end{equation}
\end{theorem}
\begin{proof}
Use $\vt=\tm-m^2xH$ and $\Rm=\Lm-m^2xQ$.
By \eqref{eq:fifth} and \eqref{eq:HQexp}, the two fourth-order
coefficients belong respectively to
\[
 \alpha_4+m(\alpha_5+m[-.112,.112])-xE,\qquad
 \beta_4+m(\beta_5+m[-4401,4401])-xF .
\]
Use $m\in[0,M]$, $x\in[0,X_{\max}]$ and the enclosures after
\eqref{eq:rem} to obtain \eqref{eq:fourth}.
\end{proof}
The corresponding physical spacing intervals follow by multiplication
by $T_m$, retaining the full period. Reflect in the half-period for
the second spacing. Multiplication by $\tau$ gives the minimum diameter.

\section{Size of the improvement and direct root checks}\label{sec:effect}
For $\theta\in[\vt,\tm]$, apply the bounds $m^3 x P_{\CP}$ and
$m^2 x P_{\SP}$ to the deviations of the two finite slopes from the
tangent slopes in Section~\ref{sec:dependence}. This gives
\[
 2730<\partial_\theta C_\tau<2740,\qquad
 -2529<\partial_\theta S_\tau<-2521 .
\]
The cosine branch is active to the right of the crossing. Hence
\begin{equation}\label{eq:reposition}
 2730<\frac{R_m(\tm,\tau)-\Rm}{\tm-\vt}<2740 .
\end{equation}
The difference of the two optimal amplification values is
$\Lm-\Rm=m^2xQ$. Keeping the old spacing accounts for
$\Lm-R_m(\tm,\tau)=m^3xY_{\CP}(\tm)$. Its share is at most
$118\cdot27100\,m/394000<.009$. Equivalently,
\[
 \frac{R_m(\tm,\tau)-\Rm}{\Lm-\Rm}>.991 .
\]
The denominator is the small difference between two optimal
amplifications. The percentage measures the share of that difference
attributable to changing the spacing. It gives no percentage reduction
in the overall risk.

\begin{example}[The unrestricted spacing at the upper endpoint]\label{ex:sample}
At $m=.001$ the independent Abel equations in the supplement give
the following truncations, each with error below $10^{-24}$,
\[
 \begin{aligned}
 \tm&=.140725199207221735673670129589\ldots,\\
 h_m&=.442211839531064687666297457074\ldots,\\
 \Lm&=440.790796792877598974915014889689\ldots .
 \end{aligned}
\]
With $\tau=2\cdot10^{-9}$ at that spacing, the losses lie in
\[
 \begin{aligned}
 \Lm-C_\tau&\in [1.2485623215941168,1.2485623215941170]\,10^{-8},\\
 \Lm-S_\tau&\in [3.168079558454226566,3.168079558454226567]\,10^{-6}.
 \end{aligned}
\]
The first is the actual deficit $\Lm-R_m(\tm,\tau)$. This endpoint
calculation is a check independent of the uniform Fourier estimates.
\end{example}

\begin{example}[The optimized finite spacing]\label{ex:joint}
At the same $m=.001$ and $\tau=2\cdot10^{-9}$ the direct joint
Abel equations give the following truncations,
\[
 \begin{aligned}
 \vt&=.14072519860806132373\ldots,&
 T_m\vt&=.4422118376482758948\ldots,\\
 \Rm&=440.79079513923284509\ldots,&
 \Dm&=8.8158159027846569\ldots\cdot10^{-7}.
 \end{aligned}
\]
The optimal fraction moves by about $5.992\cdot10^{-10}$, and the
difference $\Lm-\Rm$ is about $1.654\cdot10^{-6}$.
The verification supplement describes the 35-variable equations
and a separate 25-variable calculation using only the left, right
and peak angles. The tests certify particular roots. The continuous
range in \eqref{eq:domain} is covered by the preceding proofs.
\end{example}

\appendix
\section{Velocity bounds on the complete gap rectangle}\label{app:vel}
Take $\mu_1=E_1+u\gamma_1$, $\mu_2=E_3+v\gamma_2$ with
$0\le u,v\le1$. Put $A_0=3-3um$ and $h_0=3m/(3+v\gamma_2)$.
Direct substitution into \eqref{eq:angle} gives
\begin{equation}\label{eq:speedsq}
\begin{aligned}
 \omega_1^2&=D^2(1+(3u-2)m+\gamma_2)
       \frac{A_0(A_0+\gamma_2)}{(A_0+v\gamma_2)^2},\\
 \omega_2^2&=D^2(4-2m+(1+v)\gamma_2)
       \frac{1-h_0}{(1-uh_0)^2}.
\end{aligned}
\end{equation}
For $0\le t\le M$, squaring shows
$1+t/2\le(1-t)^{-1/2}\le1+t/2+t^2$.
Integrate with $t=m\sin^2\phi$ to get
$1+m/4\le D\le1+m/4+m^2$.
The two final factors in \eqref{eq:speedsq} lie in
$[1-m^2/2,1+m^2/2]$ and $[1-m,(1-m)^{-1}]$, respectively.
For example the first is between $(1+\gamma_2/A_0)^{-1}$ and
$1+\gamma_2/A_0$. Comparing the resulting polynomials with
$(1\pm.8m)^2$ and $(2\pm1.1m)^2$ gives the speed bounds in
\eqref{eq:vel}. The supplemental scalar check cancels the zero
constant term before interval evaluation.

Write $g_0=3(1-M)$. Off the diagonal,
$|\partial_{\mu_k}\omega_j|=\omega_j/(\mu_2-\mu_1)$.
On the diagonal, differentiate $\log\omega_j$. For example
the contributions of the opposite gap to the first row combine as
\[
 \frac1{\mu_2-\mu_1}-\frac12
       \left(\frac1{E_3-\mu_1}+\frac1{E_4-\mu_1}\right).
\]
Its modulus is bounded by $\gamma_2/g_0^2$. The second row uses
$\gamma_1/g_0^2$. Consequently
\[
 \begin{aligned}
 |\partial_{\mu_1}\omega_1|
 &\le(1+.8M)\left(\frac1{2(1-2M)}+\frac{M^2}{g_0^2}\right)<.51,\\
 |\partial_{\mu_2}\omega_2|
 &\le(2+1.1M)\left(\frac1{2(4-2M)}+\frac{3M}{g_0^2}\right)<.26.
 \end{aligned}
\]
These estimates prove \eqref{eq:vel} throughout the rectangle and
apply along every segment used in \eqref{eq:secant}.

\section{Variations of the nonlinear inverse}\label{app:variation}
We provide the bounds used for both chord parametrizations. A dot
denotes a variation of the initial complex difference with
$\one{\dot\xi}=1$. The initial angular variation has maximum norm
less than $.017$. The row sums of the angular Jacobian are bounded
by $.68(3+M)m/2$ from \eqref{eq:vel}. Propagation through $|t|\le\pi$
therefore gives
\[
 \norm{\dot\phi^\pm}<.0171,\quad
 \one{\dot\mu^\pm}<.0271m,\quad
 \norm{\dot\omega^\pm}<.019m,\quad
 \norm{\dot Z}<.0171 .
\]
The first two orders of partial derivatives of $\log\omega_j$ are
bounded, respectively, by
$1/(2(1-2M))+2/g_0<1.2$ and
$1/(2(1-2M)^2)+2/g_0^2<.75$.
All second derivatives of $\omega_j$ are then bounded by $10$.
Differentiation in the segment integral gives
$|\dot M_{jk}|\le.28m$. For the operator used in
Lemma~\ref{lem:compare} we thus have
\[
 \|\dot\Lc\|_{1\to1}\le
 m\big(.019+.766\cdot.0171+.28(3+M)m/2\big)<.033m .
\]
The propagator from $s$ to $t$ has norm at most
$\exp(1.611m|t-s|)$. Apply variation of constants to the varied
initial vector and the forcing $\dot\Lc X$ to obtain
\[
 \one{\dot X-\dot X^0}\le
 \ee^{1.611m|t|}(1.611+.033S_\xi)m|t| .
\]
On $J$ with $S_\xi<600$ this is at most $22m|t|$.
Use $70m$ for a complete period about zero and $11m$ at the two
sites. At the sites $\one X<601$, whence
\[
 |\dot\delta|\le [4(1+11m)+.0271\cdot601]m/3<7m,\qquad
 \|\partial_\xi\mathcal E_\theta\|_{1\to1}\le
 \frac{2(11+14)m}{.749}<67m .
\]
This proves the contraction assertion of Lemma~\ref{lem:chart}.

Next hold $\xi$ fixed. Only the interpolation weights and the
evaluation times depend on $\theta$. For $|t|\le q<.461$,
\[
 \one{\partial_t(X-X^0)}\le3.4mS_\xi,\qquad
 \norm{\partial_t\mu^\pm}\le1.51m,\qquad
 |\partial_t\delta|\le3.2mS_\xi .
\]
The first inequality follows from
$2\cdot1.62q+1.611(1+1.62mq)<3.4$, the second from
$\gamma_j\omega_j/2$, and the third by differentiating
\eqref{eq:calibrate}, using
$\one{\partial_t X}\le(2+1.611m)(1+1.62mq)S_\xi$.
We get $\one{\widehat p-d(t)}\le3.5mS_\xi$ and
$\one{\partial_t(\widehat p-d(t))}\le10mS_\xi$.
The logarithmic derivative bound $9$ for the weights in \eqref{eq:H}
gives
\[
 \one{\partial_\theta\mathcal E_\theta}
 \le\frac{2(9\cdot3.5+10\pi)}{.749}\,mS_\xi<170mS_\xi .
\]

Finally let $A_i^*=67,280$ for the two column sums used to derive
\eqref{eq:box}. Implicit differentiation of \eqref{eq:inverse}
bounds the derivatives of $\xi-\eta(y)$, with respect to one data
coordinate and to $\theta$, by
\[
 d_i^*=\frac{70m A_i^*}{1-67m},\qquad
 d_\theta^*=\frac{(70\cdot4752+170\cdot600)m}{1-67m}.
\]
Here $70m$ is the sum of the $67m$ derivative correction and the
$3m$ diagonal calibration correction. The derivative error in $f$
relative to $\Pi$ is at most $d_i^*+70m(A_i^*+d_i^*)$, bounded by
$11,43$ respectively. The spacing error is at most
$d_\theta^*+70m(4752+d_\theta^*)<850$.
All estimates hold along the entire segment to the selected vertex.
This completes the proof of \eqref{eq:derivatives}.

\section*{Computational material and disclosure}
\addcontentsline{toc}{section}{Computational material and disclosure}
The analytic arguments in this paper identify the quantities enclosed
by the interval calculations. The \emph{Verification supplement} describes
the methods and reports the bounds. It gives a second computation of the unrestricted
remainders by real Abel integrals, a separate extraction of the
finite-tolerance bounds from the same Fourier arrays and independent
systems for Examples~\ref{ex:sample} and~\ref{ex:joint}. The Python
programs and raw output files are not included.

\Lead{AI use and author review}
OpenAI ChatGPT drafted most of the manuscript and supplement, helped
typeset both, and assisted with the derivations, literature checks and
construction and verification of the computational certificates.
Rui Hao reviewed the overview and the statements of the results but has not
checked the proofs in full. The separate AI-assisted verification runs
do not constitute external peer review.

\end{document}


\thispagestyle{opening}
\begin{center}
{\fontsize{21}{25}\selectfont\bfseries\color{navy}Verification supplement\par}
\vspace{5pt}
{\large Two-point recovery and optimal spacing\\on a two-gap Lam\'e isospectral torus\par}
\Byline
\end{center}
\noindent
This supplement gives the finite calculations behind the recovery
and design estimates. We use $0<m\le M=10^{-3}$, $r=m/M$,
$I=[.14,.141]$ and $J=[.1348,.1465]$. The positive tolerance is
$0<\tau\le m^2/500$ and the squared normalized tolerance is
$x=(\tau/m^2)^2$. The diameter and exact-level optimization cover
the full half-period. The two-peak formula for the constrained
maximum is used on $I$. The calculations at zero parameter or zero
normalized tolerance refer to limits.
\Rights

\section{Verification procedure and scope}\label{sec:replay}
This supplement describes the computations and reports selected enclosures.
The verification programs, raw output files and replay report are not
included. The commands below document the procedure used with the
separate programs and data. The calculations used CPython 3.12 with assertions
enabled and only the standard library.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
\textbf{Command} & \textbf{Purpose}\\ \midrule
\verb|python3 -B checks/verify.py| & Full replay\\
\verb|python3 -B checks/verify.py --fast| & Digests and outer checks\\
\verb|python3 -B checks/consequences.py --m 1/1000| & Unrestricted optimum\\
\verb|python3 -B checks/calculator.py --m .001 --tau 2e-9| & Finite optimum\\
\bottomrule
\end{tabular}
\end{center}
The first command checks 51 program and data digests. It copies the
Python sources to an empty temporary directory and runs four stages
of 17, 5, 1 and 1 calculations. Each stage reads only fresh outputs
of earlier stages. The verifier compares the 24 JSON records with their
archived counterparts and tests six inadmissible calculator inputs.
The verification run reproduced all 24 records byte for byte.
The verifier records the results in \Code{REPLAY.json}. A successful full run
gives \Code{status} equal to \Code{PASS} and \Code{full_replay} equal
to \Code{true}. The short check reads the saved coefficient balls and
root data.

The analytical steps in the paper identify the spectrum and the
collision set, realize the chords, reduce the optimization to vertices,
prove the structural zeros and justify the infinite tails. The
programs check finite inequalities and root enclosures used in those
arguments. The two extractions of finite-tolerance bounds share raw
Fourier balls. The two direct Abel calculations of the joint crossing
use separate systems, arithmetic and starting values.

The final section relates the records to the programs and explains the
physical units. The last two commands use the stored coefficient bounds.

\clearpage
\section{Elementary bounds and the observation cube}\label{sec:elementary}
\subsection{Real intervals}
In \Code{bounds.py} each interval has endpoints in $10^{-55}\Z$.
A rational endpoint is rounded down by integer division and rounded up
by negating the floor of its negative. Products take the four endpoint
products. Division requires the divisor to avoid zero. Square roots
use the integer square root with one extra unit on the upper endpoint.
For $\pi$ the code uses $16\arctan(1/5)-4\arctan(1/239)$, with the
alternating remainder after 44 terms. Sines and cosines retain powers
below 60 and add $|x|^{60}/60!$ on both sides. Monotonicity gives
intervals for the trigonometric factors on the panels in use.

In \Code{scalar_check.py}, put $D_-=1+m/4$ and $D_+=D_-+m^2$.
The four differences below suffice for the speed estimates in
Appendix A of the paper.
\begin{equation}
\begin{aligned}
 &D_-^2(1-2m)(1-m^2/2)-(1-.8m)^2,\\
 &(1+.8m)^2-D_+^2(1+m+m^2)(1+m^2/2),\\
 &D_-^2(4-2m)(1-m)-(2-1.1m)^2,\\
 &(2+1.1m)^2(1-m)-D_+^2(4-2m+2m^2).
\end{aligned}
\end{equation}
Each has zero constant term. For $p=\sum_{i\ge1}p_i m^i$, a lower
bound for $p/m$ is $p_1+\sum_{i\ge2}\min(0,p_i)M^{i-1}$. The four
bounds exceed $.097,.096,.398,.193$, respectively. The same sign
test after clearing denominators proves
$439.668(U_9/D_9-1)<2500\cdot5.8m$, in the notation of the paper.
The program also checks the column and derivative estimates, including
the fine bound $\SL<441.731$ used for coalescence.

\subsection{Closed panels for the support function}
For $q=\pi\theta$ write $c=\cos q$, $s=\sin q$, $C=\cos2q$,
$S=\sin2q$. The program \Code{globalcheck.py} uses a separate
$10^{-88}$ endpoint grid from \Code{timeaudit.py}. Take the 48 equal
closed panels of $J$. For each of the 500 intervals $[i/500,(i+1)/500]$
of $u=|\cos t|$, take both signs of $z=\cos t$ and set
$w=\sqrt{1-u^2}$. The absolute support is unchanged by reversal of
time. For $(a,b)=(200,320),(640,1600)$ the two inputs are
\[
 U=\frac{az/c-b(2z^2-1)/C}{9},\qquad
 V=\frac w9\left(\frac a s-\frac{2bz}S\right).
\]
On the negative-$z$ cosine and sine arcs evaluate
$(-U-|V|)/2$ and $(V-|U|)/2$, respectively. On all remaining
rectangles subtract the sum of the two interval upper bounds on
$\max(|U|,|V|)$ from $\max(\CL(l),\SL(h))$ for the panel $[l,h]$.
The arc boundaries coincide with panel endpoints, which both
neighboring panels include. The lower endpoints returned are
\[
\begin{array}{lrr}
\toprule
 &\lambda=1&\lambda=4\\\midrule
 \text{Cosine margin}&22.0086992&98.2292439\\
 \text{Sine margin}&21.3646432&95.6842633\\
 \text{Loss outside the arcs}&\multicolumn{2}{c}{19.4400769}\\\bottomrule
\end{array}
\]
These 48000 rectangles control a continuum of times and spacings.
The support formula has already maximized over all four normalized
observations. The angular cover is independent of the oscillator
calculations below.

\clearpage
\section{The Fourier recurrence and its error bounds}\label{sec:Fourier}
\subsection{Stored complex coefficients}
In \Code{fourier.py}, let $z=\ee^{\ii t}$ and set $w=6/5$. Each term
$r^n a^p z^k$ carries integers $(x,y,e)$ and represents a coefficient in
\[
 \left\{\frac{x+\ii y}{\Grid}+\delta:\ \md{\delta}\le e/\Grid\right\},
 \qquad \Grid=10^{54},\qquad
 \md{\delta}=|\re\delta|+|\im\delta|.
\]
For a product of centers $(x,y)$ and $(u,v)$, divide $xu-yv$ and
$xv+yu$ by $\Grid$ with downward rounding and nonnegative remainders
$d,h$. If the input radius integers are $e,f$, the new radius integer is
\[
 \left\lceil
 \frac{e(|u|+|v|)+f(|x|+|y|)+ef+d+h}{\Grid}
 \right\rceil.
\]
This follows from submultiplicativity of $\md{\cdot}$. Add the radii
when adding separate contributions to one monomial. Taking the real
part pairs modes $k,-k$ by conjugation. It does not increase the
weighted norm. The order-$n$ mass $A_n$ of a series $A$ is bounded
by summing $(|x|+|y|+e)2^p w^{|k|}/\Grid$ at that order.
All upper bounds are rounded up. Write $A_>$ for the mass beyond
the retained order $N$, and $\wn A=\sum_{n=0}^N A_n+A_>$ when
using bounds for the masses.

\subsection{Positive orders and tails}
The product tail has the upper bound
\begin{equation}\label{eq:product}
 A_>B_>+A_>\sum_{j=0}^N B_j+B_>\sum_{i=0}^N A_i
          +\sum_{\substack{0\le i,j\le N\\i+j>N}} A_i B_j .
\end{equation}
For $\lambda=-1,\pm1/2$, suppose $A$ has lowest degree $d\ge1$ and
$\wn A<1$. Compute $(1+A)^\lambda$ through power
$k=\lfloor N/d\rfloor$ of $A$ using \eqref{eq:product}. Add
$\wn A^{k+1}/(1-\wn A)$ to the tail because each binomial coefficient
has modulus at most one. If only a positive tail is present, take $k=0$.
All required norm inequalities are tested in the tail calculation.

The spectral inputs use
\[
 b=(1-m+m^2)^{1/2},\quad
 \frac{\gamma_2}{\gamma_1}=\frac{m}{2b+2-m},\quad
 D=\frac{T_m}{\pi}=\sum_{j\ge0}
             \frac{\binom{2j}j^2}{16^j}m^j .
\]
The period series follows by integrating the binomial expansion of
$(1-m\sin^2 u)^{-1/2}$. Its omitted mass is at most
$M^{N+1}/(1-M)$. For $\xi_j=\eta_j+\zeta_j$ use the relative change
\[
 \frac{|\xi_j|^2}{|\eta_j|^2}-1
  =\frac{2\re(\overline{\eta_j}\zeta_j)+(\re\zeta_j)^2+(\im\zeta_j)^2}
          {|\eta_j|^2}.
\]
It has zero constant term, and $|\eta_j|$ is bounded away from zero
on every panel. The inverse length and the two chord midpoints can thus
be computed by the same binomial rule.

\subsection{Mean and difference of the velocities}
Represent $u+\rho v$ by $(u,v)$ with $\rho^2=l$ as in the paper. Then
\[
 (u,v)(x,y)=(ux+lvy,uy+vx).
\]
For $A$ of positive order, the principal square root and reciprocal
of $(1+A,B)$ are
\begin{equation}
\begin{aligned}
 &(H,B/(2H)),&&H=\sqrt{1+A}
       \sqrt{\frac{1+\sqrt{1-lB^2/(1+A)^2}}{2}},\\
 &(J_0,-BJ_0/(1+A)),&&J_0=(1+A)^{-1}
                    \big(1-lB^2/(1+A)^2\big)^{-1}.
\end{aligned}
\end{equation}
The formulas follow by multiplication. In each of the three spectral
factors of $D_j(\mu_j)$ divide by its nonzero value at zero parameter.
Use $(\bar\mu_j,-p_j/4)$ for $\mu_j^+$. After restoring the constants,
forming the gap denominator and multiplying by $D$, the resulting pair
is $(\bar\omega_j,\Omega_j/2)$. In particular $B$ in this calculation
can have a constant term. The expression $lB^2$ has positive order.
No division by a vanishing chord is performed.

\subsection{Updating the sensor equations}
Use the notation of Sections 3 and 6--8 of the paper. At the vertex $v$ set
$\eta=\mathcal H_{q_0}Bv$ and $X_j=H_j+(\eta_j+\zeta_j)z^j$,
where $H_j$ is the forced part with zero initial value and $B$ here
is the inverse calibration matrix of the linear problem. Put
$t_\epsilon=\epsilon(q_0+\Delta q)$, $\epsilon=\pm1$,
$\kappa_1=1,\kappa_2=-1$. After the two differential updates the
sensor correction is
\begin{equation}\label{eq:correction}
\begin{aligned}
 d_{j,\epsilon}
  &=[B(R-\mathrm{Id})v_\epsilon]_j-\kappa_j\delta(t_\epsilon)
       -\re H_j(t_\epsilon)\\
  &\hspace{1em}{}-\re\left[\xi_j\ee^{\ii j\epsilon q_0}
                  (\ee^{\ii j\epsilon\Delta q}-1)\right],\\
 \zeta&=\mathcal H_{q_0}d,\qquad
 \delta=\big[(2m+\gamma_2-\re Y_2)p_1+(5m-\re Y_1)p_2\big]/6 .
\end{aligned}
\end{equation}
The residual displacement $\Delta q$ is either zero or a polynomial
without constant term. Thus the last term at order $n$ uses only
orders below $n$ of $\xi$. The same property holds for $p$ in
$\delta$. The Fourier antiderivative on a nonresonant term sends
$z^k$ to $(z^k-z^j)/(k-j)$. Its tail multiplier is at most $1+w^j$.
The vanishing of the resonant terms uses the physical periodicity proved
in the paper. The program checks that each discarded retained
coefficient ball contains zero.

\subsection{Moving times}
For a time shift $d$ of positive order put $A=\wn d\le1/20$.
For a retained mode, expand $\exp(\ii kd)$ to degree $N$ in $d$.
After $h=0,1$ time derivatives add the following bound, multiplied by
the original coefficient bound and $2^p$, to the convolution tail.
\begin{equation}\label{eq:knownphase}
 |k|^h\,\frac{(|k|A)^{N+1}}{(N+1)!}\,(1-|k|A/64)^{-64}.
\end{equation}
The test $|k|A<64$ makes the last factor an upper bound on
$\exp(|k|A)$. The calculation takes the real part at the base phase
before summing, so $|\re(z_0^k u)|\le\md{u}$ for $|z_0|=1$ suffices.

For an unknown tail, $\log w>1/6$ implies
$\sup_{k\ge0} k\exp(kA)w^{-k}<4$. The multipliers for values,
first derivatives and value increments are respectively $1,4,4A$.
For the increment use $\exp(kA)-1\le kA\exp(kA)$. The last line of
the first expression in \eqref{eq:correction} requires this increment
bound. At fixed time the first two derivative multipliers $4,24$ in
the paper follow by maximizing $x^h\exp(-x/6)$ on $x\ge0$.

\section{Finite substitutions for the chord and the design}\label{sec:caps}
\subsection{A test for the whole chord}
The value of $a$ ranges over $[-1,1]$. It remains a polynomial
variable in each retained order, including at the endpoints.
\Code{leading.py} divides $I$ into 256 equal closed panels for
$\CP$ and 32 for $\SP$. The resulting hulls, enlarged outward, are
\[
\begin{array}{lr}
\toprule
 \text{Coefficient}&\text{Interval}\\ \midrule
 {}[am^3]\FC(-1,a)&[109.81885,122.90986]\\
 {}[am^2]\FS(\pm1,a)&[-45.64439,-44.18998]\\
 {}[m](\FS(-1,a)-\FS(1,a')) &[352.15888,377.43200]\\ \bottomrule
\end{array}
\]
The powers that occur at these orders are determined by the analytic
argument in Section 8 of the paper. In particular interval containment
of zero alone would not establish a structural zero.

The order-six run \Code{chords.py} uses the following upper bounds on
the omitted weighted masses. Its eight equal cosine panels use
$\sigma=-1$. Each sine sign uses all of $I$ in one panel.
\begin{equation}\label{eq:caps}
\begin{array}{crr}
\toprule
 \text{Variable}&\CP&\SP\\ \midrule
 Y_1&7\cdot10^{-12}&4\cdot10^{-11}\\
 Y_2&8\cdot10^{-15}&7\cdot10^{-14}\\
 X_1&2.5\cdot10^{-8}&2.5\cdot10^{-7}\\
 X_2&2.1\cdot10^{-8}&1.4\cdot10^{-7}\\
 \zeta_1&1.7\cdot10^{-8}&1.7\cdot10^{-7}\\
 \zeta_2&1.2\cdot10^{-8}&9\cdot10^{-8}\\
 t_{\rm peak}-t_0&2\cdot10^{-10}&2\cdot10^{-9}\\ \bottomrule
\end{array}
\end{equation}
For the first six rows, substitute the caps once into the updates.
In the second differential equation and the data update use the
original caps for $Y$, once the first two output bounds have passed.
This is the two-step induction on the truncation order in the paper.
The propagation order is essential because $Y^{[n]}$ may already
enter $X^{[n]}$. Each record contains the caps, the returned bounds
and the order-by-order masses in units of $\Grid^{-1}$.

\subsection{Locating the moving maximum}
Set $X^+=X_1+X_2-\eta_1 z-\eta_2 z^2$ in this subsection.
For the cosine and the two sine cases, respectively, the mass of
$X^+$ is below $2.513,2.160,1.846$ and the mass of the second initial
correction $\zeta_2$ is below $1$. The bounds on $f_0''$ and on the
endpoint slopes follow directly from the coarse amplitudes. For
example a lower bound for $-f_0''$ on the sine arc is
\[
 .625(217+8\cdot.46\cdot274)>760 .
\]
The cosine bound uses $103\cdot.98+4\cdot334(2\cdot.98^2-1)>760$.
The fixed-time derivative estimates of Section~\ref{sec:Fourier}
therefore give strict concavity and an interior critical point on each
arc before any evaluation at a moving time.

Let $d=t_{\rm peak}-t_0$ and $\epsilon=\re X^+$. The update used for
the last row of \eqref{eq:caps} is
\[
 d\ \longleftarrow\
 -\frac{\epsilon'(t_0+d)+
        \sum_{j\ge2} f_0^{(j+1)}(t_0)d^j/j!}{f_0''(t_0)} .
\]
The pure linear contribution starts at power two of $d$.
The full height is evaluated as
$f_0(t_0)+\epsilon(t_0+d)+\sum_{j\ge2} f_0^{(j)}(t_0)d^j/j!$.
The largest ratios of any returned tail to its assigned bound are
below $.906046,.764050,.980383$ in the same order. The mass of $d$
is below $.001$ in every case, leaving the peak in its assigned arc.

\subsection{Independent checks of the last inequalities}
Each list \Code{value_boxes_H} in \Code{chords.json} consists of rows
$(n,p,k,x,y,e)$ with $k=0$ after evaluation at the peak. Write $T$ for
the integer \Code{value_tail_H}. Then the exact rational quantity
\begin{equation}\label{eq:outer}
 \frac{2\sum_{n\ge d_*}p(|x|+|y|+e)+T}
      {2\Grid M^{d_*}}
\end{equation}
bounds the derivative remainder divided by $m^{d_*}$.
The sum runs over the listed rows. The one-half on the tail uses
$p2^{-p}\le1/2$. With $d_*=4,3,3$ the resulting upper bounds are
$45072.929,2746.050,3189.244$. The corresponding order-two height
remainders use weight one and the entire tail. For the sine branch
they are below $19653$. Both \Code{verify.py} and \Code{crosscheck.py}
recompute the outer bounds directly from the integer rows.

The lower and upper estimates for the two fixed-difference losses
can also be recovered without a root solve. In the order cosine,
sine the resulting intervals for the scaled losses are
\begin{align}
 \frac{m(\MC-C_\tau)}{\tau^2}
     &\in\left(\frac{187500000}{361},\frac{80920000}{9}\right),\\
 \frac{m^2(\MS-S_\tau)}{\tau^2}
     &\in\left(\frac{109375000}{361},1881600\right).
\end{align}
For example the first pair of bounds is
$60\cdot200^2/(8\cdot.76^2)$ and $175\cdot340^2/(4\cdot.75^2)$.
The fixed-scale calculation uses the original four-dimensional
maximum norm. The secant slopes used to locate the crossing on $I$
are bounded before maximizing in time.

\subsection{Balancing the two selected heights}
\Code{design.py} first checks opposite signs of $\CL-\SL$ at the
endpoints of an interval of length $10^{-45}$ around $\ts$.
Only the signs and the analytic strict monotonicity are needed for
this enclosure. The coefficients through order five are then found
by equalizing the two peak coefficients as in Section 9 of the paper.
For the trial angle $p_{\theta,5}$, retain $N=8$ with
$(\sigma,a)=(-1,1)$ and $(-1,-1)$, respectively. The evaluation of
the moving sensors uses
$\Delta q=\pi\sum_{n=1}^5\alpha_n M^n r^n$ in \eqref{eq:correction}.

For each selected branch the six trial caps start at zero. After an
unsuccessful substitution the program takes $6/5$ of each returned
bound rounded up in integer units. It uses the same rule separately
for the peak shift. These are searches for admissible bounds. The
acceptance criterion is a final componentwise inequality as for
\eqref{eq:caps}. The largest ratio for the two final tests is below
$.948825$. The exact caps and return values are in the \Code{path}
entries of \Code{design.json}.
\[
\begin{array}{lrrr}
\toprule
 &\wn{X^+}&\wn d&\Tail_8(\text{height})\\ \midrule
 \CP&2.684&.000912&5.182\cdot10^{-18}\\
 \SP&1.803&.000174&2.908\cdot10^{-18}\\ \bottomrule
\end{array}
\]
The columns display strict upper bounds. With $U,V$ the two trial
heights, subtract the order-six to order-eight coefficient centers,
add their radii, then add both height tails. Divide by $1800M^6$.
For each height separately use the norm of its own centers, radii
and tail divided by $M^6$. The resulting inequalities are
\[
 \frac{|U-V|}{1800}<.111030m^6,\qquad
 \max\{|U-p_{L,5}|,|V-p_{L,5}|\}<4400.086m^6 .
\]
The cancellation of orders through five is exact by construction.
In particular, the widths of the enclosures of the leading
coefficients are never divided by a small power of $m$.
\Code{consequences.py} carries these bounds through to the signed
remainders, physical lengths and fixed-difference inequalities.

\section{The crossing from real Abel equations}\label{sec:real}
The program \Code{cubic_abel.py} computes the crossing by a separate
system. It reads neither the Fourier coefficients nor any stored
solution. It uses the selected tangent signs proved in the article.
We give the equations and the residual argument so that the role of
this second check is explicit.

\subsection{Flow, tangent transport and the data}
Write $w_j(\phi_j)=D_j(\mu_j)^{-1/2}$, where
$\mu_j=(a_j+b_j-\gamma_j\cos\phi_j)/2$, and let $\alpha_j$ be the
initial angle. Both angles follow the increasing convention of Section
3 in the paper. For an unwrapped endpoint at scaled time $t$ they obey
\begin{equation}\label{eq:abel}
 \int_{\alpha_2}^{\phi_2}w_2-\int_{\alpha_1}^{\phi_1}w_1=0,\qquad
 \int_{\alpha_2}^{\phi_2}\mu_2w_2-
       \int_{\alpha_1}^{\phi_1}\mu_1w_1=Dt .
\end{equation}
Each integral is taken in its own angle. Differentiation gives the
flow. Conversely, the common value of the first two integrals determines
both angles uniquely because the integrands are positive and periodic.
The derivative of the second difference with respect to the common
value is $\mu_2-\mu_1\ge E_3-E_2>0$. This proves sufficiency of
\eqref{eq:abel}, including the turns of each lift.

Use $\Gamma=\diag(\gamma_1,\gamma_2)$ and the weighted angular
variation $v_j=\gamma_j\delta\phi_j$. With
\[
 J(\phi)=\begin{pmatrix}-w_1&w_2\\-\mu_1 w_1&\mu_2 w_2\end{pmatrix},
 \qquad v(t)=\Gamma J(\phi)^{-1}J(\alpha)\Gamma^{-1}v(0),
\]
one has $X_j=\ii\ee^{\ii\phi_j}v_j$ and $p_j=-v_j\sin\phi_j$.
The matrix identity is the variation of \eqref{eq:abel} at fixed $t$.
Cancel the small gaps algebraically before taking enclosures. For
example, with $u_j=w_j(\alpha_j)v_j(0)$,
\[
 v_1(t)=\frac{(\mu_2(t)-\mu_1(0))u_1+
       \gamma_1(\cos\phi_2-\cos\alpha_2)u_2/2}
               {(\mu_2(t)-\mu_1(t))w_1(\phi_1)} .
\]
For $v_2$ the numerator is
$(\mu_2(0)-\mu_1(t))u_2+\gamma_2(\cos\alpha_1-\cos\phi_1)u_1/2$
and the denominator uses $w_2$. These formulas extend to $m=0$.
The normalized data at either site and the peak equations are
\begin{align}
 y_\lambda&=\frac{(\lambda+\mu_2)p_1+(\lambda+\mu_1)p_2}
                  {4W_m(\lambda)},\qquad \lambda=1,4,\\
 f&=\sum_j p_j,\qquad
 f'=-\sum_j(\omega_jv_j\cos\phi_j+\gamma_j\Omega_j\sin\phi_j),\qquad
 \Omega_j=-\tfrac12\sum_k\partial_{\mu_k}\omega_j\,p_k .
\end{align}
The two data equations may equivalently be premultiplied by $BR$.

\subsection{The 24 unknowns}
For each vertex take two initial angles, two initial values $v_j/256$,
one peak time $t_p$ and the six angles at $-\pi\theta,\pi\theta,t_p$.
The vertices share $\theta$ and $L/512$. Each block has six equations
from \eqref{eq:abel}, four equations for the prescribed observations,
and $f'(t_p)=0$, $f(t_p)=L$. At the limiting crossing the initial
values are
\[
\begin{array}{clll}
\toprule
 &(\alpha_1,\alpha_2)&v(0)&t_p\\ \midrule
 \CP&(-\pi/2,-\pi/2)&(-P_c,Q_c)&\pi\\
 \SP&(0,\pi)&(-P_s,-Q_s)&\arccos(-x)\\\bottomrule
\end{array}
\]
The terminal angles are $\alpha_j+jt$ at this parameter.
Bisection using the opposite signs of $\CL-\SL$ encloses $\ts$.
The equations are regular after the cancellations above.

\subsection{An order-eleven residual with a uniform remainder}
Write the system as $F(r,X)=0$ and let $J_0$ be its Jacobian in $X$
at $r=0$. Choose an approximate inverse $A$ and regard its rounded
entries as exact rational numbers. The interval operations on a
$10^{-116}$ grid give $e=\|\mathrm{Id}-AJ_0\|_\infty<10^{-85}$
in the maximum row-sum norm. This proves invertibility. For each
$n=1,\ldots,11$ define
\begin{equation}\label{eq:formal}
 b_n=[r^n]F\left(r,\sum_{j<n}X_jr^j\right),\qquad J_0X_n=-b_n .
\end{equation}
A box about $-Ab_n$ of additional radius $e\norm{Ab_n}/(1-e)$
contains $X_n$ by the Neumann series bound. Hence the true polynomial
$P(r)=\sum_{j=0}^{11}X_jr^j$ has residual coefficients exactly zero
through degree eleven. The program separately checks enclosure of
zero in each such coefficient.

The arithmetic carries an absolute remainder $Tr^{12}$ at each
operation. Multiplication uses \eqref{eq:product} with the factor
$r^{12}$ extracted. If a relative perturbation of positive order has
total mass $a<1$, powers beyond eleven in a square root or reciprocal
cost at most $a^{12}/(1-a)$. Trigonometric increments cost at most
$a^{12}/(12!(1-a))$. For the Abel primitives set
$\bar E_j=(a_j+b_j)/2$ and factor
\begin{equation}\label{eq:nu}
 w_j=D_j(\bar E_j)^{-1/2}
       \prod_{i\notin\{2j-1,2j\}} (1-\nu_{ji}\cos\phi_j)^{-1/2},
 \qquad \nu_{ji}=\frac{\gamma_j}{2(\bar E_j-E_i)}.
\end{equation}
The coefficient masses give $|\nu_{ji}|<.002r$ for $0<r\le1$.
The constant factor is below one. The code checks $|\phi_j|<16$ and
$|\mu_j|<5$. Thus, for either primitive from zero, discarding cosine
powers of total degree at least twelve in the three factors costs at
most
\[
 80\binom{14}{2}(.002)^{12}\frac{100}{99}\,r^{12}.
\]
Indeed there are $\binom{n+2}{2}$ terms at degree $n$ and the ratio
of successive majorants is below $.01$. The remaining integrals use
$I_0=\phi$, $I_1=\sin\phi$ and
$n I_n=\sin\phi\cos^{n-1}\phi+(n-1)I_{n-2}$.
Jacobian entries for these primitives use the true integrands at
the limits.

\subsection{Identification and signed bounds}
For the interval containing $P([0,1])$ enlarged in each coordinate by
$4\eta$, the two acceptance bounds are
\begin{equation}
 \norm{AF(r,P(r))}\le\eta r^{12},\quad \eta<1.876\cdot10^{-27},
 \qquad \sup\|\mathrm{Id}-AF_X\|_\infty<.083 .
\end{equation}
For each $r$, the map $X\mapsto X-AF(r,X)$ is a contraction from
the closed ball of radius $4\eta r^{12}$ about $P(r)$ into itself,
since $1+4\cdot.083<4$. Its fixed point is a zero of $F$.
The box tests put $\theta$ in $I$, check the two peak arcs and the
initial signs, and bound the four distances from the linear initial
coordinates by $.475,.953,.550,.554$. The inverse and peak
uniqueness from the paper identify the resulting values as
$\tm,\Lm$ for $r>0$.

After removing the exact quadratic terms one evaluates the higher
coefficients by nested interval multiplication. Division of the
remainder by $m^3$ costs at most $4\eta\,10^9$ for the spacing and
$512$ times this for the height. This gives the independent enclosures
\begin{equation}\label{eq:abelerrors}
\begin{aligned}
 -.015510923591&<(\tm-p_\theta)/m^3<-.015417552959,\\
 1962.86524308&<(\Lm-p_L)/m^3<1965.52526585,\\
 .03835&<(T_m\tm-p_h)/m^3<.03874 .
\end{aligned}
\end{equation}
The last line uses the positive period coefficients as in the paper.
\Code{crosscheck.py} compares all twelve coefficients of degrees zero
through five for the spacing and the height with the corresponding
Fourier enclosures. Each pair of intervals intersects.

\clearpage
\section{Endpoint roots and prescribed differences}\label{sec:roots}
Here $m=.001$ and $\tau=2\cdot10^{-9}$. We compare two systems of
real equations for the same tangent crossing and two finite chords.
Throughout this section the finite chords are evaluated at the
\emph{tangent} optimum. The endpoint values alone do not imply a bound
uniform in the parameter or in the prescribed difference.

\subsection{Root test}
For a square system $F$, let $x_0$ be a numerical center and take a
rational matrix $A$ approximating the inverse Jacobian there. On the
maximum-norm box $X=x_0+[-b,b]^n$, compute
\[
 \eta_0=\norm{AF(x_0)},\qquad
 \kappa_0=\sup_{x\in X}\|\mathrm{Id}-AF'(x)\|_\infty .
\]
If $\eta_0+\kappa_0 b<b$, then $x-AF(x)$ is a contraction into $X$.
Moreover $A$ is invertible because $\mathrm{Id}-AF'$ has norm below
one. We obtain a unique root in $X$. Numerical iteration chooses the
center and matrix only. The inequalities are checked with integer
interval endpoints and interval differentiation.

\subsection{Systems retaining the initial point}
The program \Code{abel.py} uses the two blocks of
Section~\ref{sec:real}, eliminates the common height, and equates
the two peak heights. This gives 23 tangent unknowns. Each finite
problem has two initial angles and six terminal angles per trajectory,
plus a shared peak time. Its 17 equations consist of twelve Abel
conditions, four original differences $-\Delta G/\tau$ fixed at the
vertex, and $\Delta V'=0$ at the peak. The computation uses the full
tangent enclosure for $\theta$ in both finite systems. It checks the
two initial complex coordinates, the signs and the peak arc.

This implementation uses the $10^{-64}$ grid. In \eqref{eq:nu} retain
total cosine degree 21 in the three binomial factors. The omitted part
of either primitive is bounded by
\[
 80\binom{24}{2}(.002)^{22}\frac{100}{99}<10^{-51}.
\]
For trigonometric functions divide the real angle by $16$,
retain powers below $72$ and add one grid unit on both sides before
four doublings. The test uses $|\phi|\le16$ and $72!>10^{64}$.
The derivative of each primitive is its exact endpoint integrand.

\subsection{Eliminating the initial point}
The second program, \Code{abel_independent.py}, uses six angles per
trajectory at the left sensor, right sensor and peak. The two tangent
blocks share the physical spacing $h$. For a passage from the left
sensor the two differences of integrals in \eqref{eq:abel} are
$(0,2h)$ at the right sensor and $(0,h+Dt_p)$ at the peak.
The latter second value determines $t_p$. For a pair of readings
$(y,-y)$ at one sensor first compute
\[
 z=\frac{-4(W_m(4)+W_m(1))y}{3},\quad
 p_1=\frac{4W_m(1)y-(1+\mu_1)z}{\mu_2-\mu_1},\quad
 p_2=z-p_1,\quad v_j=-p_j/\sin\phi_j .
\]
The interval test excludes zero denominators at the sensors. With
$\bar E_j$ the gap centers, set
\[
 B_0(\phi)=\Gamma
   \begin{pmatrix}-\bar E_2&1\\-\bar E_1&1\end{pmatrix}
   J(\phi)\Gamma^{-1}.
\]
The vector $B_0v$ is constant along the trajectory. Each block
imposes the two right-sensor Abel conditions, the first peak condition,
two equalities for this conserved vector and stationarity at the peak.
Differentiating the conservation relation gives $v'$ there. Rescaling
both angular speeds by the same positive factor leaves stationarity
unchanged. Equality of the two peak heights closes the 13-dimensional
system.

Each finite problem has two trajectories and 12 unknowns. There are
four right-sensor equations, two first peak equations, equality of
the peak times, and equality of the potential derivatives. Four
remaining equations prescribe the changes in the sum and product of
the two projected roots at the two sensors. These equations follow by
interpolation from the original diagonal measurements. They use the
full interval for $h$ from the tangent solve.

\subsection{Independent primitive and phase checks}
On $|\cos\phi|\le128$ in the complex cosine variable each factor
$1-\nu_{ji}\cos\phi$ in \eqref{eq:nu} has modulus at least $.744$.
The two integrands are analytic in this disk and have modulus below
$10$, using $D_j(\bar E_j)^{-1/2}<1$ and $|\mu_j|<5$. The projection
at the 42 Chebyshev zeros fixes polynomials of degree at most 41.
Its supremum norm on the real interval is at most $1+2\cdot41=83$,
by the discrete cosine coefficient formula. Compare with the degree-41
Taylor polynomial in the cosine variable. The error in a primitive
from zero to $|\phi|\le10$ is at most
\[
 100\cdot84\cdot128^{-42}\frac{128}{127}<10^{-80}.
\]
The projected modes integrate as $\phi$ and $\sin(k\phi)/k$.
The program uses a $10^{-115}$ grid and differentiates the actual
primitives at their endpoints.

To recover the branch label without introducing extra initial unknowns,
rotate each $X_j$ from the left sensor at frequency $j$. Let $e_0$ bound
$|\omega_j-j|$, $g_0$ bound all $|\partial_{\mu_k}\omega_j|$,
$N_0$ bound the sum of the two initial moduli there, and
$u=e_0+g_0(\gamma_1+\gamma_2)/2$. In the rotating coordinates the
secant equation gives a displacement by the midpoint of at most
\[
 \Delta_0=N_0\,uq/(1-uq),\qquad q=h/D,\quad uq<1 .
\]
This follows by integration and bounding the running norm by
$N_0/(1-uq)$. The change of the orientation quantity
$\im(\overline Z_j X_j)$ is at most
$\Delta_0+N_0 e_0 q$ since each rotated endpoint phase moves by at most
$e_0 q$. For tangents take $Z_j=\ee^{\ii\phi_j}$.
The tests preserve the signs and bound each midpoint coordinate's
distance from its prescribed linear center by $1.49$, well inside
the two inverse radii $31,40$.

\subsection{Root enclosures}
The following numbers are upper bounds for the preconditioned residual
and derivative defect in the two calculations.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
System & Dimension & $b$ & $\eta_0$ & $\kappa_0$\\\midrule
Tangent &23&$10^{-44}$&$9.0\cdot10^{-48}$&$3.41\cdot10^{-41}$\\
Finite $\CP$ &17&$10^{-31}$&$3.59\cdot10^{-34}$&$3.87\cdot10^{-26}$\\
Finite $\SP$ &17&$10^{-31}$&$6.75\cdot10^{-34}$&$1.58\cdot10^{-26}$\\\midrule
Tangent &13&$10^{-65}$&$1.67\cdot10^{-79}$&$2.69\cdot10^{-64}$\\
Finite $\CP$ &12&$10^{-45}$&$6.12\cdot10^{-61}$&$1.47\cdot10^{-40}$\\
Finite $\SP$ &12&$10^{-45}$&$6.49\cdot10^{-62}$&$4.72\cdot10^{-41}$\\
\bottomrule
\end{tabular}
\end{center}
All six boxes pass the root test. The intervals for $\tm,h_m,\Lm$
and both finite losses from the eliminated systems are strictly
inside the corresponding intervals from the larger systems.
The spacing and height are also strictly inside the endpoint
bounds from Section~\ref{sec:real}. Outward rounding of the two
losses gives
\[
\begin{aligned}
 \Lm-C_\tau&\in[1.2485623215941168770,1.2485623215941168771]\,10^{-8},\\
 \Lm-S_\tau&\in[3.1680795584542265663,3.1680795584542265664]\,10^{-6}.
\end{aligned}
\]
These are the two branch losses at the same spacing.

\section{Low-order and reconstruction checks}\label{sec:low}
\subsection{Two checks of the displacement term}
The calculation in \Code{timeaudit.py} keeps time as a Taylor
variable. It checks the first two peak coefficients without imposing
periodicity on the coefficient equations. At $l=0$ introduce an
auxiliary variable $\epsilon$ and put
\[
 (m,u_1,u_2,\theta)=
 (b\epsilon,U\epsilon,V\epsilon+V_2\epsilon^2,\ts+h\epsilon).
\]
For the selected branches take $b=1$, $U=-3$, $V=0$,
$V_2=3/4,-3/4$, first with $h=0$ and then with $h=\alpha_1$.
Expanding the logarithms of each nonzero spectral factor gives the
linear and quadratic velocity terms. In the time variable $s=t/8$,
each coefficient equation $A'=\ii j A+\ii B$ gives
\[
 A_{k+1}=\frac{8\ii}{k+1}(jA_k+B_k).
\]
Solve first with zero initial data, then enforce the sensor equations.
For a reading $g_0+\epsilon g_1+\epsilon^2 g_2$ the second-order
coefficient at the moving sites is
$g_2\pm\pi h g'_1+(\pi h)^2g''_0/2$ at $t=\pm\pi\ts$.
At a simple maximum, the second-order height for the analogous
response expansion is
\begin{equation}\label{eq:movement}
 f_2(t_0)-\frac{(f_1'(t_0))^2}{2 f_0''(t_0)} .
\end{equation}
The correction follows by substituting the first-order peak shift
$-f'_1(t_0)/f''_0(t_0)$.

For the time remainder, extend the real and imaginary coordinates
separately to $|t|\le8$. The free rotation matrix has norm at most
$2\ee^{16}<2\cdot10^7$. The linear and quadratic velocity coefficients
each have absolute sum at most one. Starting with the initial bounds in
the program, integration along a radius gives the following bounds for
the sum of absolute coordinate values of each component.
\[
 \begin{array}{c|rrrrr}
 &X^{[0]}&Y^{[1]}&X^{[1]}&Y^{[2]}&X^{[2]}\\ \hline
 \text{Upper bound}&10^{10}&10^8&10^{27}&10^{25}&10^{46}
 \end{array}
\]
For instance the first $X$ forcing is bounded by $2\cdot10^{18}$
and the second by $10^{36}$. The free propagator times the
length of the radius bounds the forced terms. All particular
solutions and sensor corrections are bounded by $10^{48}$.
Cauchy's coefficient bound for $|t|\le4$ through the second
derivative, after degree $N=272$, gives
\[
 4\cdot10^{48}(N+1)^2\,2^{-N-1}<10^{-25}.
\]
Each time evaluation is enlarged by $10^{-25}$ on either side.

The program \Code{abelcheck.py} instead uses \eqref{eq:abel} modulo
$m^3$. Both integrands have the form $A+B\cos\phi+C\cos^2\phi$
at these orders. The values at $\cos\phi=0,\pm1$ give the coefficients
and the primitive is
$(A+C/2)\phi+B\sin\phi+C\sin(2\phi)/4$.
At zero parameter the inverse of the terminal Jacobian in
\eqref{eq:abel} is $\left(\begin{smallmatrix}-4&1\\-2&2\end{smallmatrix}\right)$.
Each order therefore requires only a real linear solve. The two
programs share the elementary intervals and base crossing. They agree
on all nine common enclosed quantities, including both second-order
coefficients with and without the motion of the sensors. This check
concerns derivatives at zero. The uniform remainder in
\eqref{eq:abelerrors} uses the separate order-eleven argument.

\clearpage
\subsection{A worked reconstruction test}
\Code{reconstruction.py} exercises the inverse from Section 2 of
the paper on the four individual trajectories of the finite pairs in
Section~\ref{sec:roots}. It first forms interval observations at the
two sensors using the certified root boxes. The inverse receives only
the spacing and four values, with the spectrum fixed at $m=.001$.
It interpolates the monic quadratics, labels the projected roots, and
bisects the cosine to enclose the principal angles in $[0,\pi]$.
All tested roots are interior. To test the candidate initial signs,
it enumerates both terminal signs and checks \eqref{eq:abel} directly.
The angle increment is positive and less than one turn in each gap,
so a terminal lift needs only the additions $0,2\pi$.

For example, for the plus trajectory of the sine pair, the observations
are shown to 14 decimal places by truncation.
\[
\begin{array}{lrr}
\toprule
 &G(-1)&G(-4)\\ \midrule
 \text{Left}&.49891396591139&.24983860314106\\
 \text{Right}&.49891396391139&.24983860514106\\ \bottomrule
\end{array}
\]
With the 26-place intervals the inverse recovers signs
$(-,+)$ at the left and $(+,-)$ at the right, with a full turn added
to the second terminal angle. The left potential lies in
$[.0057109031916648,.0057109031916649]$. In each of the four tests
only one choice survives. Existence here follows from the generating
boxes, while the interval residuals exclude the other choices.
This test uses known data and makes no assertion about arbitrary
rounded measurements.

\section{Bounds for the full half-period}\label{sec:global}
\subsection{Projection, saturation and prescribed observations}
The programs \Code{budget.py} and \Code{profile.py} use the real
arithmetic of Section~\ref{sec:elementary}. The former records 61
tests and the latter 36 bounds. A separate computation,
\Code{audit_global.py}, uses the $10^{-115}$ grid of
\Code{audit_abel.py}. It evaluates 43 margins without loading primary
numerical output. The following comparisons give outward bounds.
The two columns can differ because of earlier outward rounding.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Primary & Separate\\\midrule
Factor in $2\sum|\Delta\mu_j|\le c e$ & $<308.410$ & $<308.410$\\
Lower bound for $e_{\rm sat}/m^2$ & $.0024$ & $.002415$\\
Left exterior linear response & $>454.73$ & $>455.02$\\
Right exterior linear response before $1/4$ & $>456.20$ & $>456.53$\\
Moderate exterior competitor & $>441.56$ & $>442.55$\\
Upper bound on the contraction constant & $.326$ & $.314$\\
Upper bound on the continuation error & $807.117$ & $807.117$\\
Lower bound for the positive linear slope & $2102.77$ & $2106.78$\\
Lower bound for the opposite slope magnitude & $1565.21$ & $1570.85$\\
\bottomrule
\end{tabular}
\end{center}
For the first row the coefficient is $2760(1+3M)/(9-24M)$.
Dividing $1.5(.5-1.1\pi M)$ by it gives the separate second row.
For the exterior estimates the primary calculation uses
$s<.411$, $S<.750$ at the left boundary and $c<.896$, $C<.606$
at the right boundary. The second uses unrounded trigonometric
enclosures at the same endpoints. The contraction bound in that
column uses $p=16/45$ and $|\sin4q|\ge2p\sqrt{1-p^2}$.

\subsection{The domain of the absolute inversion bound}
Section 11 of the paper uses $\one{\mathcal E_\theta}\le22mN$ for
arbitrary physical chords. The absolute bound below $14$ uses
$N<622$ in the ball. To test this distinction choose $\theta=.14$,
$\rho=\tau$ and midpoint angles $(0,0),(\pi,0)$. Then $r_1=6m/\tau$
and $\xi_2=0$. In the second equation for $X$ integrate the forcing
while keeping $\ii\bar\omega_2X_2$ in the homogeneous equation.
At both sensors,
\[
 |X_2|\le .34\gamma_2q(1+1.62mq)r_1<.116m^2r_1,\qquad
 p_1\ge(\cos q-1.62mq)r_1>.903r_1 .
\]
Because $\bar\mu_2-4\ge m$, the correction $\delta$ is greater than
$.30mr_1$. The second component of the inversion error therefore has
real part of magnitude greater than
$(.30-.116m)mr_1/\cos(2q)>894$.
This pair tests the estimate outside the ball. Its data are unrestricted.

\subsection{Constants in the two-scale proof}
Take $g=2.997$, $G_+=3.001$, $a=3M$ and $b=.76M^2$.
The lower bound on the separation of the projected roots is closed.
The following expressions suffice for the part of the proof in which
one first identifies the dominant circle. The quantity $E$ in this
table is $160\tau/W$ with $W$ the sum of the two weighted half-chords
in normalized angles.
\[
\begin{array}{ll}
 \toprule
 \text{Expression}&\text{Use}\\ \midrule
 \pi/(g-a-b)<1.1 & |b_0|/W\\
 3(1.01)^2/g<2&\text{Mean time error in units of }160\tau\\
 10(1+(a+b)/g)+2(a+b)<11 &\text{First return in units of }E\\
 5(1+(a+b)/g)+2(a+b)<6 &\text{Second return in units of }E\\
 \pi a/g<.004 &\text{Moving the center to a quarter turn}\\
 \bottomrule
\end{array}
\]
For an odd return and $E<.001$ the center change is at most $.01$
in total. The separate lower bound on the normalized difference of
the second primitives is
\[
 \frac{.99^2}{2G_+}-\frac{.01\,(1.01)^2}{4g}-\frac{2.2b}{g}>.16244 .
\]
One first half-difference thus exceeds $.16Q_0/(2(1+a/g))>.079Q_0$.
Using $25\pi+5a<80$ and $6+160/g<60$ then bounds the time error.
The uniform upper coefficient is at most
$2.04\cdot60\cdot160/(2\pi)<3117$. For the lower bound the derivative
of the data with respect to a period fraction is bounded, in units
of the initial physical chord length, by
\[
 2\pi(2.014/8+3\cdot3.2M/40)<1.584 .
\]
The choices $3200$ and $.62$ in the paper allow the same simple
bounds for both gaps.

\section{The finite-tolerance expansion}\label{sec:jets}
\subsection{Eight paths and the order of the estimates}
The program \Code{jets.py} uses the recurrence of
Section~\ref{sec:Fourier}. It replaces $a^p$ in the storage scheme by
$u^p$, where the auxiliary variable is the common argument of an
angular increment, the chord parameter, or both. The zero-order angle
is $\ts$, enclosed between
$.140677112848745310683644158018400503496763199$ and this number
plus $10^{-45}$ by opposite signs of the two-peak difference.
The basic path is $\ts+\alpha_1m+\lambda m^2$ with the exact
$\alpha_1$ enclosed by the first balance step. We add
$\rho_0 r u$, $\rho_0=10^{-5}$, on the angular and mixed paths.
On the latter use $a=a_0\pm u/4$. The programs always take the
positive square root of a positive length at order zero.

\begin{center}\small
\begin{tabular}{llrrr}
\toprule
Vertex & Path & Order & Tail ratio bound & Peak shift bound\\ \midrule
$\CP$ &Angle&6& .957501 & .0009120\\
      &Chord&7& .957465 & .0009120\\
      &Mixed $+$&6& .957510 & .0009121\\
      &Mixed $-$&6& .957510 & .0009121\\
$\SP$ &Angle&6& .922161 & .0001770\\
      &Chord&7& .922092 & .0001738\\
      &Mixed $+$&6& .922170 & .0001771\\
      &Mixed $-$&6& .922170 & .0001771\\\bottomrule
\end{tabular}
\end{center}
For each path the ratio is the largest of seven output masses divided
by their assigned positive caps. The trajectory errors are below
$2.763$ and $1.879$ respectively. This permits the same peak
identification as in Section~\ref{sec:caps}. For each of the six
state variables the array of caps and the corresponding returned
bounds are in \Code{state_tail_caps_H} and \Code{state_tail_test_H}.
Separate scalar keys \Code{shift_tail_cap_H} and
\Code{shift_tail_test_H} handle the moving peak. All four keys use
$\Grid=10^{54}$. These tests justify applying the finite-truncation
induction to each of the eight paths.

\subsection{Extracting the coefficients from the balls}
Each scalar array stores tuples $(n,p,k,x_0,y_0,e_0)$ on the grid of
Section~\ref{sec:Fourier}, with $k=0$. Absent tuples in the sparse
representation are exact zeros. The real part of $[m^n u^p]$ is in
$[x_0-e_0,x_0+e_0]/(\Grid M^n)$. The scalar arrays and omitted
masses are \Code{value_boxes_H}, \Code{value_tail_H} and, where
needed, \Code{b_boxes_H}, \Code{b_tail_H}. Let
$A_{np}=(|x_0|+|y_0|+e_0)/\Grid$, and let $T_>$ be the omitted
mass after division by $\Grid$. A bound for the tail at one fixed
power $p$ starting at order $d$ is
\[
 \mathcal T(d,p)=\sum_{n=d}^N A_{np}+2^{-p}T_>.
\]
This bound is in the variable $r$, evaluated at $r=1$. For a mixed
sum or difference first combine the centers and add their radii and
tails. Division by a power of $r$ already known to be present leaves
the same upper bound for $0\le r\le1$.

For the angular calculation let $V_{np}=[r^nu^p]\mathcal F_i$.
The first two coefficients of $M_i'$ are $V_{11}/\rho_0$ and
$V_{21}/(\rho_0M)$. The next remainder is enclosed by
\[
 \frac{V_{31}+[-1,1]\mathcal T(4,1)}{\rho_0 M^2},\qquad
 |M_i''|\le 2\mathcal T(2,2)/\rho_0^2 .
\]
Use $\lambda\in[.024,.029]$ here. This already gives a secant slope
difference between $5200$ and $5300$. For the chord and mixed
calculations use the refined interval $[.0281,.029]$ justified in
the paper. The mixed second difference of the two quadratic
coefficients costs $\mathcal T(n_i+1,2)/(2\Delta\rho_0 M^{n_i})$,
where $\Delta=1/4$. The mixed sum for the scaled radius costs
$\mathcal T(1,1)/(2\rho_0)$. Checks that the lower coefficient
balls contain zero accompany the analytic cancellations.

In the chord calculation let $s_{\CP}=1,s_{\SP}=-1$ and set
$I_{\CP}=[.89,1]$, $I_{\SP}=[.925,1]$. The fourth-order contribution
to the respective remainder of $U_i$ is bounded by
\[
 \sum_{p=1}^3s_i^p\,\frac{V_{4p}}{M^4}
                         \sum_{j=0}^{p-1}I_i^j .
\]
The remaining mass is at most
$M^{-4}(\sum_{n\ge5,p}p A_{np}+T_>/2)$, summing only retained orders.
For the $z$-derivative of the normalized averaged loss, use
$M^{-n_i}(\sum_{n>n_i,p}p(p-1)A_{np}/2+3T_>/8)$.
All these bounds use the cases in \Code{jets.json} only.
\[
\begin{array}{lrr}
 \toprule
 &\CP&\SP\\\midrule
 \text{Fourth-order contribution}&(480.37,535.39)&(415.47,485.27)\\
 \text{Remaining absolute bound}&5.576&5.453\\
 |M_i''|\text{ bound}&54429&41759\\
 |\partial_\theta U_i|\text{ bound}&133017&193\\
 |\partial_\theta\bbf_i|\text{ bound}&1723&949\\
 |\partial_z U_i|\text{ bound}&.0151&.00362\\
 |\partial_z\bbf_i|\text{ bound}&.000000041&.0000123\\\bottomrule
\end{array}
\]
The primary extraction in \Code{extract.py} uses the $10^{-55}$ grid.
The separate extraction in \Code{audit_jets.py} uses the $10^{-115}$
grid and independent interval operations on the same serialized
coefficients. It reads \Code{design.json}, \Code{jets.json} and
\Code{abel_global.json}, plus the separate direct roots for comparison.

\subsection{Two calculations on the full tolerance interval}
Let $X_{\max}=1/250000$. The $n$ closed panels are
$[jX_{\max}/n,(j+1)X_{\max}/n]$, $0\le j<n$. On each panel take
the full interval $[0,M]$ in $m$. The primary run \Code{law.py} with
$n=128$ uses the Taylor remainder in Section 13 of the paper.
The separate run with $n=257$ uses a divided difference throughout.
We record the latter calculation, suppressing the branch index
temporarily. With $\bbf=b+m p_*$, $p_*=p+mr$ where $r$ is the
second-order remainder of $\bbf$, set
\[
 s=\sqrt{1-x\bbf^2},\quad s_0=\sqrt{1-xb^2},\quad
 Z^1=bp/s_0,\qquad l=(\bbf+b)p_* /(s+s_0).
\]
Since $s_0-s=xm l$,
\begin{equation}
 Z_x(\bbf)=Z_x(b)+mZ^1+
        m^2\frac{2br+p_*^2+xZ^1 l}{s+s_0}.
\end{equation}
This avoids an intermediate point in Taylor's theorem.

Write $Y_{\SP}=s_0^*+ms_1^*+m^2T_{\SP}$ and
$Y_{\CP}=c_0^*+mT_{\CP}$, using the paper's coefficients.
For $\Gd=A_{\CP}-A_{\SP}=g+mg_1+m^2g_2$, the identity
$\Gd Q=A_{\CP}Y_{\SP}-m A_{\SP}Y_{\CP}$ gives
\[
 \begin{aligned}
 \Gd F={}&A_{\CP}T_{\SP}+d_{\CP}s_1^*
    +e_{\CP}(s_0^*+ms_1^*)-A_{\SP}T_{\CP}\\
 &-(d_{\SP}+me_{\SP})c_0^*-g_1J_1-g_2(J_0+mJ_1).
 \end{aligned}
\]
Here $A_i=a_i+md_i+m^2 e_i$. The second calculation therefore
obtains the remainder of $Q$ without using the remainder of $H$.
Both calculations also differentiate the true equal-height equations.
For the second one put
$P=Y_{\SP,\theta}-mY_{\CP,\theta}-H\partial_\theta\Gd$ and eliminate
$\vt'=-m^2(H+xH')$ directly. This gives
\[
 \begin{aligned}
 (\Gd+m^2xP)H'&=Y_{\SP,x}-mY_{\CP,x}-m^2HP,\\
 Q'&=A_{\CP}H'+mY_{\CP,x}
     -m^2(H+xH')(H\partial_\theta A_{\CP}+mY_{\CP,\theta}).
 \end{aligned}
\]
The factor multiplying $H'$ exceeds $5252$. The derivative tests
cover the entire rectangle in one interval, with the values of $H$
taken from the panel bounds. We get the following open enclosures.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Primary & Separate\\\midrule
$H$&$(144.53645,149.81639)$&$(144.5366,149.8164)$\\
$Q$&$(394776,413415)$&$(394776,413413)$\\
$E$&$(-2858.43,-1858.78)$&$(-2857,-1859)$\\
$F$&$(18537038,24250897)$&$(19405733,23339353)$\\
$10^{-6}H'$&$(1.11339,1.55425)$&$(1.2102,1.4255)$\\
$10^{-9}Q'$&$(3.0061,4.3232)$&$(3.3050,3.9510)$\\
$(\vt-P_\theta)/m^4$&$(-.093371,-.081862)$&$(-.093371,-.081867)$\\
$(\Rm-P_R)/m^4$&$(2559.11,2660.03)$&$(2562.76,2660.03)$\\
\bottomrule
\end{tabular}
\end{center}
In \Code{law.json} the keys \Code{K}, \Code{J}, \Code{L} and
\Code{L_x} correspond to $K_0,J_0,Q,Q'$ respectively. The derivative
formulas extend to $x=0$ by the same implicit equations.

\section{Direct finite-level roots}\label{sec:joint}
\subsection{Two joint systems}
Section~\ref{sec:roots} imposed the finite data difference at the
unrestricted optimal spacing. Here the spacing varies until the
two \emph{finite} peaks agree. The program \Code{abel_global.py}
keeps all 17 variables of each finite block and adds one unknown
fraction $\theta$. Its last equation equates the two values
$\Delta V/\tau$ at their stationary times. This gives 35 equations.
We verify the two arcs, midpoint signs, the radii $31,40$ at both
vertices and $\theta\in I$ using enclosures of the true roots.
The block ordering is the four initial angles, four angles at each
of the left sensor, right sensor and peak, then the peak time.
For $m=.001$ all four boxes have radius $10^{-32}$, preconditioned
residual below $9.32\cdot10^{-35}$ and derivative defect below
$3.45\cdot10^{-26}$. They satisfy the root test of
Section~\ref{sec:roots}. The unconditioned Jacobian need not be close
to the identity.

The separate program \Code{audit_abel.py} uses 12 variables for each
finite block and a common physical spacing $h$. Each trajectory is
specified by its angles at the left sensor, right sensor and peak.
Use \eqref{eq:abel} with right side $(0,2h)$ from left to right.
For the passage to the peak impose the first equation on each
trajectory and equality of the two second integrals' differences.
The remaining conditions per block are stationarity and the changes
in the sum and product of the two projected roots at each sensor.
In detail, if the target data are $(y,-y)$ in the convention
$-\Delta G/\tau$, and $S,Q_p$ denote root sum and product, then
\[
 -\Delta S=-2(W_m(4)+W_m(1))y\tau/3,\qquad
 -\Delta Q_p=2W_m(1)y\tau+\Delta S .
\]
These follow by subtracting the product formulas at the two energies.
Equality of the two peak values gives the last of the 25 equations.

This calculation starts with the free phases and a separate tangent
solve in dimension 13. It uses the 42-node projection, genuine
integrand derivatives and rotating-coordinate test of
Section~\ref{sec:roots}. It reads no stored roots or Fourier data.
For the six finite boxes, $b=10^{-46}$,
$\eta_0<1.42\cdot10^{-52}$ and $\kappa_0<4\cdot10^{-40}$.
All estimated midpoint offsets are below $1.49$.
The six rows below are truncated toward zero.
\begin{center}\small
\begin{tabular}{@{}llrrr@{}}
\toprule
$m$&$\tau/m^2$&$\vt$&$\Rm$&$H$\\ \midrule
$1/1000$&$1/4000$&.140725199198183383&440.790796767935&144.613632\\
 &$1/2000$&.140725199171010702&440.790796692950&144.844131\\
 &$1/1000$&.140725199061440659&440.790796390575&145.781076\\
 &$1/500$&.140725198608061323&440.790795139232&149.790102\\ \midrule
$1/8000$&$1/1500$&.140683120482651481&439.807841415974&145.108100\\
 &$1/500$&.140683120474295840&439.807841393126&149.813377\\
\bottomrule
\end{tabular}
\end{center}
For each of the first four rows the enclosures of
$\vt,T_m\vt,\Rm,\Dm,H,Q$ from the 25-variable calculation lie
strictly inside those from the 35-variable system. The program
\Code{audit_jets.py} checks these 24 containments and compares all
twelve spacing and amplification coordinates with the cubic bounds.

\subsection{Three singular linear projections}
For $m=.001$, $\tau=2\cdot10^{-9}$, start at the midpoint with equal
first angles $0$ and second angles $\phi\pm d$. Take $\phi=-\pi/2$
at $1/4$ and $0$ at $0,1/2$. The equation
$\sin d=450\tau/(2\gamma_2)$ realizes the kernel vector in Section 11
of the paper. A 10-variable solve uses $d$, the common translation
$t_*$ and eight lifted angles at the two translated sensors. It
imposes the chord equation, eight passage equations and one active
reading equal to its signed target. In the order
$(0,1/4,1/2)$ the translations are
\[
 .0222951807500565\ldots,\qquad .0221495507022195\ldots,\qquad
 .0221422794330973\ldots .
\]
The active data in the order left, right and then $\lambda=1,4$
within a site have zero-based indices $0,0,2$ and signs $-,+,+$,
respectively. All distinct inactive coordinates have absolute value
strictly less than one. Coincident sensors repeat the same reading.

\subsection{Translations from genuine collisions}
Let $I_j(\phi)$ and $J_j(\phi)$ denote primitives from zero of
$w_j$ and $\mu_j w_j$. At $m=.001$ solve
\[
 2I_1(\phi_*)=I_1(\pi),\qquad
 \alpha=\frac{J_1(\pi)/2-J_1(\phi_*)}{2\pi D}.
\]
Indeed $\phi_*$ corresponds to the normalized quarter angle,
and the expression is the value of $\psi_1(\pi/2)/(2\pi)$.
The program \Code{bad_positions.py} gives
\[
 \phi_*=1.57054620177670264\ldots,\qquad
 \alpha=.00007961727229936625179400268\ldots .
\]
To compare with the elliptic expression in the paper use
$\beta=\arctan(1/\sqrt{m+b})$. Put $y=(1-\sqrt{m+b})/(1+\sqrt{m+b})$,
so $\beta=\pi/4+\arctan y$ and $|y|<.001$. Take 11 terms of the
alternating series and bound the error by $|y|^{23}$. Evaluate
$F(\beta\mid m)$ with the first 24 binomial terms by integrating
$\sin^{2k}$ recursively. The tail is at most $m^{24}/(1-m)$ since
$\beta<1$. The enclosure of $1/4-\alpha-F(\beta\mid m)/T$
contains zero and has absolute bound $10^{-38}$.

At $\tau=2\cdot10^{-9}$ the same program starts from the five
collisions below, with initial angles at the first sensor. A
four-variable system for the unshifted second site checks consistency
with zero data difference. The exact equality is proved by symmetry
in the paper. A nine-variable system then uses eight endpoint angles
and one common translation. The eight passage equations and one
active reading fix the solution. The strict inactive inequalities
are checked separately. Translations in normalized time are truncated
to 16 decimal places.
\begin{center}\small
\begin{tabular}{@{}llrl@{}}
\toprule
Fraction & $(\phi_1,\phi_2)$ & Translation & Active site at $\lambda=1$\\ \midrule
$0$ &$(\pm\pi/2,0)$&.0000026739989871&Both\\
$1/4-\alpha$ &$(\phi_*,\pm\pi/2)$&.0133425610013415&Right\\
$1/4+\alpha$ &$(-\phi_*,\pm\pi/2)$&.0133509623364323&Left\\
$1/2-2\alpha$ &$(\phi_*,\pm\pi/2)$&.0133508288105670&Left\\
$1/2$ &$(\pm\pi/2,0)$&.0000026739989871&Left\\\bottomrule
\end{tabular}
\end{center}
Across \Code{abel_global.py} and \Code{bad_positions.py} the verifier
checks 19 boxes. These consist of one tangent system, four finite
crossings, three singular projections, one quarter angle, five
unshifted passages and five translations. All satisfy
$\eta_0<b/4$ and $\kappa_0<1/4$. The six independent joint roots
and two independent tangent systems use the separate test with
$\eta_0<b/3$ and $\kappa_0<1/3$.

\section{Calculators and record index}\label{sec:index}
\subsection{Physical inputs and outward intervals}
For an unrestricted design \Code{consequences.py} uses the
degree-five bounds and the period series. The fields
\Code{theta}, \Code{minimum}, \Code{h}, \Code{h_reflected} refer to
$\tm,\Lm,T_m\tm,T_m(1-\tm)$.
The fields \Code{physical_T_theta2} and \Code{physical_quadratic}
distinguish $T_m p_\theta$ from the quadratic Taylor polynomial of
$T_m\tm$. For a positive tolerance, the following two commands specify
equivalent inputs to the calculator described in Section~\ref{sec:replay}.
\begin{center}\small
\begin{tabular}{@{}l@{}}
\verb|python3 -B checks/calculator.py --m .001 --tau 2e-9|\\
\verb|python3 -B checks/calculator.py --m 1/1000 --nu 1/500|
\end{tabular}
\end{center}
The normalized input is $\nu=\tau/m^2$. The program accepts rational
numbers, decimals and scientific notation. It first encloses $H,Q$
using $x=\nu^2$ and $[0,m]$ as the Taylor segment. It then multiplies
by the exact positive factor $m^2x$ for the changes in fraction and
amplification. For $T_m$ the period series is retained through degree
20 with a remaining bound of $\pi m^{21}/(1-m)$. Results are decimal
strings rounded outward. The example above gives
\[
 \begin{aligned}
 .4422118376482702&<T_m\vt<.4422118376482803,\\
 8.8158159027844&<10^7\Dm<8.8158159027849 .
 \end{aligned}
\]
The following fields are particularly useful.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Keys in \Code{calculator.py} & Enclosed quantities\\\midrule
\Code{theta}, \Code{theta_reflected} & $\vt,1-\vt$\\
\Code{h}, \Code{h_reflected}, \Code{T} & $T_m\vt,T_m(1-\vt),T_m$\\
\Code{R}, \Code{diameter} & $\Rm,\Dm$\\
\Code{ambient_radius_at_half_tau} & $\Dm/2$ for unrestricted periodic estimates\\
\Code{theta0}, \Code{minimum0} & $\tm,\Lm$\\
\Code{scaled_shift}, \Code{scaled_reduction} & $H,Q$\\
\Code{theta_shift}, \Code{minimum_reduction} & $m^2xH,m^2xQ$\\\bottomrule
\end{tabular}
\end{center}
For tiny positive tolerances the intervals for the two optima can
overlap at the printed precision. The last row computes the differences
directly. The stored tests include $m=10^{-35}$ and
$\nu=10^{-40}$, and also $m=10^{-3}$ and $\nu=10^{-60}$.
The decimal strings and their exact rational conversions retain these
small positive bounds.

\clearpage
\subsection{Guide to the records}
The names below identify the separate verification files. Each
\Code{.py} program produced the corresponding \Code{.json} record. The helper modules
\Code{bounds.py} and \Code{fourier.py} supply the arithmetic and series
operations. All stems refer to the \Code{checks/} directory.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
\textbf{File stem} & \textbf{Calculation}\\ \midrule
\Code{scalar_check} & Polynomial signs, trigonometric bounds and variations\\
\Code{globalcheck} & Closed angular cover and design comparisons\\
\Code{leading} & 288 panels for the leading coefficients\\
\Code{chords} & Ten order-six cases, tails and peak coefficients\\
\Code{design} & Five balance steps, two order-eight trial enclosures\\
\Code{consequences} & Loss bounds, physical lengths and rational examples\\
\Code{timeaudit} & Degree-272 time calculation at the limiting crossing\\
\Code{abelcheck} & Second-order Abel calculation\\
\Code{cubic_abel} & Whole-interval 24-variable residual and tube\\
\Code{abel} & Endpoint systems of dimensions 23, 17 and 17\\
\Code{abel_independent} & Endpoint systems of dimensions 13, 12 and 12\\
\Code{reconstruction} & Four inverse tests on the enclosed finite trajectories\\
\Code{crosscheck} & Outer inequalities, overlaps and strict containments\\
\midrule
\Code{budget} & Attainment, exact-level competitors and slope bounds\\
\Code{profile} & Common phase increment and two-scale constants\\
\Code{jets} & Eight paths for angular and chord derivatives\\
\Code{extract} & Raw coefficient extraction and angular ranges\\
\Code{law} & 128 panels, derivatives and signed fourth-order bounds\\
\Code{abel_global} & One tangent, four joint and three translated pairs of sites\\
\Code{bad_positions} & Quarter angle and five collisions before and after translation\\
\Code{calculator} & Four Abel comparisons and four further design examples\\
\Code{audit_global} & Separate margins and the test outside the inversion ball\\
\Code{audit_abel} & Two tangent systems and six direct 25-variable systems\\
\Code{audit_jets} & Second extraction, 257 panels and root comparisons\\
\bottomrule
\end{tabular}
\end{center}
The integer units in the raw records are specified by \Code{scale},
\Code{H} or \Code{arithmetic_grid}. The field \Code{B2} in
\Code{chords.json} is an upper bound on the height remainder after
degree one divided by $m^2$. A pair of decimal strings represents an
outward interval whenever it is used for an enclosure.

\Lead{AI assistance and verification}
OpenAI ChatGPT drafted most of this supplement and assisted with its
typesetting, the mathematical research, the derivation and implementation
of the checks, and replay of the certificates. The separate computations
were AI-assisted and share the mathematical model. These checks do not
constitute external peer review.